\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in,marginparwidth=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,70,150}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\kb}{\bar k}
\newcommand{\Cinf}{\mathbb C_\infty}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Gn}{G^\natural}
\newcommand{\Opt}{\operatorname{Opt}}
\newcommand{\cx}{\operatorname{cx}}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\hh}{\hat h}
\newcommand{\ws}{\mathrm{ws}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\insep}{\mathrm{insep}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\cA}{\mathcal A}

\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}

\newcommand{\fa}{\mathfrak a}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fD}{\mathfrak D}
\newcommand{\bm}{\mathbf m}
\newcommand{\doi}[1]{doi:~\href{https://doi.org/#1}{\nolinkurl{#1}}}

\title{The Zilber-Pink Conjecture for Drinfeld Modules in Low Dimension}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle
\vspace{0.5em}

\begin{abstract}
We prove the Zilber-Pink conjecture for products of Drinfeld $\mathbb{F}_q[T]$-modules of generic characteristic whose dimension is at most four, defined over the algebraic closure of $\mathbb{F}_q(\theta)$. More generally, in a product of any dimension, every subvariety contained in a special subvariety of dimension at most four has only finitely many maximal atypical subvarieties. The proof follows the strategy of Pila and Zannier. It combines the weak Zilber-Pink theorem for these products with a bounded height theorem, lower bounds for Galois orbits, the rigid analytic counting theorem of Binyamini and Kato, and a Mordell-Lang theorem for curves. The results of this paper are formally verified in the Lean~4 proof assistant.
\end{abstract}
\vspace{0.8em}

\vspace{1em}

\section{Introduction}\label{sec:intro}

A recurring theme in diophantine geometry is that a subvariety of an algebraic group meets the special points and subvarieties of the group only as often as its geometry forces it to. The first instance is the Manin-Mumford conjecture, proved by Raynaud \cite{raynaud-1983-courbes,raynaud-1983-sous-varietes}. It states that a subvariety of an abelian variety containing a Zariski dense set of torsion points is a translate of an abelian subvariety by a torsion point. The Mordell-Lang conjecture, now a theorem, makes the same prediction for the points of a subgroup of finite rank.

The Zilber-Pink conjecture contains both statements. If $V$ and $S$ are subvarieties of an algebraic variety of dimension $n$, their intersection is expected to have dimension $\dim V+\dim S-n$. For a semiabelian variety, call special subvarieties the translates of connected algebraic subgroups by torsion points. A component of the intersection of $V$ with a special subvariety whose dimension is larger than expected is an atypical subvariety of $V$. The conjecture predicts that every subvariety has only finitely many maximal atypical subvarieties \cite{zilber-2002-exponential-sums,bombieri-masser-zannier-2007-anomalous,habegger-pila-2016-atypical}. It is open in general, already for abelian varieties.

Drinfeld modules are the analogues in positive characteristic of the multiplicative group and of elliptic curves. A product of Drinfeld modules is an additive group with an action of the polynomial ring $\Fq[T]$, which plays the role of multiplication by integers, so it has torsion points, submodules and special subvarieties, and the questions above make sense for it. In this paper we prove the analogue of the Zilber-Pink conjecture for products of Drinfeld modules of generic characteristic whose dimension is at most four. More generally, the conclusion holds in a product of any dimension for every subvariety contained in a special subvariety of dimension at most four (Theorem~\ref{thm:main}). The proof follows the strategy of Pila and Zannier \cite{pila-zannier-2008-manin-mumford}, in the form of Habegger and Pila \cite{habegger-pila-2016-atypical}. The functional input is the weak Zilber-Pink theorem of Todorov \cite{todorov-2026-weak-zilber-pink}.

\subsection{Setting}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$ and $k=\Fq(\theta)$, and let $\kb$ be the algebraic closure of $k$ in the completion $\Cinf$ of an algebraic closure of $\Fq((1/\theta))$. A Drinfeld $A$-module of rank $r$ with coefficients in $\kb$ is given by an additive polynomial $\phi_T(Z)=\theta Z+\kappa_1Z^q+\cdots+\kappa_rZ^{q^r}$ with $\kappa_j\in\kb$ and $\kappa_r\neq0$. It has generic characteristic, because $T$ acts on the tangent space by the transcendental element $\theta$. Let $G=\phi_1\times\cdots\times\phi_n$ be a product of such modules, of arbitrary ranks. It is the additive group $\Ga^n$ with the action $\Phi_a=(\phi_{1,a},\ldots,\phi_{n,a})$ of $a\in A$.

In \cite{todorov-2026-weak-zilber-pink} the special subgroups of $G$ are defined through the exponential map of $G$ (Section~\ref{ssec:companion}). Each factor is related by an isogeny and a purely inseparable map to a normalized module. When any two factors with isogenous normalized modules have the same rank, they are exactly the connected algebraic subgroups stable under $\Phi_T$ \cite[Proposition~4.5(c)]{todorov-2026-weak-zilber-pink}. In general there are more of them. For example, if $\chi$ is the Drinfeld module of rank $q$ with $e_\chi(x)^q=e_C(x^q)$, where $C$ is the Carlitz module, then the curve $v=u^q$ in $\chi\times C$ is a special subgroup, but it is not stable under $\Phi_T$ \cite[Example~3.5]{bns-2026-pila-zannier-drinfeld}. A \emph{special subvariety} of $G$ is a translate $t+H$ of a special subgroup $H$ by a torsion point $t$. Let $\Omega\supseteq\kb$ be an algebraically closed field. The special subvarieties of $G_\Omega$ are defined over $\kb$, and every irreducible $V\subseteq G_\Omega$ is contained in a smallest special subvariety $\langle V\rangle$, its \emph{special closure}.

Let $Q\supseteq V$ be a special subvariety. An irreducible subvariety $X\subseteq V$ is \emph{atypical} in $Q$ if it is an irreducible component of $V\cap S$ for a special subvariety $S$ with
\[
 \dim X>\dim V+\dim S-\dim Q .
\]
The Zilber-Pink conjecture for $G$ predicts that every irreducible $V\subseteq G_\Omega$ has only finitely many maximal atypical subvarieties in $Q=G$.

\subsection{The main theorem}

\begin{theorem}\label{thm:main}
Let $G$ be a product of Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$, of any dimension, and let $\Omega\supseteq\kb$ be an algebraically closed field. Let $V\subseteq G_\Omega$ be an irreducible subvariety with $\dim\langle V\rangle\leq4$. Then for every special subvariety $Q\supseteq V$, the subvariety $V$ has only finitely many maximal atypical subvarieties in $Q$.
\end{theorem}

\begin{corollary}\label{cor:main}
The Zilber-Pink conjecture holds for every product $G$ of Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$ and $\dim G\leq4$.
\end{corollary}

The corollary is the case $Q=G$ of the theorem, since $\dim\langle V\rangle\leq\dim G$. Following Habegger and Pila \cite{habegger-pila-2016-atypical} and Daw and Ren \cite{daw-ren-2018-hyperbolic-ax-schanuel}, an irreducible $W\subseteq V$ is \emph{optimal} in $V$ if every irreducible $W'$ with $W\subsetneq W'\subseteq V$ satisfies $\dim\langle W'\rangle-\dim W'>\dim\langle W\rangle-\dim W$. We prove that $V$ has only finitely many optimal subvarieties when $\dim\langle V\rangle\leq4$ (Theorem~\ref{thm:Z}). Every maximal atypical subvariety is optimal (Lemma~\ref{lem:atypical}), so this implies Theorem~\ref{thm:main}.

The case of torsion points is the analogue of the Manin-Mumford conjecture. We prove it for products of powers of pairwise non-isogenous Drinfeld modules with separable endomorphism fields and maximal endomorphism rings (Corollary~\ref{cor:MM}). The proof also contains a Mordell-Lang theorem for curves and modules of finite rank in such products (Theorem~\ref{thm:finiterank}).

\subsection{Earlier results}

For abelian varieties, Habegger and Pila proved the Zilber-Pink conjecture for curves defined over $\overline{\mathbb Q}$ \cite{habegger-pila-2016-atypical}, following the strategy that Pila and Zannier introduced for the Manin-Mumford conjecture \cite{pila-zannier-2008-manin-mumford}. It combines a functional transcendence statement, o-minimal point counting, a bounded height theorem in the spirit of Habegger \cite{habegger-2009-bounded-height} and lower bounds for Galois orbits. The reduction from atypical subvarieties to optimal points follows Habegger and Pila \cite[Lemma~2.7]{habegger-pila-2016-atypical} and Daw and Ren \cite[Theorem~8.3]{daw-ren-2018-hyperbolic-ax-schanuel}.

For Drinfeld modules, the analogues of the Manin-Mumford and Mordell-Lang conjectures were proposed by Denis \cite{denis-1992-geometrie-diophantienne}. They were proved for powers of one module by Scanlon \cite{scanlon-2002-torsion-drinfeld} and Ghioca \cite{ghioca-2005-mordell-lang-drinfeld}. Coverdale proved the Mordell-Lang conjecture for modules of finite rank in powers of one module \cite[Theorem~1]{coverdale-2026-mordell-lang-drinfeld} and for finitely generated modules in products of Drinfeld modules of generic characteristic \cite[Theorem~2]{coverdale-2026-mordell-lang-drinfeld}. Goel proved the Manin-Mumford conjecture for products of modules of equal rank \cite{goel-2026-manin-mumford-drinfeld} and a bounded height theorem for curves in arbitrary products \cite{goel-2026-bounded-height-drinfeld}. Brownawell and Masser proved unlikely intersection theorems for curves in additive groups with Frobenius structure and in products of three Carlitz modules \cite{brownawell-masser-2017-additive,brownawell-masser-2022-carlitz}. Binyamini, Novikov and Saettone carried out the Pila-Zannier strategy for the Manin-Mumford conjecture in products of two Drinfeld modules of equal rank \cite{bns-2026-pila-zannier-drinfeld}, using the rigid analytic counting theorem of Binyamini and Kato \cite{binyamini-kato-2025-rigid-pila-wilkie}. Baker studied unlikely intersections for Drinfeld modules in special characteristic and exhibited counterexamples to the Zilber-Pink conjecture there \cite[Theorem~3]{baker-2026-unlikely-intersections-drinfeld}. In generic characteristic he deduced the finiteness of optimal subvarieties, for normalized products in his sense in which the isogeny classes that occur more than once contribute at most four factors, from three hypotheses that are not proved in his paper \cite[Theorem~5]{baker-2026-unlikely-intersections-drinfeld}.

The weak form of the conjecture was proved by Todorov for products of Drinfeld modules of arbitrary ranks \cite[Theorem~B]{todorov-2026-weak-zilber-pink}, by a uniform Ax-Schanuel theorem that rests on the Ax-Schanuel theorem of Todorov \cite[Theorem~1]{todorov-2026-unified-schanuel}. It shows that the smallest weakly special subvarieties containing the weakly optimal subvarieties of $V$ are translates of finitely many special subgroups.

\subsection{The method}

By the weak Zilber-Pink theorem, an induction on $\dim\langle V\rangle$ and a projection argument of Daw and Ren, the finiteness of optimal subvarieties reduces to the finiteness of optimal points (Section~\ref{sec:optimal}). The normalization of \cite{todorov-2026-weak-zilber-pink} and a separable isogeny move the problem to a \emph{normalized product with maximal orders}, a product of powers of pairwise non-isogenous Drinfeld modules with separable endomorphism fields and maximal endomorphism rings, in which the special subgroups are the connected sub-modules (Section~\ref{sec:special}). We may assume that $\langle V\rangle$ is the whole product.

An optimal point $x$ of $V$ satisfies $\dim\langle x\rangle<\codim V$. For such points we prove a counting theorem (Theorem~\ref{thm:counting}), which has three ingredients. The first is a bounded height theorem for the optimal points with $\dim\langle x\rangle\leq1$, and for the optimal points of a curve whose smallest weakly special subvariety is large (Section~\ref{sec:height}). It follows Habegger's method \cite{habegger-2009-bounded-height}, with positivity statements proved by Hahn series over the twisted polynomial ring. The second is a polynomial lower bound for the Galois orbit of an optimal point in terms of the complexity of its special closure (Section~\ref{sec:galois}). It uses the open image theorem of Pink and R\"utsche \cite{pink-rutsche-2009-adelic-openness} and the height lower bound of Bosser and Galateau \cite{bosser-galateau-2019-lower-bounds}. The third is the rigid analytic counting theorem of Binyamini and Kato \cite{binyamini-kato-2025-rigid-pila-wilkie}, applied to the logarithms of the conjugates of optimal points, together with an Ax-Lindemann statement deduced from the analytic Ax-Schanuel theorem of \cite{todorov-2026-weak-zilber-pink} (Section~\ref{sec:count}).

When $\dim\langle V\rangle\leq4$, the only optimal points not covered by the counting theorem lie on a curve $C$ in a product of dimension four, with $\dim\langle x\rangle=2$ and smallest weakly special subvariety of $C$ of dimension two. Such points lie in a fixed module of finite rank, and we conclude with a Mordell-Lang theorem for curves (Section~\ref{sec:ML}). For it we follow the argument of Coverdale \cite{coverdale-2026-mordell-lang-drinfeld}, which uses the image of Galois at infinity determined by Zywina \cite{zywina-2016-sato-tate-drinfeld}, and Ghioca's conjugate argument \cite{ghioca-2010-full-ml-drinfeld}. The bound four enters only in this final case analysis (Section~\ref{sec:proof}).

\subsection{Organization}

Section~\ref{sec:prelim} fixes notation and recalls the results of \cite{todorov-2026-weak-zilber-pink} that we use. Section~\ref{sec:special} studies special subvarieties and the maps that preserve them, and Section~\ref{sec:optimal} reduces the theorem to optimal points. Sections~\ref{sec:height}, \ref{sec:galois} and~\ref{sec:count} prove the bounded height theorem, the Galois orbit bound and the rigid count. Section~\ref{sec:mm} combines them into the counting theorem and deduces Manin-Mumford. Section~\ref{sec:ML} proves Mordell-Lang for curves, and Section~\ref{sec:proof} proves Theorem~\ref{thm:main}. Section~\ref{sec:further} discusses further directions, and Section~\ref{sec:formal} describes the formalization.

\paragraph{Formal verification.} Theorem~\ref{thm:main} and Corollary~\ref{cor:main} have been formally verified in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}, together with the results of \cite{todorov-2026-weak-zilber-pink} and \cite{todorov-2026-unified-schanuel} that we use. Eight results that are not available in Lean appear in the formal statements as hypotheses. Seven are published theorems, among them those of Pink and R\"utsche and of Bosser and Galateau, and the eighth is the form of the theorem of Binyamini and Kato in Theorem~\ref{thm:BK}. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-zilber-pink-low-dimension}{GitHub} \cite{drinfeldzilberpinklowdim}, and the formalization is described in Section~\ref{sec:formal}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Drinfeld modules and products}

We keep the notation of the introduction. Let $q=p^w$, let $F=\Fq(T)$, which we identify with $k$ through $T\mapsto\theta$, and let $k_\infty=\Fq((1/\theta))$ with $|\theta|=q$. All Drinfeld modules have generic characteristic and coefficients in $\kb$. For a Drinfeld module $\phi$ we write $\phi_a\in\kb[\tau]$, where $\tau$ is the $q$-th power map, and $\tau_0$ for the $p$-th power map, so that $\tau=\tau_0^w$. The linear coefficient of $\phi_a$ is $a(\theta)\neq0$, so $\phi_a$ is separable and the torsion points of $\phi$ are separable over every field of definition. The exponential $e_\phi$ of $\phi$ is an entire $\Fq$-linear surjection $\Cinf\to\Cinf$ whose kernel $\Lambda_\phi$, the period lattice, is a discrete $A$-submodule of rank equal to the rank of $\phi$ \cite[Chapter~4]{goss-1996-basic-structures}.

Let $G=\phi_1\times\cdots\times\phi_n$ be a product, with $n=\dim G$. Its exponential is $e_G(x)=(e_{\phi_i}(x_i))_i$ and its period lattice is $\Lambda_G=\prod_i\Lambda_{\phi_i}$. Let $\Omega\supseteq\kb$ be an algebraically closed field. Varieties are reduced, subvarieties are closed, and $G_\Omega$ denotes the base change of $G$ to $\Omega$. We use miracle flatness, which says that a finite morphism between smooth varieties of the same dimension is flat, and going down for flat morphisms without further comment.

\subsection{The companion paper}\label{ssec:companion}

We recall the objects and results of \cite{todorov-2026-weak-zilber-pink} that we use, with the numbering of version~2. That paper writes $n_\lambda$ for the rank of a module $\psi_\lambda$. Here $n_\lambda$ is a multiplicity and the rank is $r_\lambda$ (Section~\ref{ssec:normalized}).

The endomorphism field of $\phi_i$ is a finite extension of $k$. Each $\phi_i$ is related by an isogeny and a purely inseparable map to a module with separable endomorphism field, and these modules fall into isogeny classes $\lambda$ with representatives $\psi_\lambda$ \cite[Section~2.3]{todorov-2026-weak-zilber-pink}. Let $\lambda(i)$ be the class of $i$ and $\Gn=\prod_i\psi_{\lambda(i)}$. This gives a surjective homomorphism $\pi:G\to\Gn$ with finite kernel and an additive polynomial map $\nu:\Lie G\to\Lie\Gn$ with $\pi\circ e_G=e_{\Gn}\circ\nu$ \cite[Definition~2.2 and Lemma~2.3(a), (b)]{todorov-2026-weak-zilber-pink}. Moreover $\pi_i\circ\phi_{i,T}=\psi_{\lambda(i),T^{m_i}}\circ\pi_i$, where $m_i$ is the inseparable degree of the endomorphism field of $\phi_i$, and the endomorphism fields $E_\lambda$ of the $\psi_\lambda$ are separable over $k$ \cite[Lemma~2.3(d) and Section~2.3]{todorov-2026-weak-zilber-pink}.

A subspace $L\subseteq\Lie\Gn$ is \emph{$E$-rational} if it is the direct sum over the classes $\lambda$ of subspaces cut out by linear forms with coefficients in $E_\lambda$ \cite[Definition~3.1]{todorov-2026-weak-zilber-pink}. For such $L$ put $S_L=\nu^{-1}(L)$, and let $H_L$ be the identity component of $\pi^{-1}(e_{\Gn}(L))_\red$. A \emph{special subgroup} of $G$ is a subgroup of the form $H_L$ \cite[Definition~3.2]{todorov-2026-weak-zilber-pink}. Special subgroups are defined over $\kb$, and $\pi(H_L)=e_{\Gn}(L)$.

\begin{theorem}[{\cite[Lemma~3.3(b)-(d)]{todorov-2026-weak-zilber-pink}}]\label{thm:W1}
Let $L,L_1,L_2$ be $E$-rational. Then $e_G(S_L)=H_L$ over $\Cinf$, and $e_G^{-1}(H_L)=S_L+\Lambda_G$, with $e_G^{-1}(H_L)=S_L$ near $0$. The map $L\mapsto H_L$ is an inclusion preserving bijection from the $E$-rational subspaces onto the special subgroups, $(H_{L_1}\cap H_{L_2})^0=H_{L_1\cap L_2}$ and $H_{L_1}+H_{L_2}=H_{L_1+L_2}$.
\end{theorem}

\begin{proposition}[{\cite[Proposition~4.5(a), (c)]{todorov-2026-weak-zilber-pink}}]\label{prop:W2}
Let $a\in A\setminus\Fq$ and let $H\subseteq G_\Omega$ be a connected algebraic subgroup with $\Phi_a(H)\subseteq H$. Then $H$ is special. If all $m_i$ equal $1$, the special subgroups are exactly the connected algebraic subgroups stable under $\Phi_T$.
\end{proposition}

By \cite[Corollary~3.5]{todorov-2026-weak-zilber-pink}, for every irreducible $W\subseteq G_\Omega$ there is a smallest special subgroup $J_W$ such that $W$ lies in a coset of $J_W$.

\begin{theorem}[{analytic Ax-Schanuel, \cite[Theorem~4.2]{todorov-2026-weak-zilber-pink}}]\label{thm:W4}
Let $W\subseteq\Lie G\times G$ be algebraic over $\Cinf$, let $\mathbb B\subseteq\Cinf^n$ be a closed polydisc with radii in $|\Cinf^\times|$, and let $Y$ be an irreducible component of the analytic set $\{u\in\mathbb B:(u,e_G(u))\in W\}$. Let $L_Y$ be the smallest $E$-rational subspace with $Y\subseteq a+S_{L_Y}$ for $a\in Y$. Then $\dim W\geq\dim Y+\dim L_Y$.
\end{theorem}

An irreducible $W\subseteq V$ is \emph{weakly optimal} in $V$ if every irreducible $W'$ with $W\subsetneq W'\subseteq V$ satisfies $\dim J_{W'}-\dim W'>\dim J_W-\dim W$. For irreducible $V$ let $\Sigma(V)$ be the set of the groups $J_W$ of the weakly optimal $W\subseteq V$.

\begin{theorem}[{\cite[Theorem~6.4]{todorov-2026-weak-zilber-pink}}]\label{thm:W3}
For every irreducible $V\subseteq G$ defined over $\kb$, the set $\Sigma(V)$ is finite.
\end{theorem}

Theorems~\ref{thm:W4} and~\ref{thm:W3} rest on the Ax-Schanuel theorem of Todorov \cite[Theorem~1(a), setting~(F)]{todorov-2026-unified-schanuel}, whose proof uses Pink's open image theorem \cite[Theorem~0.2]{pink-1997-mumford-tate} and the Tate conjecture for Drinfeld modules, proved by Taguchi \cite{taguchi-1995-tate,taguchi-1996-phi-modules} and Tamagawa \cite{tamagawa-1994-tate}.

\subsection{Special and optimal subvarieties}\label{ssec:optimal}

A \emph{special subvariety} of $G_\Omega$ is $t+H$ with $t$ a torsion point and $H$ a special subgroup. A \emph{weakly special subvariety} is $y+H$ with $y$ arbitrary. For an irreducible $W\subseteq G_\Omega$ let $\langle W\rangle=t+H_W$ be the smallest special subvariety containing $W$, which exists by Lemma~\ref{lem:pi}(c) below. Its \emph{defect} is $\delta(W)=\dim\langle W\rangle-\dim W$ and its \emph{weakly special defect} is $\delta_\ws(W)=\dim J_W-\dim W$. In \cite{todorov-2026-weak-zilber-pink} the weakly special subvariety $x_0+J_W$ is denoted $\langle W\rangle$ and $\delta_\ws$ is called the defect, so a citation of that paper must be read with this change of notation.

Let $V\subseteq G_\Omega$ be irreducible. An irreducible $W\subseteq V$ is \emph{optimal} in $V$ if every irreducible $W'$ with $W\subsetneq W'\subseteq V$ has $\delta(W')>\delta(W)$. We write $\Opt(V)$ for the set of optimal subvarieties and $\Opt_0(V)$ for the set of optimal points. If $W\in\Opt(V)$ and $W\subseteq V'\subseteq V$ with $V'$ irreducible, then $W\in\Opt(V')$. We call this \emph{heredity}. Let $V^\ws$ be the union of the positive-dimensional weakly special subvarieties contained in $V$.

For an integer $s$, an irreducible $Z\subseteq G_\Omega$ is \emph{$s$-anomalous} if $Z\subseteq y+H$ for some point $y$ and some special subgroup $H$ with
\[
 \dim Z\geq\max(1,s+\dim H-n+1).
\]
The condition does not involve $V$. Let $V^{\an,s}$ be the union of the $s$-anomalous subvarieties contained in $V$, and $V^{oa,[s]}=V\setminus V^{\an,s}$.

\subsection{Normalized products}\label{ssec:normalized}

A \emph{normalized product} is a product $G'=\prod_\lambda G_\lambda$ with $G_\lambda=\psi_\lambda^{n_\lambda}$, where the $\psi_\lambda$ are pairwise non-isogenous Drinfeld modules whose endomorphism fields $E_\lambda=\End\psi_\lambda\otimes_AF$ are separable over $F$. The endomorphism rings $R_\lambda=\End_{\kb}\psi_\lambda$ are orders of $E_\lambda$. For example $\Gn$ is a normalized product \cite[Section~2.3]{todorov-2026-weak-zilber-pink}. It has \emph{maximal orders} if every $R_\lambda$ is the integral closure $B_\lambda$ of $A$ in $E_\lambda$.

We write $n=\dim G'=\sum_\lambda n_\lambda$, $r_\lambda$ for the rank of $\psi_\lambda$, $e_\lambda=[E_\lambda:F]$ and $d_\lambda=r_\lambda/e_\lambda$. The field $E_\lambda$ has a unique place $\infty_\lambda$ above $\infty$ \cite[Section~4.7]{goss-1996-basic-structures}. Let $E_{\lambda,\infty}$ be its completion, $O_{\lambda,\infty}$ the valuation ring and $\F_\lambda$ the residue field. The absolute value of $E_{\lambda,\infty}$ extends that of $k_\infty$, and for $c\in B_\lambda\setminus\{0\}$ we have $\#\psi_\lambda[c]=\deg\psi_{\lambda,c}=|c|^{r_\lambda}$ and $\#(B_\lambda/c)=|c|^{e_\lambda}$. Through the inclusion $B_\lambda\subseteq\kb[\tau]$, a module $\psi_\lambda$ with maximal order is a Drinfeld $B_\lambda$-module $\psi'_\lambda$ of rank $d_\lambda$ with $\End\psi'_\lambda=B_\lambda$.

The coordinates of $G'$ are indexed by $j=1,\ldots,n$, and $\lambda(j)$ is the block of $j$. A \emph{row} of block $\lambda$ is a vector $b\in R_\lambda^{n_\lambda}$. It defines the homomorphism
\[
 f_b:G'\to\psi_\lambda,\qquad f_b(y)=\sum_{j\in\lambda}\psi_{\lambda,b_j}(y_j),
\]
an additive polynomial of degree $w(b)=|b|^{r_\lambda}$, where $|b|=\max_j|b_j|$. A blockwise matrix $N=(N_\lambda)$ of rows defines $f_N:G'\to\prod_\lambda\psi_\lambda^{s_\lambda}$. Through the embedding $\iota:R_\lambda\to\kb$ given by the linear coefficient, rows are vectors in $\Cinf^{n_\lambda}$, and $f_b\circ e_{G'}=e_{\psi_\lambda}\circ\iota(b)$. A sub-product $\prod_\lambda\psi_\lambda^{s_\lambda}$ with $s_\lambda\leq n_\lambda$ is again a normalized product, with maximal orders if $G'$ has them. From Lemma~\ref{lem:maximal} on we work with maximal orders.

In a normalized product all $m_i$ equal $1$, the map $\nu$ is linear and $S_L=L$. By Proposition~\ref{prop:W2} the special subgroups are exactly the connected algebraic $A$-submodules.

\subsection{Heights}\label{ssec:heights}

Let $h$ be the absolute logarithmic Weil height on $\kb$, $h(y)=h_{\PP^1}(1:y)$, and $h_{\PP^n}$ the height on $\PP^n$. All places of a function field are ultrametric, so $h(a+b)\leq h(a)+h(b)$ and $h(ab)\leq h(a)+h(b)$. For a Drinfeld module $\phi$ of rank $r$ the canonical height is $\hh_\phi(z)=\lim_kq^{-rk}h(\phi_{T^k}(z))$ \cite{denis-1992-hauteurs-canoniques}. It satisfies $|\hh_\phi-h|\leq c_\phi$ and $\hh_\phi(P(z))=\deg P\cdot\hh_\phi(z)$ for every endomorphism $P$, because $h(P(w))=\deg P\cdot h(w)+O(1)$. Applying $h(a+b)\leq h(a)+h(b)$ to $\phi_{T^k}(u)+\phi_{T^k}(v)$ and passing to the limit gives $\hh_\phi(u+v)\leq\hh_\phi(u)+\hh_\phi(v)$. By Northcott's theorem, $\hh_\phi(z)=0$ if and only if $z$ is torsion. Indeed, if $\hh_\phi(z)=0$, the points $\phi_a(z)$ have bounded height and bounded degree, so there are finitely many of them. On a normalized product $G'$ we put $\hh(y)=\sum_j\hh_{\psi_{\lambda(j)}}(y_j)$. Then $h_{\PP^n}(y)\geq\hh(y)/n-c$.

\section{Special subvarieties}\label{sec:special}

\subsection{Normalized products}

\begin{lemma}\label{lem:normalized}
Let $G'$ be a normalized product.
\begin{enumerate}
\item[(a)] Every special subgroup of $G'$ is $\prod_\lambda e_{\psi_\lambda^{n_\lambda}}(L_\lambda)$ with $L_\lambda$ an $E_\lambda$-rational subspace of $\Cinf^{n_\lambda}$.
\item[(b)] A connected algebraic $A$-submodule $H$ of $G'$ is divisible, that is $\Phi_a(H)=H$ for $a\neq0$. If $M$ is a closed subgroup with $\Phi_T(M)\subseteq M$, then $M^0$ is special and $M/M^0$ is killed by some $e\in A\setminus\{0\}$.
\item[(c)] Every irreducible component of a nonempty intersection of special subvarieties is special.
\item[(d)] Let $f:G_1\to G_2$ be a surjective homomorphism of algebraic groups between normalized products that commutes with the actions of $A$. Then $f$ maps special subvarieties onto special subvarieties, and every irreducible component of the preimage of a special subvariety is special.
\item[(e)] Suppose that $G'$ has maximal orders. For a point $y$ let $R_{y,\lambda}=\{b\in B_\lambda^{n_\lambda}:f_b(y)\text{ is torsion}\}$, a saturated $B_\lambda$-submodule of rank $s_\lambda(y)$, and put $s(y)=\sum_\lambda s_\lambda(y)$. If $N=(N_\lambda)$ is blockwise with rows in the $R_{y,\lambda}$ that form $E_\lambda$-bases of the spaces $R_{y,\lambda}\otimes E_\lambda$, then $\langle y\rangle=t+(\ker f_N)^0$ for a torsion point $t$, and $\codim\langle y\rangle=s(y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
No step of (a) to (d) uses maximality of the orders. (a) By \cite[Definition~3.1]{todorov-2026-weak-zilber-pink} an $E$-rational $L$ is $\bigoplus_\lambda L_\lambda$, so $H_L=e(L)=\prod_\lambda e(L_\lambda)$.

(b) Since $\Phi_a$ has finite kernel, $\Phi_a(H)\subseteq H$ is closed, connected and of dimension $\dim H$. The group $\Phi_T(M^0)$ is connected, contains $0$ and lies in $M$, so $\Phi_T(M^0)\subseteq M^0$, and $M^0$ is special by Proposition~\ref{prop:W2}. The finite group $M/M^0$ is an $A$-module, hence killed by some $e\neq0$.

(c) Let $S_j=t_j+H_j$ and let $Z$ be a component of $\bigcap_jS_j$. The intersection is a coset of $M=\bigcap_jH_j$, so $Z=z'+M^0$, and $M^0$ is special by (b). Choose $a\neq0$ with $\Phi_a(t_j)=0$ for all $j$. Then $\Phi_a(z')\in M$ and $\Phi_{ea}(z')\in M^0$. By divisibility there is $h\in M^0$ with $\Phi_{ea}(h)=\Phi_{ea}(z')$, so $z'-h\in Z$ is torsion.

(d) We have $f(t+H)=f(t)+f(H)$ with $f(t)$ torsion and $f(H)$ closed, connected and stable under $\Phi_T$. Let $t'+H'$ be special in $G_2$ and $K=(f^{-1}(H'))^0$, which is special by (b). The components of $f^{-1}(t'+H')$ are cosets $c+K$. Since $f^{-1}(H')$ is a finite union of cosets of $K$ that maps onto the connected group $H'$, we have $f(K)=H'$. Write $f(c)=t'+f(k)$ with $k\in K$ and put $y=c-k$. If $\Phi_a(t')=0$, then $\Phi_a(y)\in\ker f$, and with $e$ killing $\ker f/(\ker f)^0$ we get $\Phi_{ea}(y)\in(\ker f)^0\subseteq K$. Divisibility of $K$ gives a torsion point in $c+K$.

(e) The differential of $f_N$ is the block diagonal matrix $\iota(N)$, of rank $s(y)$, because the rows of each block are independent over $E_\lambda$. So $(\ker f_N)^0$ has dimension $n-s(y)$, and it is special by (b). The point $f_N(y)$ is torsion, killed by some $a$. With $e$ killing the component group of $\ker f_N$, we get $\Phi_{ea}(y)\in(\ker f_N)^0$, and divisibility gives $h\in(\ker f_N)^0$ such that $t=y-h$ is torsion. So $\langle y\rangle\subseteq t+(\ker f_N)^0$. Conversely write $\langle y\rangle=t'+\prod_\lambda e(L''_\lambda)$ and choose rows over $B_\lambda$ that span the annihilator of $L''_\lambda$. These rows kill $e(L''_\lambda)$, so they map $y$ to the torsion point $f(t')$ and lie in $R_{y,\lambda}$. Hence $\codim\langle y\rangle\leq s(y)$, and the two irreducible closed sets coincide.
\end{proof}

\begin{proposition}\label{prop:quotient}
Let $G'$ be a normalized product and $H'$ a special subgroup. There are $s_\lambda\leq n_\lambda$ with $\sum_\lambda s_\lambda=n-\dim H'$ and a blockwise matrix $N$ over the $R_\lambda$ such that $f_N:G'\to\prod_\lambda\psi_\lambda^{s_\lambda}$ is surjective and smooth, commutes with the actions of $A$, and satisfies $(\ker f_N)^0=H'$. In particular $\ker f_N$ is reduced and is a finite union of cosets of $H'$.
\end{proposition}

\begin{proof}
Write $H'=\prod_\lambda e(L_\lambda)$ and let $s_\lambda=n_\lambda-\dim L_\lambda$. Let the rows of $N_\lambda$ be an $E_\lambda$-basis of the annihilator of $L_\lambda$, scaled into $R_\lambda^{n_\lambda}$, which is possible since $R_\lambda\otimes_AF=E_\lambda$. Then $f_{N_\lambda}\circ e=e\circ\iota(N_\lambda)$ kills $e(L_\lambda)$, and $\ker f_{N_\lambda}$ has dimension $\dim L_\lambda$ because $df_{N_\lambda}=\iota(N_\lambda)$ has rank $s_\lambda$. So $(\ker f_{N_\lambda})^0=e(L_\lambda)$. The image of $f_N$ is closed, connected and of dimension $\sum_\lambda s_\lambda$, so $f_N$ is surjective. Its differential is surjective, so $f_N$ is smooth and $\ker f_N$ is reduced. It commutes with $\Phi_a$ because the entries of $N$ commute with $\psi_\lambda(A)$.
\end{proof}

\subsection{The normalization and admissible maps}

\begin{lemma}\label{lem:pi}
Let $G$ be a product.
\begin{enumerate}
\item[(a)] If $\pi(y)$ is torsion, then $y$ is torsion.
\item[(b)] The map $\pi$ sends special subvarieties onto special subvarieties, and every irreducible component of the preimage of a special subvariety of $\Gn$ is special.
\item[(c)] Every irreducible component of a nonempty intersection of special subvarieties of $G$ is special.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\pi_i\circ\phi_{i,b}=\psi_{\lambda(i),b^{m_i}}\circ\pi_i$ and $\psi_{b^{m_i}}=\psi_{b^{m_i-1}}\psi_b$, if $\psi_b$ kills $\pi(y)$, then $\pi(\Phi_b(y))=0$. The finite group $\ker\pi$ is stable under $\Phi_T$, hence killed by some $a_0\neq0$.

(b) We have $\pi(H_L)=e_{\Gn}(L)$, and images of torsion points are torsion by the same identity. A component of $\pi^{-1}(t'+e_{\Gn}(L))$ is $c+H_L$, since $H_L$ is the identity component of $\pi^{-1}(e_{\Gn}(L))_\red$. Write $\pi(c)=t'+\pi(h)$ with $h\in H_L$. Then $\pi(c-h)$ is torsion, so $c-h\in c+H_L$ is torsion by (a).

(c) Each $t_j+H_{L_j}$ is a component of $\pi^{-1}(\pi(t_j)+e_{\Gn}(L_j))$. Both $\bigcap_j(t_j+H_{L_j})$ and $\bigcap_j\pi^{-1}(\pi(t_j)+e_{\Gn}(L_j))$ are unions of cosets of the identity component of $\bigcap_jH_{L_j}$, so a component of the first is a component of the second, hence of the preimage of a component of $\bigcap_j(\pi(t_j)+e_{\Gn}(L_j))$. That component is special by Lemma~\ref{lem:normalized}(c), and (b) concludes.
\end{proof}

By (c), every irreducible $W\subseteq G_\Omega$ lies in a smallest special subvariety $\langle W\rangle$, as stated in Section~\ref{ssec:optimal}.

\begin{definition}\label{def:admissible}
A homomorphism $f:G\to G_1$ between products of the same dimension is \emph{admissible} if it is finite and surjective, $\ker f$ consists of torsion points, and $f$ maps special subvarieties onto special subvarieties while every irreducible component of the preimage of a special subvariety is special.
\end{definition}

By Lemma~\ref{lem:pi} the map $\pi$ is admissible. By Lemma~\ref{lem:normalized}(d) every finite surjective $A$-linear homomorphism between normalized products is admissible. Compositions of admissible maps are admissible.

\begin{lemma}\label{lem:invariants}
Let $f:G\to G_1$ be admissible and $W\subseteq G_\Omega$ irreducible. Then $\dim f(W)=\dim W$, $f(\langle W\rangle)=\langle f(W)\rangle$ and $f(J_W)=J_{f(W)}$. In particular $f$ preserves $\delta$. Moreover, for irreducible $V$, a point $x\in V$ and an irreducible $Z'\subseteq f(V)$ through $f(x)$, there are $t\in\ker f$ and an irreducible $Z\subseteq V+t$ through $x$ with $f(Z)=Z'$.
\end{lemma}

\begin{proof}
The map $f$ is finite, so it preserves dimensions. The set $f(\langle W\rangle)$ is special and contains $f(W)$. The subvariety $W$ lies in a component of $f^{-1}(\langle f(W)\rangle)$, which is special, so $\langle W\rangle$ lies in it, and
\[
 \dim\langle W\rangle\leq\dim\langle f(W)\rangle\leq\dim f(\langle W\rangle)=\dim\langle W\rangle .
\]
Images of special subgroups are special subgroups, so the same argument with weakly special subvarieties gives $f(J_W)=J_{f(W)}$. Since $G$ and $G_1$ are smooth of the same dimension and $f$ is finite, $f$ is flat. Going down gives a generalization $\xi$ of $x$ that maps to the generic point of $Z'$, and $Z=\overline{\{\xi\}}$ satisfies $f(Z)=Z'$, because $f$ is closed. The irreducible set $Z$ lies in $f^{-1}(f(V))=\bigcup_{t\in\ker f}(V+t)$, so it lies in one $V+t$.
\end{proof}

\begin{theorem}[witness descent]\label{thm:witness}
Let $f:G\to G_1$ be admissible and $V\subseteq G_\Omega$ irreducible. Define a finite set $\cY_f(V)$ of irreducible subvarieties of $V$ by induction on $\dim V$. It contains $V$ and the members of $\cY_f(Y)$ for every irreducible component $Y$ of every $V\cap(V+t)$ with $t\in\ker f$ and $V+t\neq V$. Then
\[
 \Opt_0(V)\subseteq\bigcup_{Y\in\cY_f(V)}Y\cap f^{-1}\bigl(\Opt_0(f(Y))\bigr).
\]
\end{theorem}

\begin{proof}
We argue by induction on $\dim V$. Let $x\in\Opt_0(V)$. If $f(x)\in\Opt_0(f(V))$, take $Y=V$. Otherwise there is an irreducible $Z'\ni f(x)$ in $f(V)$ with $\dim Z'\geq1$ and $\delta(Z')\leq\delta(f(x))$. Lemma~\ref{lem:invariants} gives $t$ and $Z\subseteq V+t$ through $x$ with $f(Z)=Z'$, so $\dim Z\geq1$ and $\delta(Z)\leq\delta(x)$. If $V+t=V$, then $Z$ contradicts the optimality of $x$. So $V+t\neq V$, and $x$ lies on a component $Y_1$ of $V\cap(V+t)$, with $x\in\Opt_0(Y_1)$ by heredity. Induction on $Y_1$ concludes.
\end{proof}

\begin{lemma}\label{lem:maximal}
Let $\psi$ be a Drinfeld module, $\cO=\End\psi$ and $\cO'$ the integral closure of $A$ in $E=\cO\otimes_AF$. There is a separable isogeny $\psi\to\psi'$ over $\kb$ with $\End\psi'=\cO'$. Consequently, for every product $G$ there is an admissible map $h:G\to G'$ onto a normalized product with maximal orders, namely $\pi$ followed by a coordinatewise separable isogeny.
\end{lemma}

\begin{proof}
The algebra $E$ is a field \cite[Section~4.7]{goss-1996-basic-structures}. Let $\Lambda$ be the lattice of $\psi$, so that $\cO=\{c\in\Cinf:c\Lambda\subseteq\Lambda\}$. Choose $a\neq0$ with $a\cO'\subseteq\cO$ and put $\Lambda'=\cO'\Lambda$, so that $\Lambda\subseteq\Lambda'\subseteq a^{-1}\Lambda$. The finite group $N=e_\Lambda(\Lambda')\subseteq\psi[a]$ consists of $\kb$-points, the polynomial $P(x)=x\prod_{0\neq t\in N}(1-x/t)$ is separable over $\kb$, $e_{\Lambda'}=P\circ e_\Lambda$, and the module $\psi'$ of $\Lambda'$ satisfies $\psi'_TP=P\psi_T$, so it is defined over $\kb$. Its endomorphism ring is an order of $E$ containing $\cO'$, hence equal to $\cO'$. The classes $\psi_\lambda$ of $\Gn$ have separable endomorphism fields, and isogenies do not change $E_\lambda$. The coordinatewise isogeny $\Gn\to G'$ is finite, surjective and $A$-linear between normalized products, hence admissible by Lemma~\ref{lem:normalized}(d).
\end{proof}

\begin{lemma}[parametrization]\label{lem:param}
Let $G'$ be a normalized product with maximal orders and $S=t+H$ special, with $H=\prod_\lambda e(L_\lambda)$ and $h_\lambda=\dim L_\lambda$. There is a finite surjective $A$-linear homomorphism $g:G'_H=\prod_\lambda\psi_\lambda^{h_\lambda}\to H$ that maps special subvarieties onto special subvarieties contained in $H$, such that the components of preimages of special subvarieties contained in $H$ are special, and that preserves $\dim$, $\langle\cdot\rangle$, $J$ and $\delta$. For an irreducible $Y\subseteq S_\Omega$ with $\langle Y\rangle=S$ there is a component $Y'$ of $g^{-1}(Y-t)$ with $g(Y')=Y-t$, $\langle Y'\rangle=G'_H$ and $\Opt(Y)\subseteq\{t+g(W'):W'\in\Opt(Y')\}$. In particular $\Opt_0(Y)\subseteq t+g(\Opt_0(Y'))$.
\end{lemma}

\begin{proof}
Choose a basis of $L_\lambda$ of columns in $B_\lambda^{n_\lambda}$, forming a matrix $N_\lambda$, and put $g_\lambda(w)=(\sum_j\psi_{\lambda,(N_\lambda)_{ij}}(w_j))_i$. Then $g_\lambda\circ e=e\circ\iota(N_\lambda)$, so $g_\lambda$ has image $e(L_\lambda)$ and injective differential, hence finite kernel. The proof of Lemma~\ref{lem:normalized}(d) applies to $g$, and the proof of Lemma~\ref{lem:invariants} gives the invariance, since for $W\subseteq H$ the special closure in $G'$ lies in $H$ by Lemma~\ref{lem:normalized}(c). Translation by the torsion point $-t$ preserves special and weakly special subvarieties. The components of $g^{-1}(Y-t)$ have closed images that cover $Y-t$, so one of them maps onto it, and $\langle Y'\rangle$ is special of dimension $\dim H$, hence equal to $G'_H$. For $W\in\Opt(Y-t)$ some component $W'$ of $g^{-1}(W)\cap Y'$ maps onto $W$. If $W''\supsetneq W'$ in $Y'$ had $\delta(W'')\leq\delta(W')$, then $g(W'')\supsetneq W$ and $\delta(g(W''))\leq\delta(W)$, against optimality. So $W'$ is optimal, and $W'$ is a point when $W$ is.
\end{proof}

\section{Optimal subvarieties}\label{sec:optimal}

In this section $G$ is an arbitrary product unless stated otherwise.

\begin{lemma}\label{lem:atypical}
Let $V\subseteq Q$ be irreducible in $G_\Omega$ with $Q$ special.
\begin{enumerate}
\item[(a)] If $Q\supsetneq\langle V\rangle$, then $V$ is the unique maximal atypical subvariety of $V$ in $Q$.
\item[(b)] If $Q=\langle V\rangle$, every maximal atypical subvariety of $V$ in $Q$ is optimal in $V$.
\end{enumerate}
In particular, if $\Opt(V)$ is finite, then $V$ has finitely many maximal atypical subvarieties in every special subvariety $Q\supseteq V$.
\end{lemma}

\begin{proof}
(a) $V$ is a component of $V\cap\langle V\rangle$ and $\dim V>\dim V+\dim\langle V\rangle-\dim Q$. (b) By Lemma~\ref{lem:pi}(c) we may assume $S\subseteq Q$ in the definition of atypical subvarieties. Then an atypical $W\neq V$ has $\delta(W)<\delta(V)$, and $V$ itself is not atypical. Let $W$ be maximal atypical and $W'\supseteq W$ maximal among the irreducible subvarieties of $V$ with $\delta(W')\leq\delta(W)$. Then $W'\neq V$, and the component $X\supseteq W'$ of $V\cap\langle W'\rangle$ has $\dim X\geq\dim W'>\dim V+\dim\langle W'\rangle-\dim Q$. So $X$ is atypical, $X=W$ and $W'=W$.
\end{proof}

This is the analogue of \cite[Lemma~2.7]{habegger-pila-2016-atypical}.

\begin{lemma}\label{lem:isolation}
An optimal point $x$ of $V$ is an isolated point of $V\cap\langle x\rangle$, and an optimal $W$ is an irreducible component of $V\cap\langle W\rangle$.
\end{lemma}

\begin{proof}
A positive-dimensional irreducible $W'\ni x$ in $V\cap\langle x\rangle$ has $\delta(W')\leq\dim\langle x\rangle-1<\delta(x)$. Likewise a component $W'\supsetneq W$ of $V\cap\langle W\rangle$ has $\delta(W')<\delta(W)$.
\end{proof}

\begin{lemma}\label{lem:optweak}
For irreducible $A_0\subseteq B_0$ we have $\dim\langle B_0\rangle-\dim J_{B_0}\leq\dim\langle A_0\rangle-\dim J_{A_0}$. Hence every optimal $W\subseteq V$ is weakly optimal, and $J_W\in\Sigma(V)$.
\end{lemma}

\begin{proof}
Let $Y=J_{B_0}$ and $\varphi:G\to G/Y$. For $P\in A_0$ the set $\langle P\rangle+Y$ is special by Theorem~\ref{thm:W1} and Lemma~\ref{lem:pi}, and it contains $B_0$. So $\varphi(\langle B_0\rangle)\subseteq\varphi(\langle A_0\rangle)$. Here $\dim\varphi(\langle B_0\rangle)=\dim\langle B_0\rangle-\dim Y$, and $\dim\varphi(\langle A_0\rangle)\leq\dim\langle A_0\rangle-\dim J_{A_0}$ because $J_{A_0}\subseteq Y$. If $W$ is optimal and $W'\supsetneq W$ had $\delta_\ws(W')\leq\delta_\ws(W)$, adding the two inequalities would give $\delta(W')\leq\delta(W)$.
\end{proof}

\begin{lemma}\label{lem:wslocus}
No optimal point of $V$ lies in $V^\ws$. If $V$ is defined over $\kb$, then
\[
 V^\ws=\bigcup_{J\in\Sigma(V),\,J\neq0}\{v\in V:v+J\subseteq V\}
\]
is Zariski closed.
\end{lemma}

\begin{proof}
If $x\in x+H\subseteq V$ with $\dim H>0$, then $\langle x+H\rangle\subseteq\langle x\rangle+H$, so $\delta(x+H)\leq\delta(x)$. A weakly special $y+J\subseteq V$ lies in a maximal one, $y'+J'$, which is weakly optimal, since $\delta_\ws(y'+J')=0$ and a strictly larger $W'$ with $\delta_\ws(W')\leq0$ would be a larger weakly special subvariety. For $V$ over $\kb$ the set $\Sigma(V)$ is finite by Theorem~\ref{thm:W3}, $J'\in\Sigma(V)$, and $y\in\{v:v+J'\subseteq V\}=\bigcap_{b\in J'}(V-b)$, which is closed.
\end{proof}

\begin{lemma}\label{lem:anclosed}
Let $G'$ be a normalized product with maximal orders, $Y\subseteq G'$ irreducible over $\kb$ and $s$ an integer. Then $Y^{\an,s}$ is Zariski closed.
\end{lemma}

\begin{proof}
Let $Z\subseteq y+H$ be $s$-anomalous. Since $J_Z\subseteq H$, the subvariety $Z$ is $s$-anomalous with $J_Z$ in place of $H$. Let $Z'\supseteq Z$ be maximal among the irreducible subvarieties of $Y$ with $\dim Z'-\dim J_{Z'}\geq\dim Z-\dim J_Z$. Then $Z'$ is weakly optimal, so $J:=J_{Z'}\in\Sigma(Y)$, and $\dim Z'\geq\dim Z+\dim J-\dim J_Z\geq e_J:=\max(1,s+\dim J-n+1)$. Conversely a component through $y$ of $Y\cap(y+J)$ of dimension at least $e_J$ is $s$-anomalous. So
\[
 Y^{\an,s}=\bigcup_{J\in\Sigma(Y)}\{y\in Y:\dim_y(Y\cap(y+J))\geq e_J\},
\]
a finite union. With $f_N$ as in Proposition~\ref{prop:quotient} for $J$, the dimension $\dim_y(Y\cap(y+J))$ is the local dimension at $y$ of the fibre of $f_N|_Y$, because the other cosets of $J$ in $y+\ker f_N$ are closed and miss $y$. It is upper semicontinuous in $y$ \cite[(13.1.3)]{grothendieck-1966-ega-iv-3}.
\end{proof}

The next lemma is an analogue of a theorem of Daw and Ren \cite[Theorem~8.3]{daw-ren-2018-hyperbolic-ax-schanuel}.

\begin{lemma}[projection]\label{lem:projection}
Let $Y\subseteq G$ be irreducible over $\kb$, $W\in\Opt(Y)$ with $0<\dim W<\dim Y$, and $J=J_W$. Let $f=f_N\circ\pi:G\to G_J$, with $f_N$ from Proposition~\ref{prop:quotient} for the special subgroup $\pi(J)$ of $\Gn$, so that $G_J$ is a sub-product of $\Gn$ of dimension $n-\dim J$. By generic flatness \cite[(6.9.1)]{grothendieck-1965-ega-iv-2} let $U\subseteq Y_1:=\overline{f(Y)}$ be dense open such that $Y_0=Y\cap f^{-1}(U)\to U$ is flat of relative dimension $\varrho$. Then either $W\subseteq Y\setminus Y_0$, or $f(W)$ is a point $z\in\Opt_0(Y_1)$ and $W$ is an irreducible component of $Y\cap f^{-1}(z)$.
\end{lemma}

\begin{proof}
The group $J$ is the identity component of $\pi^{-1}(\pi(J))_\red$ and $\ker f_N$ is a finite union of cosets of $\pi(J)$, so $\ker f$ is a finite union of cosets of $J$. Since $W\subseteq w+J$, we have $f(W)=\{z\}$. Suppose that $W$ meets $Y_0$, so that $z\in U$. The component $F\supseteq W$ of $Y\cap f^{-1}(z)$ lies in $w+J\subseteq\langle W\rangle$, so $\delta(F)\leq\delta(W)-(\dim F-\dim W)$, and optimality gives $F=W$. The fibres of the flat map $Y_0\to U$ are equidimensional, so $\dim W=\varrho$.

Let $A_1\ni z$ be irreducible in $Y_1$ with $\dim A_1>0$ and $\delta(A_1)\leq\delta(z)$. By going down, every component of $Y_0\cap f^{-1}(A_1)$ dominates $A_1\cap U$, so it has dimension $\dim A_1+\varrho$ by the dimension formula for flat maps \cite[(6.1.2)]{grothendieck-1965-ega-iv-2}. Let $B_1$ be the one containing $W$, so that $B_1\supsetneq W$. The components of $f^{-1}(\langle A_1\rangle)$ are special of dimension $\dim\langle A_1\rangle+\dim J$ by Lemmas~\ref{lem:normalized}(d) and~\ref{lem:pi}(b), so $\delta(B_1)\leq\delta(z)+\dim J-\dim W$. Now $\langle z\rangle=f(\langle W\rangle)$, because the component of $f^{-1}(\langle z\rangle)$ through $W$ is special and so contains $\langle W\rangle$. Its dimension is $\dim H_W-\dim J$, because $J\subseteq H_W$. So $\delta(B_1)\leq\dim H_W-\dim W=\delta(W)$, against optimality. Hence $z$ is optimal.
\end{proof}

\begin{lemma}[reduction to points]\label{lem:points}
Let $t\geq1$ and suppose that $\Opt(Y')$ is finite for every irreducible $Y'$ over $\kb$ in every product with $\dim\langle Y'\rangle<t$. Then for every irreducible $Y$ over $\kb$ in a product with $\dim\langle Y\rangle=t$, only finitely many members of $\Opt(Y)$ have positive dimension. So $\Opt(Y)$ is finite if and only if $\Opt_0(Y)$ is finite.
\end{lemma}

\begin{proof}
We argue by induction on $\dim Y$. Let $W\in\Opt(Y)$ with $0<\dim W<\dim Y$. Then $J=J_W\in\Sigma(Y)$ by Lemma~\ref{lem:optweak}, a finite set by Theorem~\ref{thm:W3}, and Lemma~\ref{lem:projection} applies. If $W\subseteq Y\setminus Y_0$, then $W$ lies in a component $Y''$ of $Y\setminus Y_0$ and $W\in\Opt(Y'')$ by heredity. Either $\dim\langle Y''\rangle<t$, and the hypothesis applies, or $\dim\langle Y''\rangle=t$, and induction on $\dim Y$ bounds the positive-dimensional members. Otherwise $W$ is a component of a fibre over a point $z\in\Opt_0(Y_1)$, and $\langle Y_1\rangle\subseteq f(\langle Y\rangle)$ has dimension $t-\dim J<t$, because $J\subseteq J_Y\subseteq H_Y$. So finitely many $z$ occur, and each fibre has finitely many components.
\end{proof}

\begin{proposition}[descent to $\kb$]\label{prop:descent}
Let $t\geq0$ and let $G$ be a product. If every irreducible $Y$ over $\kb$ in $G$ with $\dim\langle Y\rangle\leq t$ has finite $\Opt(Y)$, then so does every irreducible $V\subseteq G_\Omega$ with $\dim\langle V\rangle\leq t$.
\end{proposition}

\begin{proof}
We argue by induction on $d=\dim V$, dimension $0$ being trivial. Let $\cV$ be the $\kb$-closure of $V$, the smallest closed subvariety $\cV$ over $\kb$ with $V\subseteq\cV_\Omega$, let $v=\dim\cV$ and $e_V=v-d$. Then $\cV$ is irreducible and $\langle\cV\rangle=\langle V\rangle$, because special subvarieties are defined over $\kb$. So $\Opt(\cV)$ is finite.

Choose a field $K_0\subseteq\Omega$, finitely generated over $\kb$, with $V=V_0\otimes_{K_0}\Omega$ and $V_0$ geometrically irreducible, and an irreducible variety $S$ over $\kb$ with function field $K_0$. Let $e=\dim S$, let $\cX\subseteq G\times S$ be the closure of $V_0$ and $f:\cX\to G$ the projection. For closed $Z$ over $\kb$ we have $V\subseteq Z_\Omega$ if and only if $f(\cX)\subseteq Z$, so $\overline{f(\cX)}=\cV$, and the fibre of $f$ through the generic point $\eta$ of $\cX$ has dimension $e+d-v$ at $\eta$. By \cite[(13.1.3)]{grothendieck-1966-ega-iv-3} the set $U=\{p:\dim_pf^{-1}(f(p))\leq e+d-v\}$ is open and contains $\eta$. Let $E_\eta=(\cX\setminus U)\cap V_0$, of dimension less than $d$.

Let $W\in\Opt(V)$ with $W\neq V$ and $w=\dim W$. By Lemma~\ref{lem:isolation}, $W$ is defined over the algebraic closure of $K_0$ in $\Omega$. Let $W_0$ be the closure of its image in $V_0$, $\xi$ the generic point of $W_0$ and $Z_W=\overline{\{f(\xi)\}}$, of dimension $\rho$. Then $Z_W$ is the $\kb$-closure of $W$, so $Z_W\subseteq\cV\cap\langle W\rangle$, and $\dim_\xi f^{-1}(f(\xi))\geq e+w-\rho$. If $\xi\notin U$, then $W\subseteq(E_\eta)_\Omega$, whose finitely many components are proper in $V$ and do not depend on $W$. If $\xi\in U$, then $\rho\geq e_V+w$. A component $X$ of $\cV\cap\langle W\rangle$ containing $Z_W$ has
\[
 \delta(X)\leq\delta(W)-e_V<\delta(V)-e_V=\delta(\cV).
\]
Take $W^*\supseteq X$ maximal among the irreducible subvarieties of $\cV$ with $\delta(W^*)\leq\delta(X)$. It is optimal and $W^*\neq\cV$, so $V\not\subseteq W^*_\Omega$, while $W\subseteq(Z_W)_\Omega\subseteq W^*_\Omega$. Take the components of $V\cap W^*_\Omega$ for the finitely many $W^*\in\Opt(\cV)$.

So every $W\in\Opt(V)\setminus\{V\}$ lies in one of finitely many proper irreducible subvarieties $V_i\subsetneq V$, and $W\in\Opt(V_i)$ by heredity. Since $\langle V_i\rangle\subseteq\langle V\rangle$, induction gives the finiteness of each $\Opt(V_i)$.
\end{proof}

\section{Bounded height}\label{sec:height}

Throughout this section $G'=\prod_\lambda\psi_\lambda^{n_\lambda}$ is a normalized product with maximal orders, of dimension $n$, and $X\subseteq G'$ is irreducible over $\kb$ of dimension $d\geq1$, with closure $\bar X\subseteq\PP^n$. We follow Habegger's method \cite{habegger-2009-bounded-height}. The section proves Theorem~\ref{thm:bh}, which is all that later sections use.

\subsection{The normalized degree}

For a tuple $\bm=(m_1,\ldots,m_d)$ of rows, each of some block $\lambda(j)$, let $\Delta(\bm)$ be the degree of the field extension given by $f_\bm|_X:X\to\A^d$, inseparable part included, and $\Delta(\bm)=0$ if this map is not dominant.

For finitely many rows $b^{(1)},\ldots,b^{(k)}$ let $Y$ be the normalization of the closure of the graph of $(f_{b^{(1)}},\ldots,f_{b^{(k)}})|_X$ in $\PP^n\times(\PP^1)^k$, a \emph{graph model}. The projection $Y\to\bar X$ is birational. On $Y$ let $H$ be the pullback of $\cO_{\PP^n}(1)$ and $P_b=w_b^*(\infty)$, where $w_b:Y\to\PP^1$ is the coordinate that extends $f_b$. These are nef Cartier divisors, $H$ is base point free, $P_b^2=0$, and if the rows of $\bm$ occur, then $\Delta(\bm)=P_{m_1}\cdots P_{m_d}$ by the projection formula. Intersection numbers of nef divisors are monotone under effective Cartier differences.

\begin{lemma}\label{lem:polar}
On a graph model the divisor $w(b)H-P_b$ is effective Cartier, and if rows $b,b',b+b'$ of one block occur, then $P_{b+b'}\leq P_b+w(b')H$. Consequently
\[
 \prod_{j\in S}P_{m_j}\cdot H^{d-|S|}\leq\deg\bar X\prod_{j\in S}w(m_j)\qquad\text{for }S\subseteq\{1,\ldots,d\},
\]
and $\Delta((c_jm_j)_j)=\prod_j|c_j|^{r_{\lambda(j)}}\Delta(\bm)$ for $c_j\in A\setminus\{0\}$.
\end{lemma}

\begin{proof}
Let $D=w(b)=\deg f_b$, let $F$ be the homogenization of $f_b$ of degree $D$ and $y_0$ the homogenizing coordinate, so that $w_b=F/y_0^D$. For a prime divisor $\Gamma$ of $Y$, $\ord_\Gamma P_b=\max(0,-\ord_\Gamma w_b)\leq D\ord_\Gamma y_0=\ord_\Gamma(DH)$, and the difference is Cartier, hence effective Cartier on the normal variety $Y$. The second claim follows from $\ord_\Gamma P_{b+b'}\leq\max(\ord_\Gamma P_b,\ord_\Gamma P_{b'})$. Replacing the $P_{m_j}$ one at a time by $w(m_j)H$ and using $H^d=\deg\bar X$ gives the product bound. Finally $f_{c_jm_j}=\psi_{\lambda(j),c_j}\circ f_{m_j}$, and $(z_j)\mapsto(\psi_{\lambda(j),c_j}(z_j))$ has degree $\prod_j|c_j|^{r_{\lambda(j)}}$.
\end{proof}

For a tuple of rows with entries in the fields $E_\lambda$ put $\delta_X(\bm)=\Delta((c_jm_j)_j)/\prod_j|c_j|^{r_{\lambda(j)}}$, with $c_j\in A\setminus\{0\}$ clearing denominators. This is well defined by Lemma~\ref{lem:polar}.

\begin{proposition}\label{prop:continuity}
If $|m_j|\leq1$ and $|e_j|\leq\eta\leq1$ for all $j$, then
\[
 |\delta_X(\bm+\mathbf e)-\delta_X(\bm)|\leq\deg\bar X\bigl((1+\eta^{r_{\min}})^d-1\bigr),\qquad r_{\min}=\min_\lambda r_\lambda .
\]
Hence $\delta_X$ extends uniquely to a continuous function of tuples of rows over the fields $E_{\lambda,\infty}$.
\end{proposition}

\begin{proof}
Clear denominators by one $c$ for all rows and work on a graph model containing all rows $cm_j$, $ce_j$ and $c(m_j+e_j)$. By Lemma~\ref{lem:polar}, $P_{c(m_j+e_j)}\leq P_{cm_j}+w(ce_j)H$, so $\Delta(c(\bm+\mathbf e))\leq\prod_j(P_{cm_j}+w(ce_j)H)$. Expanding and bounding every term that contains $H$ by Lemma~\ref{lem:polar} gives
\[
 \Delta(c(\bm+\mathbf e))\leq\Delta(c\bm)+\deg\bar X\Bigl(\prod_j(w(cm_j)+w(ce_j))-\prod_jw(cm_j)\Bigr).
\]
Divide by $\prod_j|c|^{r_{\lambda(j)}}$. The reverse inequality is the same argument for $(\bm+\mathbf e,-\mathbf e)$. Rows over the $E_\lambda$ are dense in rows over the $E_{\lambda,\infty}$.
\end{proof}

\subsection{Regular matrices and positivity}

A \emph{split} of an integer $s$ is a tuple $S=(s_\lambda)$ with $\sum_\lambda s_\lambda=s$ and $0\leq s_\lambda\leq n_\lambda$. Let $\Reg_S=\prod_\lambda\Reg_{s_\lambda}(\lambda)$, where $\Reg_{s_\lambda}(\lambda)$ is the set of matrices $\Psi_\lambda\in\operatorname{Mat}_{s_\lambda\times n_\lambda}(O_{\lambda,\infty})$ whose reduction modulo the maximal ideal has rank $s_\lambda$ over $\F_\lambda$. It is compact, open and closed in $\prod_\lambda\operatorname{Mat}(O_{\lambda,\infty})$, and its points with entries in the $E_\lambda$ are dense. For $\Psi\in\Reg_S$ with $s\geq d$ let $\delta^{(S)}_X(\Psi)$ be the maximum of $\delta_X$ over the choices of $d$ of the $s$ rows of $\Psi$. It is continuous.

We say that $X$ satisfies \emph{alternative (i)$_s$} if there is a special subgroup $H$ with $\dim_p(X\cap(p+H))\geq\max(1,s+\dim H-n+1)$ for every $p\in X$. Then every point of $X$ lies on an $s$-anomalous subvariety, so $X^{oa,[s]}=\emptyset$. We say that \emph{$\mathrm{Pos}(X,s)$} holds if either $X$ satisfies (i)$_s$, or $\delta^{(S)}_X>0$ on $\Reg_S$ for every split $S$ of $s$. By compactness and continuity, and since there are finitely many splits, for $X$ failing (i)$_s$ the property $\mathrm{Pos}(X,s)$ is equivalent to
\[
 c_3(X,s):=\min_S\inf_{\Reg_S}\delta^{(S)}_X>0 .
\]

\subsection{Approximation of relations}

\begin{lemma}\label{lem:approx}
There is $\rho_\lambda>0$ such that every $z\in E_{\lambda,\infty}$ is $c+z'$ with $c\in B_\lambda$ and $|z'|\leq\rho_\lambda$.
\end{lemma}

\begin{proof}
Let $X_\lambda$ be the smooth projective curve over $\Fq$ with function field $E_\lambda$, of genus $g$, so that $B_\lambda=H^0(X_\lambda\setminus\infty_\lambda,\cO)$. For $m$ with $m\deg\infty_\lambda>2g-2$ we have $H^1(X_\lambda,\cO(m\infty_\lambda))=0$, that is $\A_{E_\lambda}=E_\lambda+\A_{E_\lambda}(m\infty_\lambda)$. Apply this to the adele with component $z$ at $\infty_\lambda$ and $0$ elsewhere. This gives $z=c+a$ with $c\in E_\lambda$ integral at all finite places, so $c\in B_\lambda$, and $|z-c|=|a_\infty|$ is bounded in terms of $m$.
\end{proof}

For a row $b$ of block $\lambda$ and a point $y\in G'(\kb)$ put $\|b\|_y=\hh(f_b(y))^{1/r_\lambda}$. By Section~\ref{ssec:heights}, $\|cb\|_y=|c|\,\|b\|_y$ for $c\in B_\lambda$, $\|b+b'\|_y^{r_\lambda}\leq\|b\|_y^{r_\lambda}+\|b'\|_y^{r_\lambda}$ and $\|b\|_y\leq|b|\,\hh(y)^{1/r_\lambda}$. Hence $|\,\|b\|_y^{r_\lambda}-\|b'\|_y^{r_\lambda}|\leq|b-b'|^{r_\lambda}\hh(y)$, and $\|\cdot\|_y$ extends by homogeneity and continuity to $E_{\lambda,\infty}^{n_\lambda}$ with the same three properties. It vanishes on $R_{y,\lambda}\otimes E_\lambda$, because torsion points have height $0$.

\begin{lemma}\label{lem:approxrel}
Let $L=\operatorname{lcm}_\lambda r_\lambda$, $N\geq1$ and $Q_\lambda=T^{NL/r_\lambda}$, so that $|Q_\lambda|^{r_\lambda}=W:=q^{NL}$ for all $\lambda$, and assume $|Q_\lambda|>\rho_\lambda$. Let $\mathcal F_N$ be the finite set of blockwise matrices $\psi=(\psi_\lambda)$, over all splits $S$, with $\psi_\lambda\in\operatorname{Mat}_{s_\lambda\times n_\lambda}(B_\lambda)$ and $\psi_\lambda/Q_\lambda\in\Reg_{s_\lambda}(\lambda)$. For every $y$ with $s(y)\geq s$ there are a split $S$ of $s$ and $\psi\in\mathcal F_N$ of type $S$ whose rows satisfy $\hh(f_{\psi_j}(y))\leq\rho_*\hh(y)$, with $\rho_*=\max_\lambda\rho_\lambda^{r_\lambda}$ independent of $N$.
\end{lemma}

\begin{proof}
Choose a split with $s_\lambda\leq s_\lambda(y)$. In each block choose $s_\lambda$ independent rows of $R_{y,\lambda}$ forming a matrix $\psi_0$, a maximal minor $R_0$ of largest absolute value, and put $\alpha=R_0^{-1}$. By Cramer's rule $|\alpha\psi_0|\leq1$, and $\alpha\psi_0$ has an identity minor. By Lemma~\ref{lem:approx} choose $\psi_\lambda$ over $B_\lambda$ with $|Q_\lambda\alpha\psi_0-\psi_\lambda|\leq\rho_\lambda$. Since $\rho_\lambda/|Q_\lambda|<1$, the matrix $\psi_\lambda/Q_\lambda$ has the same reduction as $\alpha\psi_0$, so it lies in $\Reg_{s_\lambda}(\lambda)$. The rows of $Q_\lambda\alpha\psi_0$ lie in $R_{y,\lambda}\otimes E_\lambda$, where $\|\cdot\|_y$ vanishes, so for the rows $\delta_j$ of $Q_\lambda\alpha\psi_0-\psi_\lambda$ we get $\|\psi_j\|_y^{r_\lambda}\leq\|\delta_j\|_y^{r_\lambda}\leq\rho_\lambda^{r_\lambda}\hh(y)$. Elements of $B_\lambda$ of bounded absolute value form a finite set, so $\mathcal F_N$ is finite.
\end{proof}

\subsection{The height inequality}

\begin{lemma}[Siu's criterion]\label{lem:siu}
Let $Y$ be a normal projective variety of dimension $d$ over an algebraically closed field, $D$ and $E$ nef Cartier divisors with $E$ base point free, and $\varepsilon\in\mathbb Q_{>0}$ with $D^d>d\varepsilon D^{d-1}E$. Then $D-\varepsilon E$ is big.
\end{lemma}

Over $\mathbb C$ this is \cite[Theorem~2.2.15]{lazarsfeld-2004-positivity-i}. Over an arbitrary field it is \cite[Proposition~5.4]{cutkosky-2015-teissier}, where the volume is a limit by \cite[Theorem~A]{lazarsfeld-mustata-2009-convex-bodies}. Cutkosky's proof refers to \cite[Example~2.2.28]{lazarsfeld-2004-positivity-i} together with the remark that this theory holds over any field, so we recall the proof to check that it works in every characteristic.

\begin{proof}
First let $D$ and $E$ be ample. Choose $E_1,\ldots,E_\ell\in|E|$ successively general. No $E_i$ with $i<k$ contains a component of $E_k$, and $E_k$ has no embedded points, because $Y$ is $S_2$. So $h^0(mD-\sum_{i\leq\ell}E_i)\geq h^0(mD)-\sum_kh^0(E_k,mD|_{E_k})$. By Serre vanishing for $\cO(mD)$ and $\cO(mD-E)$, which does not depend on $k$ since all $E_k$ are linearly equivalent to $E$,
\[
 h^0(E_k,mD)=\chi(mD)-\chi(mD-E)=\frac{D^{d-1}E}{(d-1)!}m^{d-1}+O(m^{d-2})
\]
uniformly in $k$. With $\ell=\varepsilon m$ this gives $\vol(D-\varepsilon E)\geq D^d-d\varepsilon D^{d-1}E$. In general both sides of $\vol(D-E)\geq D^d-dD^{d-1}E$ are continuous on the real N\'eron-Severi space, by the continuity of the volume \cite[Theorem~2.2.44]{lazarsfeld-2004-positivity-i}, whose proof uses only asymptotic Riemann-Roch and the same restriction estimates and so holds in every characteristic. Nef classes are limits of ample classes.
\end{proof}

\begin{proposition}\label{prop:onetuple}
Let $\bm$ be a tuple of $d$ rows with $\Delta(\bm)>0$ and
\[
 \varepsilon(\bm)=\frac{\Delta(\bm)}{2\deg\bar X\sum_j\prod_{i\neq j}w(m_i)} .
\]
There are a dense open $U_\bm\subseteq X$ and a constant $c(\bm)$ with $\sum_jh(f_{m_j}(y))\geq\varepsilon(\bm)h_{\PP^n}(y)-c(\bm)$ for $y\in U_\bm(\kb)$.
\end{proposition}

\begin{proof}
On the graph model of $\bm$ put $\cA=\sum_jP_{m_j}$. Since $P_{m_j}^2=0$, we have $\cA^d=d!\,\Delta(\bm)$, and by Lemma~\ref{lem:polar}, $\cA^{d-1}H\leq(d-1)!\deg\bar X\sum_j\prod_{i\neq j}w(m_i)$. So $d\varepsilon(\bm)\cA^{d-1}H\leq\frac12\cA^d$, and Lemma~\ref{lem:siu} shows that $\cA-\varepsilon(\bm)H$ is big. Choose $m\geq1$ with $m\varepsilon(\bm)\in\mathbb Z$ and an effective divisor $E'$ linearly equivalent to $m(\cA-\varepsilon(\bm)H)$. By the Weil height machine over $\kb$ \cite[Chapter~2]{bombieri-gubler-2006-heights}, $h_\cA-\varepsilon(\bm)h_H\geq-O(1)$ outside $\Supp E'$, $h_\cA=\sum_jh(w_{m_j})+O(1)$ and $h_H=h_{\PP^n}+O(1)$. Let $U_\bm$ be the part of $X$ over which $Y\to\bar X$ is an isomorphism, minus the image of $\Supp E'$. It is dense.
\end{proof}

\begin{theorem}\label{thm:bhpos}
Let $s\geq0$ and assume $\mathrm{Pos}(Y,s)$ for every irreducible $Y\subseteq X$ of positive dimension. Then the points $y\in X^{oa,[s]}(\kb)$ with $s(y)\geq s$ have bounded canonical height.
\end{theorem}

\begin{proof}
We argue by induction on $\dim X$, dimension $0$ being trivial. If $X$ satisfies (i)$_s$, then $X^{oa,[s]}=\emptyset$. This covers $s<d$, with $H=G'$. If $s=n$, the points are torsion. So let $d\leq s\leq n-1$ with (i)$_s$ failing, and $c_3=c_3(X,s)>0$. Choose $N$ with $|Q_\lambda|>\rho_\lambda$ and $c_3W/(2d\deg\bar X)\geq2nd\rho_*$, and let $U$ be the intersection of the sets $U_\bm$ of Proposition~\ref{prop:onetuple} over the finitely many tuples $\bm$ of $d$ rows of members of $\mathcal F_N$ with $\Delta(\bm)>0$. For $y\in U$ with $s(y)\geq s$ take $\psi$ from Lemma~\ref{lem:approxrel}. Since $\psi/Q\in\Reg_S$, there are $d$ rows $\bm$ of $\psi$ with $\delta_X((m_j/Q_{\lambda(j)})_j)\geq c_3$. Then $\Delta(\bm)=W^d\delta_X((m_j/Q_{\lambda(j)})_j)\geq c_3W^d$ and $w(m_j)\leq W$, so $\varepsilon(\bm)\geq c_3W/(2d\deg\bar X)\geq2nd\rho_*$. Lemma~\ref{lem:approxrel}, the bound $|\hh-h|\leq c$ and Proposition~\ref{prop:onetuple} give
\[
 d\rho_*\hh(y)\geq\sum_j\hh(f_{m_j}(y))\geq\varepsilon(\bm)\bigl(\hh(y)/n-c\bigr)-c(\bm)-dc\geq2d\rho_*\hh(y)-\varepsilon(\bm)c-c(\bm)-dc,
\]
which bounds $\hh(y)$ on $U$. Write $X\setminus U=\bigcup_kY_k$ with $\dim Y_k<d$. A point of $X^{oa,[s]}\cap Y_k$ lies on no $s$-anomalous subvariety of $Y_k$, because such a subvariety is $s$-anomalous in $X$, so it lies in $Y_k^{oa,[s]}$, and induction applies.
\end{proof}

\subsection{Positivity for curves}

\begin{lemma}\label{lem:dirichlet}
Let $\Gamma$ be a lattice in $V=E_{\lambda,\infty}^m$, that is a discrete cocompact projective $B_\lambda$-submodule of rank $m$, let $u\in V\setminus\{0\}$ and $\varepsilon>0$. There are $\gamma\in\Gamma\setminus\{0\}$ and $c\in E_{\lambda,\infty}$ with $|\gamma-cu|<\varepsilon$.
\end{lemma}

\begin{proof}
By Riemann-Roch the elements of $\Gamma$ of norm at most $R$ form an $\Fq$-vector space of dimension at least $e_\lambda m\log_qR-c_\Gamma$. Their images in $V/E_{\lambda,\infty}u$ lie in a ball of radius $c'R$, and the quotient of that ball by the ball of radius $\varepsilon$, both being $O_{\lambda,\infty}$-modules for a sup norm in a basis, has $\Fq$-dimension at most $e_\lambda(m-1)\log_q(c'R/\varepsilon)+c''$. For large $R$ the $\Fq$-linear map from the first space to this quotient has a nonzero element in its kernel.
\end{proof}

\begin{proposition}\label{prop:poscurves}
Let $C\subseteq G'$ be an irreducible curve over $\kb$ and $s\geq1$. Then $\mathrm{Pos}(C,s)$ holds.
\end{proposition}

\begin{proof}
We may assume that $C$ fails (i)$_s$. Let $N_{C,\lambda}=\{b\in B_\lambda^{n_\lambda}:f_b|_C\text{ is constant}\}$, a saturated submodule. As in Lemma~\ref{lem:normalized}(e), $\codim J_C=\sum_\lambda\rk N_{C,\lambda}$. Indeed rows spanning the $N_{C,\lambda}$ map $C$ to a point, so $J_C\subseteq(\ker f_N)^0$, and rows annihilating the $E$-rational space of $J_C$ are constant on $C\subseteq y+J_C$. For a curve, (i)$_s$ means $C\subseteq p+H$ with $\dim H\leq n-s$, so $C$ fails (i)$_s$ if and only if $\sum_\lambda\rk N_{C,\lambda}<s$.

Let $\infty_1,\ldots,\infty_l$ be the points at infinity of the smooth projective model of $C$ and $e_i(b)$ the pole order of $f_b|_C$ at $\infty_i$. For a row $b$ with $\Delta(b)>0$ we have $\Delta(b)=\deg(f_b|_C)=\sum_ie_i(b)$. Moreover $e_i(\psi_{\lambda,c}\circ g)=|c|^{r_\lambda}e_i(g)$, because the leading term of $\psi_{\lambda,c}$ has degree $|c|^{r_\lambda}$, $e_i(g+g')\leq\max(e_i(g),e_i(g'))$, and $e_i$ takes integer values. So $\mu_i=e_i^{1/r_\lambda}$ is ultrametric, $B_\lambda$-homogeneous and at most $c|b|$. It extends continuously to $E_{\lambda,\infty}^{n_\lambda}$ and vanishes on $N_{C,\lambda}\otimes E_{\lambda,\infty}$. Put $\mu=\max_i\mu_i$.

We claim that $\mu$ vanishes only on $N_{C,\lambda}\otimes E_{\lambda,\infty}$. Since $N_{C,\lambda}$ is saturated, it is a direct summand, so the image $\bar\Gamma$ of $B_\lambda^{n_\lambda}$ in $\bar V=E_{\lambda,\infty}^{n_\lambda}/(N_{C,\lambda}\otimes E_{\lambda,\infty})$ is a lattice, and $\mu$ descends to $\bar V$. If $\mu(u)=0$ with $\bar u\neq0$, Lemma~\ref{lem:dirichlet} gives $\bar\gamma\neq0$ in $\bar\Gamma$ and $c$ with $|\bar\gamma-c\bar u|$ so small that a lift $b\notin N_{C,\lambda}$ of $\bar\gamma$ has $\mu(b)\leq\max(\mu(b-cu-\nu'),\mu(cu+\nu'))<1$ for suitable $\nu'\in N_{C,\lambda}\otimes E_{\lambda,\infty}$. But $f_b|_C$ is nonconstant, so some $e_i(b)\geq1$. This proves the claim. On the finite dimensional space $\bar V$ the continuous, homogeneous and positive definite function $\mu$ is bounded below by a constant times the quotient norm, by compactness of the unit sphere. Hence for a single row $b$ of block $\lambda$
\[
 \delta_C(b)=\sum_ie_i(b)\geq\mu(b)^{r_\lambda}\geq c_\lambda\operatorname{dist}(b,N_{C,\lambda}\otimes E_{\lambda,\infty})^{r_\lambda}.
\]
Let $\Psi\in\Reg_S$ for a split $S$ of $s$. Since $\sum_\lambda s_\lambda=s>\sum_\lambda\rk N_{C,\lambda}$, some block has $s_\lambda>\rk N_{C,\lambda}$. The saturated lattice $(N_{C,\lambda}\otimes E_{\lambda,\infty})\cap O_{\lambda,\infty}^{n_\lambda}$ reduces to an $\F_\lambda$-space of dimension $\rk N_{C,\lambda}$, so the reductions of the rows of $\Psi_\lambda$, which are independent, cannot all lie in it, and some row of $\Psi_\lambda$ has distance $1$ from $N_{C,\lambda}\otimes E_{\lambda,\infty}$. For $d=1$, $\delta^{(S)}_C(\Psi)$ is the maximum over single rows, so $\delta^{(S)}_C(\Psi)\geq c_\lambda>0$.
\end{proof}

\subsection{Positivity for points of codimension $n-1$}

For a split $S$ of $n-1$ exactly one block, which we call $\lambda_0$, has $s_{\lambda_0}=n_{\lambda_0}-1$, and the others have $s_\lambda=n_\lambda$. A blockwise matrix $\Psi$ of this type and of full rank has kernel $E_{\lambda_0,\infty}g$ with $g=(g_{\lambda_0},0)$. Write $\cO=B_{\lambda_0}$, $E=E_{\lambda_0}$, $r=r_{\lambda_0}$ and $n'=d_{\lambda_0}$.

For a hypersurface $X$, so that $d=n-1$ and $\Psi$ has $d$ rows, put
\[
 \varepsilon_X(g)=\delta_X(\Psi)\Big/\Bigl(|\omega(\Psi_{\lambda_0})|^r\prod_{\lambda\neq\lambda_0}|\det\Psi_\lambda|^{r_\lambda}\Bigr),
\]
where $\omega(\Psi_{\lambda_0})$ is the vector of maximal minors. This depends only on the line of $g$. Indeed $\omega(R\Psi_{\lambda_0})=\det R\cdot\omega(\Psi_{\lambda_0})$, and $\delta_X(R\Psi)=\prod_\lambda|\det R_\lambda|^{r_\lambda}\delta_X(\Psi)$ for blockwise invertible $R$. For rational $R$ and integral $\Psi$ this holds because $f_{R\Psi}=f_R\circ f_\Psi$ and the \'etale isogeny $f_R$ has degree
\[
 \#\ker f_R=\prod_\lambda\#(B_\lambda/\det R_\lambda)^{d_\lambda}=\prod_\lambda|\det R_\lambda|^{r_\lambda},
\]
since the cokernel of $R_\lambda$ has $0$-th Fitting ideal $(\det R_\lambda)$ and $\ker f_{R_\lambda}\cong\Hom_{B_\lambda}(\operatorname{coker}R_\lambda,\psi_\lambda)$. The general case follows by continuity (Proposition~\ref{prop:continuity}). With a continuous local choice of $\Psi$, the function $\varepsilon_X$ is continuous in $g$, and on $\Reg_S$ the normalizing factor is $1$.

\paragraph{Hahn series.} Let $\mathcal D=\kb((\tau^{-1}))$ be the division ring of series $\sum_{k\leq k_0}a_k\tau^k$ with $\tau a=a^q\tau$, which exists because $\kb$ is perfect. It is complete for the additive degree $\deg\sum a_k\tau^k=\max\{k:a_k\neq0\}$. For $c\in\cO\setminus\{0\}$ we have $\psi_{\lambda_0,c}=\Delta_c\tau^{r\log_q|c|}(1+\varepsilon_c)$ with $\deg\varepsilon_c<0$. So $c\mapsto\psi_{\lambda_0,c}$ extends to $E$, and, being isometric up to the factor $r$, to a continuous ring embedding $\Theta:E_{\lambda_0,\infty}\to\mathcal D$ with $\deg\Theta(c)=r\log_q|c|$.

Let $\kappa$ be the perfect closure of $\kb(p_1,\ldots,p_n)$ with independent indeterminates $p_i$, and $\cH$ the field of Hahn series $\sum_{e\in\mathbb Q}c_eY^e$ with $c_e\in\kappa$ whose support has a maximum in every nonempty subset, with valuation $v(\sum c_eY^e)=-\max\{e:c_e\neq0\}$. A series is \emph{positive} if all its exponents are positive. For positive $x$ with support in $(0,s_0]$ and $P=\sum_{k\leq k_0}a_k\tau^k\in\mathcal D$, the family $(a_kx^{q^k})_k$ is summable, since only finitely many $k$ contribute exponents at least $\varepsilon$ for each $\varepsilon>0$. Moreover $P(x)$ is positive, $v(P(x))=q^{\deg P}v(x)$ and $(PQ)(x)=P(Q(x))$. For $w\in E_{\lambda_0,\infty}^{n_{\lambda_0}}$ let $\Theta(w)(Y)\in\cH^n$ be the vector with coordinates $\Theta(w_j)(Y)$ in block $\lambda_0$ and $0$ elsewhere. Then $\Theta(w)(Y)$ is additive in $w$, $f_b(\Theta(w)(Y))=\Theta(b\cdot w)(Y)$ for rows $b$ of block $\lambda_0$, the series $\Theta(c)(Y)$ has leading term a nonzero multiple of $Y^{|c|^r}$, and $\Theta(c)(Y)=0$ only for $c=0$.

Let $X=\{F=0\}$ be an irreducible hypersurface of a sub-product $G''$ of $G'$ that contains coordinates of block $\lambda_0$, with $F$ of degree $D_F$, and let $g\neq0$. Put $E_X(g)=-v(F(p+\Theta(g)(Y)))$. Since $F(p+\Theta(g)(Y))=F(p)+(\text{positive exponents})$ with $F(p)\neq0$, we have $E_X(g)\geq0$, with equality if and only if $F(p+\Theta(g)(Y))=F(p)$. If $F(p+\Theta(g)(Y))=\sum_\beta r_\beta p^\beta$ with Hahn series $r_\beta$ over $\kb$, then $E_X(g)=\max_\beta(-v(r_\beta))$, because the $p_i$ are algebraically independent.

The function $E_X$ is homogeneous: $E_X(cg)=|c|^rE_X(g)$ for $c\in E_{\lambda_0,\infty}^\times$. Indeed write $Z=\Theta(c)(Y)=\beta Y^{D}(1+u)$ with $D=|c|^r$, $\beta\in\kb^\times$ and $v(u)>0$. Fix a homomorphism $e\mapsto\beta^e$ from $\mathbb Q$ to $\kb^\times$ extending $\beta$, and put $Z^e=\beta^eY^{De}(1+u)^e$, with the binomial series for $e\in\mathbb Z_{(p)}$ and the inverse Frobenius for the $p$-part. The family $(c_eZ^e)_e$ is summable for every Hahn series $\sum c_eY^e$. Indeed $Z^e$ has support in $De+S_u$, where $S_u$ is the additive monoid generated by the support of $u$, a set of negative exponents with a maximum in every nonempty subset. By Neumann's lemma \cite{neumann-1949-ordered-division-rings}, $S_u$ has the same property, and every exponent has finitely many representations $De+s$ with $e$ in the support of the series and $s\in S_u$. So $\sigma(\sum c_eY^e)=\sum c_eZ^e$ is a field embedding of $\cH$ over $\kappa$ with $v\circ\sigma=Dv$ and $\sigma(\Theta(g)(Y))=\Theta(g)(Z)=\Theta(cg)(Y)$, and hence $\sigma(F(p+\Theta(g)(Y)))=F(p+\Theta(cg)(Y))$.

\begin{lemma}\label{lem:hahn}
Let $X=\{F=0\}$ be an irreducible hypersurface of a sub-product $G''$ as above, and let $n''$ be the number of coordinates of block $\lambda_0$ in $G''$.
\begin{enumerate}
\item[(a)] For $0\neq g_{\lambda_0}\in\cO^{n''}$ we have $E_X(g)=|g|^r\varepsilon_X(g)$.
\item[(b)] For every $g\neq0$ we have $E_X(g)=|g|^r\varepsilon_X(g)$.
\item[(c)] If $E_X(g)=0$, then $X+H_{R_g}=X$, where $R_g$ is the smallest $E$-rational subspace containing $g_{\lambda_0}$ and $H_{R_g}=e(R_g)$ in block $\lambda_0$. Moreover $\dim H_{R_g}\geq1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\fa\subseteq\cO$ be the ideal generated by the coordinates of $g_{\lambda_0}$, let $M_0$ be an integral matrix whose $n''-1$ rows span $g_{\lambda_0}^\perp$ over $E$, let $\Lambda'$ be its row module and $M$ the blockwise matrix with $M_0$ in block $\lambda_0$ and identity blocks elsewhere. The signed maximal minors of $M_0$ are orthogonal to its rows, so $\omega(M_0)=\beta g_{\lambda_0}$ with $\beta\in E^\times$.

We first compute the kernel. We have $\ker f_M=\ker f_{M_0}$ in block $\lambda_0$, and $\ker f_{M_0}(\kb)\cong\Hom_\cO(Q,\psi_{\lambda_0}(\kb))$ with $Q=\cO^{n''}/\Lambda'\cong T_Q\oplus P$, where $T_Q$ is finite and $P$ is projective of rank one, since $\cO$ is a Dedekind domain. The group $\Hom(P,\psi)$ is divisible, $\Hom(T_Q,\psi)$ is finite, and the identity component of $\ker f_{M_0}$ is divisible of finite index. So it is $\Hom(P,\psi)$, and the index is $\#\Hom(T_Q,\psi)=\#(\cO/\Fitt_0T_Q)^{n'}$, because $\psi(\kb)_\tors\cong\bigoplus_\fp(E_\fp/\cO_\fp)^{n'}$ \cite[Section~4.5]{goss-1996-basic-structures}. The ideal of maximal minors of $M_0$ is $\Fitt_1Q=\Fitt_0(T_Q)\Fitt_1(P)+\Fitt_1(T_Q)\Fitt_0(P)=\Fitt_0T_Q$, and it equals $\beta\fa$. So the index is $\#(\cO/\fa)^{n'}|\beta|^r$.

Next, $H_g:=(\ker f_{M_0})^0$ equals $f_g(\psi_{\lambda_0})$, because both are connected of dimension one and $f_m\circ f_g=\psi_{m\cdot g}=0$ for the rows $m$. The map $f_g:\psi_{\lambda_0}\to H_g$ is \'etale with kernel $\psi[\fa]$ of order $\#(\cO/\fa)^{n'}$. For the generic point $p$ the zero scheme of $F(p+f_g(y))$ has length $E_X(g)$, since $\Theta(g)(Y)=f_g(Y)$ for integral $g$, and it is the pullback of $X\cap(p+H_g)$ under $f_g$. So $E_X(g)=\#\psi[\fa]\cdot\ell$, where $\ell$ is the length of $X\cap(p+H_g)$. The generic fibre of $f_M|_X$ is the union of the $[\ker f_M:H_g]$ translates $X\cap(p+t+H_g)$, so $\Delta(M)=[\ker f_M:H_g]\ell$, and both sides vanish if $f_M|_X$ is not dominant. Hence
\[
 \varepsilon_X(g)=\frac{\Delta(M)}{|\omega(M_0)|^r}=\frac{\#\psi[\fa]\,|\beta|^r\ell}{|\beta|^r|g|^r}=\frac{E_X(g)}{|g|^r}.
\]

(b) Both sides are homogeneous of degree $r$, so let $|g|=1$. For $N\geq1$ write $T^Ng=g_N+h$ with $g_N$ integral (Lemma~\ref{lem:approx}) and $|h|\leq\rho_{\lambda_0}$, so that $|g_N|=q^N$ for large $N$. Let $Q(p,y)=F(p+f_{g_N}(y))$, of degree at most $D_F$ in $p$. Then $F(p+\Theta(T^Ng)(Y))=Q(p+\Theta(h)(Y),Y)$ with $v(p_i+\Theta(h)(Y)_i)\geq-\max(1,\rho_{\lambda_0}^r)$, so the ultrametric inequality gives $E_X(T^Ng)\leq E_X(g_N)+D_F\max(1,\rho_{\lambda_0}^r)$, and the substitution $p\mapsto p-\Theta(h)(Y)$ gives the reverse inequality. With $E_X(T^Ng)=q^{rN}E_X(g)$ and (a), $|E_X(g)-\varepsilon_X(g_N)|\leq D_F\max(1,\rho_{\lambda_0}^r)q^{-rN}$, and $\varepsilon_X(g_N)\to\varepsilon_X(g)$ by continuity.

(c) By homogeneity $E_X(ag)=0$ for $a\in A$, so every point of $\Gamma_g=\{\Theta(ag)(Y):a\in A\}$ lies in $S(\cH)$, where $S=\{z:F(y+z)=F(y)\}$ is the stabilizer of $X$, a closed subgroup scheme over $\kb$. Put $S_A=\bigcap_{a\in A}\Phi_a^{-1}(S)$, a finite intersection by Noetherianity. It is a closed subgroup scheme with $\Phi_b(S_A)\subseteq S_A$ and $\Gamma_g\subseteq S_A(\cH)=(S_A)_\red(\cH)$. Over the perfect field $\kb$, $(S_A)_\red$ is a smooth subgroup stable under $\Phi(A)$, and its identity component $S^0$ is special, $S^0=(\ker f_M)^0$ for a blockwise $M$ over the $B_\lambda$, by Lemma~\ref{lem:normalized}(b) and Proposition~\ref{prop:quotient}. The component group is a finite \'etale $\kb$-scheme, so its $\cH$-points are its finitely many $\kb$-points, and the additive map $a\mapsto[\Theta(ag)(Y)]$ from $A$ to it has a nonzero $a$ in its kernel. Then $\Theta(Mag)(Y)=f_M(\Theta(ag)(Y))=0$, so $Mg=0$. Every row of $M$ is an $E$-rational vector orthogonal to $g$, hence to $R_g$, so $H_{R_g}\subseteq S^0\subseteq S$. As $g\neq0$, $\dim H_{R_g}\geq1$. The Zariski closure of $\Gamma_g$ itself need not be a group, which is why $S_A$ is used.
\end{proof}

\begin{lemma}\label{lem:twoineq}
\begin{enumerate}
\item[(a)] For blockwise $C$ and $\Psi$ of a split $S$ of $s\geq d$,
\[
 \delta_X(C\Psi)\leq\binom sd\,d!\,\prod_j|c_j|^{r_{\lambda(j)}}\,\delta^{(S)}_X(\Psi),
\]
where $c_j$ are the rows of $C$.
\item[(b)] For a blockwise integral $B$ such that $f_B|_X$ is generically finite onto $X_B=\overline{f_B(X)}$, we have $\delta_X(\Psi'B)=\deg(f_B|_X)\,\delta_{X_B}(\Psi')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are continuous, so let $C$ and $\Psi$ be rational and, after scaling, integral. If $\dim\overline{f_\Psi(X)}<d$, both sides vanish. Otherwise let $X'=\overline{f_\Psi(X)}$ and $\mu=\deg(X\to X')$, so that $\Delta_X(C\Psi)=\mu\Delta_{X'}(C)$ and $\Delta_X(\varpi\Psi)=\mu\Delta_{X'}(\varpi)$ for each choice $\varpi$ of $d$ coordinates. On a graph model of $X'$, for every prime divisor $\Gamma$ and every row $c$ of block $\lambda$, $\ord_\Gamma P_c\leq\max_i|c_i|^{r_\lambda}\ord_\Gamma P_{e_i}$, so $P_c\leq\sum_i|c_i|^{r_\lambda}P_{e_i}$. Multiplying out and using $P_{e_i}^2=0$ leaves only injective index maps, at most $\binom sd d!$ of them, each with coefficient at most $\prod_j|c_j|^{r_{\lambda(j)}}$. This bound is homogeneous under rowwise scaling, so it survives the reduction to integral $C,\Psi$ and the passage to the limit. (b) We have $f_{M'B}=f_{M'}\circ f_B$ for integral $M'$, degrees multiply, and both sides are continuous in $\Psi'$.
\end{proof}

\begin{theorem}\label{thm:posn1}
Let $X\subseteq G'$ be irreducible with $1\leq d\leq n-1$, $S$ a split of $n-1$ and $\Psi\in\Reg_S$ with kernel $g$ in block $\lambda_0$. If $\delta^{(S)}_X(\Psi)=0$, then $X+H_{R_g}=X$, so $X$ satisfies (i)$_{n-1}$ with $H=H_{R_g}$. In particular $\mathrm{Pos}(X,n-1)$ holds.
\end{theorem}

\begin{proof}
Let $\cT$ be a transcendence basis of $\kb(X)$ among the coordinate functions, so $|\cT|=d$. For a coordinate $y_j\notin\cT$ let $B$ be the coordinate projection onto $\cT\cup\{y_j\}$, a blockwise matrix over $\Fq$ of rank $d+1$. Then $f_B|_X$ is generically finite and $X_B$ is a hypersurface of a sub-product.

We first show $X_B+H_{R_{Bg}}=X_B$. If $Bg=0$, every row of $B$ lies in $g^\perp$, the blockwise row space of $\Psi$, so every $d\times n$ matrix with rows among those of $B$ is $C\Psi$ with $C$ blockwise, and Lemma~\ref{lem:twoineq}(a) gives $\delta_X=0$ on it. By Lemma~\ref{lem:twoineq}(b), $\delta_{X_B}$ vanishes at the coordinate projection onto $\cT$, which is dominant on $X_B$, a contradiction. So $Bg\neq0$, and the blockwise intersection of the row space of $B$ with $g^\perp$ has dimension $d$ and is the row space of $\Psi'B$ for a blockwise $\Psi'$ with kernel $E_{\lambda_0,\infty}Bg$. By Lemma~\ref{lem:twoineq}(a), $\delta_X(\Psi'B)=0$, so $\delta_{X_B}(\Psi')=0$ by Lemma~\ref{lem:twoineq}(b), and $\varepsilon_{X_B}(Bg)=0$. Lemma~\ref{lem:hahn}(b), (c) give $X_B+H_{R_{Bg}}=X_B$. Here $R_{Bg}=BR_g$, because $BR_g$ is rational and contains $Bg$, and if $R''\subsetneq BR_g$ were rational with $Bg\in R''$, then $B^{-1}(R'')\cap R_g$ would be a rational space containing $g$, hence equal to $R_g$.

Next, $f_B(H_{R_g})=H_{BR_g}$, because both are special subgroups with the same Lie algebra (Theorem~\ref{thm:W1}). So $f_B(X+H_{R_g})\subseteq X_B$, and $X^+:=\overline{X+H_{R_g}}$ satisfies $\dim f_B(X^+)\leq d$ for every such $B$. If $\dim X^+>d$, some coordinate $y_j$ makes $\cT\cup\{y_j\}$ algebraically independent on $X^+$, and then $\dim f_B(X^+)=d+1$ for the corresponding $B$, a contradiction. So $X^+=X$.
\end{proof}

\begin{theorem}[bounded height]\label{thm:bh}
Let $G'$ be a normalized product with maximal orders of dimension $n$.
\begin{enumerate}
\item[(a)] For every irreducible $X\subseteq G'$ over $\kb$, the points $x\in X\setminus X^\ws$ with $\codim\langle x\rangle\geq n-1$ have bounded canonical height.
\item[(b)] For every irreducible curve $C\subseteq G'$ over $\kb$ and every $s\geq1$ with $\dim J_C\geq n-s+1$, the points $x\in C$ with $\codim\langle x\rangle\geq s$ have bounded canonical height.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:normalized}(e), $\codim\langle x\rangle=s(x)$. (a) An $(n-1)$-anomalous $Z\subseteq y+H$ has $\dim Z\geq\dim H$, so $Z=y+H$ is a positive-dimensional weakly special subvariety, and conversely. So $X^{oa,[n-1]}=X\setminus X^\ws$. Property $\mathrm{Pos}(Y,n-1)$ holds for every positive-dimensional $Y\subseteq X$ by Theorem~\ref{thm:posn1}, and if $Y=G'$, then $X=G'=X^\ws$. Theorem~\ref{thm:bhpos} applies. (b) A positive-dimensional $s$-anomalous subvariety of $C$ is $C$ itself and requires $C\subseteq y+H$ with $\dim H\leq n-s$, which is impossible since $J_C\subseteq H$. So $C^{oa,[s]}=C$. Proposition~\ref{prop:poscurves} and Theorem~\ref{thm:bhpos} apply.
\end{proof}

\section{Large Galois orbits}\label{sec:galois}

In this section and the next, $G'$ is a normalized product with maximal orders and $K$ is a finite extension of $k$ over which all $\psi_\lambda$ and all their endomorphisms are defined. Enlarging $K$ by a finite extension changes separable degrees of points by at most a bounded factor, so we may enlarge $K$ when needed.

For $x\in G'(\kb)$ let the \emph{complexity} $\cx(x)$ be the minimum of $\max(|N|,|a|)$ over all blockwise matrices $N$ over the $B_\lambda$ whose rows lie in the $R_{x,\lambda}$ and form $E_\lambda$-bases of the spaces $R_{x,\lambda}\otimes E_\lambda$, and all $a\in A\setminus\{0\}$ that kill a torsion point $t$ with $x\in t+(\ker f_N)^0$. By Lemma~\ref{lem:normalized}(e) such pairs exist, and then $\langle x\rangle=t+(\ker f_N)^0$. Matrices over the $B_\lambda$ with entries of bounded absolute value form a finite set, and $G'[a]$ is finite. So points of bounded complexity have only finitely many special closures.

\begin{lemma}\label{lem:multiplicity}
Let $V\subseteq G'$ be geometrically irreducible over $K$. There is $N_0=N_0(V)$ such that for every $P\in V(\kb)$ and every special subgroup $H$ for which $P$ is an isolated point of $V\cap(P+H)$, the local intersection multiplicity $\ell(P,H)=\operatorname{length}\cO_{G',P}/(I_V+I_{P+H})$ is at most $N_0$.
\end{lemma}

\begin{proof}
Let $\exp$ be the formal exponential of $G'$ at $0$, with coefficients in $K$, and $\fm=(w_1,\ldots,w_n)$. Completing at $P$ and translating, $\ell(P,H)$ is the length of $\kb[[z]]/(I_V(P+z)+I_{\hat H})$. The formal germ $\log(\hat H)$ is the linear space $\Lie H$. Indeed it is smooth with tangent space $\Lie H$ and stable under multiplication by $\theta$, because $H$ is stable under $\Phi_T$ and $\log\circ\Phi_T=\theta\log$. Writing it as the graph of $f=\sum_{j\geq2}f_j$ with $f_j$ homogeneous of degree $j$, the identity $f(\theta t)=\theta f(t)$ gives $\theta^jf_j=\theta f_j$, so $f=0$, since $\theta$ is not a root of unity. So $\ell(P,H)$ is the length of $\kb[[w]]/(J_P+(\ell_1,\ldots,\ell_c))$, with $J_P=I_V(P+\exp(w))$ and linear forms $\ell_i$ cutting out $\Lie H$.

For an ideal $J$ of colength $e\leq\infty$, the length of $\kb[[w]]/(J+\fm^j)$ increases strictly with $j$ until it reaches $e$, by Nakayama's lemma. So $e\geq M$ if and only if $\dim\kb[[w]]/(J+\fm^M)\geq M$. For fixed $c$ and an affine chart of the Grassmannian of subspaces of codimension $c$, the image of $J_P+(\ell)$ in $\kb[w]/\fm^M$ is spanned by vectors whose coordinates are polynomials in $P$ and in the chart coordinates. So the set $Z_M$ of pairs $(P,L)$ with $\dim\kb[[w]]/(J_P+(\ell)+\fm^M)\geq M$ is closed. The $Z_M$ decrease, so they stabilize at some $Z_{M_0}$, which is the set of pairs with infinite colength. For isolated $P$ the colength is finite, so $\ell(P,H)<M_0$. Take the maximum over the finitely many $c$ and charts.
\end{proof}

\begin{corollary}\label{cor:insep}
Let $V\subseteq G'$ be geometrically irreducible over $K$. Every optimal point $P$ of $V$ satisfies $[K(P):K]_\insep\leq N_0(V)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:isolation}, $P$ is isolated in $V\cap\langle P\rangle$, and $\langle P\rangle=t+H=P+H$ with $t$ torsion and $H=(\ker f_N)^0$ for some $N$ over the $B_\lambda$. The map $f_N$ is a smooth homomorphism over $K$ (Proposition~\ref{prop:quotient}), so $H$ is defined over $K$, and $t$ is separable over $K$. So the finite scheme $V\cap(t+H)$ near $P$ is defined over a finite separable extension $K'$ of $K$, and its component at $P$ has geometric length $\ell(P,H)\leq N_0$. For a finite local $K'$-algebra with residue field $\kappa$ and length $\ell_0$, the geometric points over it number $[\kappa:K']_\sep$ and have equal lengths, and the total length is $\ell_0[\kappa:K']$, so each has length at least $[\kappa:K']_\insep$. Hence $[K(P):K]_\insep=[K'(P):K']_\insep\leq N_0$.
\end{proof}

\begin{proposition}\label{prop:galoisblock}
Let $\psi=\psi_\lambda$ with $B=B_\lambda$, $r=r_\lambda$, $e=e_\lambda$ and $d=d_\lambda$, and let $y\in\psi^{n_\lambda}(\kb)$ with $\hh(y)\leq h_0$ and $D=[K(y):K]$. There are $c,\kappa>0$, depending only on $\psi$, $K$ and $n_\lambda$ and not on $y$ or $h_0$, with $\cx(y)\leq c(1+h_0)^\kappa D^\kappa$.
\end{proposition}

\begin{proof}
Let $s=s(y)$ and $R_y=R_{y,\lambda}$. If $y$ is torsion, then $R_y=B^{n_\lambda}$, and we take $N=I$ and go to the torsion step below with $F=\mathrm{id}$ and $e'=1$.

\emph{Short relations.} For $b\notin R_y$ the point $f_b(y)\in\psi(K(y))$ is not torsion and has degree at most $[K:k]D$ over $k$, so \cite[Theorem~1.8]{bosser-galateau-2019-lower-bounds} gives $\|b\|_y\geq\lambda_1:=(c_\psi([K:k]D)^{-\kappa_1})^{1/r}$ with $\kappa_1=4r^2+5$. On $W=E_\infty^{n_\lambda}/(R_y\otimes E_\infty)$ the function $\|\cdot\|_y$ of Section~\ref{sec:height} descends, and it is homogeneous and $r$-subadditive. It is also positive definite. Indeed the image of $B^{n_\lambda}$ is a lattice, since $R_y$ is saturated and hence a direct summand, and a nonzero $u$ with $\|u\|_y=0$ would give, by Lemma~\ref{lem:dirichlet}, a nonzero lattice point $\gamma$ with $\|\gamma\|_y<\lambda_1$, a contradiction. Let $\mathfrak B_\xi=\{b\in B^{n_\lambda}:|b|\leq q^\xi\}$, an $\Fq$-space of dimension between $n_\lambda(e\xi-c_B)$ and $n_\lambda(e\xi+1)$ by Riemann-Roch, and let $I$ be its image in $W$. Elements of $I$ have $\|\cdot\|_y\leq\rho:=q^\xi h_0^{1/r}$, and nonzero ones have $\|\cdot\|_y\geq\lambda_1$. The sets $w+\{\|u\|_y<2^{-1/r}\lambda_1\}$ with $w\in I$ are disjoint and lie in $\{\|u\|_y\leq2\rho\}$, where we may assume $\lambda_1\leq\rho$. Multiplication by $c\in E_\infty$ scales Haar measure on $W\cong E_\infty^{n_\lambda-s}$ by $|c|^{e(n_\lambda-s)}$, and the value group of $E_\infty$ is $q^{(f/e)\mathbb Z}$ with $f$ the residue degree. Comparing measures gives $\#I\leq(4q^{f/e}\rho/\lambda_1)^{e(n_\lambda-s)}$. Hence $\dim_{\Fq}(\mathfrak B_\xi\cap R_y)\geq\dim\mathfrak B_\xi-\log_q\#I$. If these vectors spanned an $E$-space of dimension at most $s-1$, a projection to $s-1$ coordinates would inject them into a space of dimension at most $(s-1)(e\xi+1)$. This is impossible once $e\xi$ exceeds $e(n_\lambda-s)\log_q(4q^{f/e}h_0^{1/r}/\lambda_1)+n_\lambda c_B+s$. So $R_y$ contains $s$ independent rows, forming $N$, of size at most $X:=c_1((1+h_0)^{1/r}D^{\kappa_1/r})^{n_\lambda-s}$.

\emph{Torsion.} Let $F=f_N$. Its kernel is cut out by $s$ equations of degree at most $X^r$, so by the Bezout inequality \cite{heintz-1983-definability} it has at most $X^{rs}$ components, and the finite $A$-module $\ker F/(\ker F)^0$ is killed by some $e'\in A$ with $|e'|\leq X^{rs}$. The point $\tau'=F(y)\in\psi^s(K(y))$ is torsion. Let $\fa_j\subseteq B$ be the annihilator of its $j$-th coordinate. Since $B$ is maximal, the Tate module $T_\fq\psi$ is free of rank $d$ over $B_\fq$, and the centralizer of $B$ is $\prod_\fq\mathrm{GL}_d(B_\fq)$. By \cite[Theorem~0.2]{pink-rutsche-2009-adelic-openness} the image of $\Gal(K^\sep/K)$ in it is open, of finite index $c_\psi$. The points of $\psi[\fa_j]\cong(B/\fa_j)^d$ with annihilator exactly $\fa_j$ form one $\mathrm{GL}_d(B/\fa_j)$-orbit of size at least $N(\fa_j)^{d-1}\varphi_B(\fa_j)\geq c_\varepsilon N(\fa_j)^{1-\varepsilon}$, where $\varphi_B(\fa)=\#(B/\fa)^\times$. So the Galois orbit of $\tau'_j$ has at least $c_\varepsilon c_\psi^{-1}N(\fa_j)^{1-\varepsilon}$ and at most $D$ elements, and the annihilator $\fa$ of $\tau'$ has $N(\fa)\leq\prod_jN(\fa_j)\leq(c'D)^{s/(1-\varepsilon)}$. The $A$-module $B/\fa$ has $N(\fa)$ elements, so some $a\in A\cap\fa$ has $|a|\leq N(\fa)$. As in Lemma~\ref{lem:normalized}(e), $\Phi_{e'a}(y)\in(\ker F)^0$ and $y\in t+(\ker F)^0$ with $\Phi_{e'a}(t)=0$. So $\cx(y)\leq\max(X,X^{rs}N(\fa))$, which is polynomial in $1+h_0$ and $D$.
\end{proof}

\begin{theorem}[large Galois orbits]\label{thm:galois}
Let $V\subseteq G'$ be geometrically irreducible over $K$. There are $c,\kappa>0$ such that every optimal point $x$ of $V$ with $\hh(x)\leq h_0$ satisfies $\cx(x)\leq c(1+h_0)^\kappa[K(x):K]_\sep^\kappa$.
\end{theorem}

\begin{proof}
We have $R_{x,\lambda}=R_{x_\lambda}$, so taking $N=\operatorname{diag}(N_\lambda)$ and $a=\prod_\lambda a_\lambda$ from Proposition~\ref{prop:galoisblock} in each block gives $\cx(x)\leq\prod_\lambda\cx(x_\lambda)$. Each $x_\lambda$ has $\hh(x_\lambda)\leq\hh(x)$ and $[K(x_\lambda):K]\leq[K(x):K]\leq N_0(V)[K(x):K]_\sep$ by Corollary~\ref{cor:insep}.
\end{proof}

\section{The rigid count}\label{sec:count}

This section counts optimal points of bounded height and controlled complexity, using the rigid analytic counting theorem of Binyamini and Kato. Let $G'$ and $K$ be as in Section~\ref{sec:galois}, let $V\subseteq G'$ be geometrically irreducible over $K$ of dimension $d\geq1$, and let $v$ be a place of $K$ above $\infty$. For each block fix an $A$-basis $\omega_{\lambda,1},\ldots,\omega_{\lambda,r_\lambda}$ of the period lattice $\Lambda_\lambda$ of $\psi_\lambda$ and a $k$-basis $\varepsilon_{\lambda,1},\ldots,\varepsilon_{\lambda,e_\lambda}$ of $E_\lambda$ inside $B_\lambda$. The $\omega_{\lambda,i}$ are linearly independent over $k_\infty$, because an $A$-lattice is discrete and finitely generated. Let $F_v$ be a finite extension of $K_v$ containing all $\iota(\varepsilon_{\lambda,j})$ and all $\omega_{\lambda,i}$.

\subsection{The theorem of Binyamini and Kato}

We use the counting theorem of Binyamini and Kato \cite[Theorem~5.1.3]{binyamini-kato-2025-rigid-pila-wilkie} in a structural form that is not stated there. We state it as Theorem~\ref{thm:BK} and derive it from their theorem and from two results of their paper on which its proof rests. We use the numbering of arXiv:2203.10530v2, which agrees with that of the published version.

For a closed polydisc $\Delta\subseteq\Cinf^m$ with centre $c$ and polyradius $\rho\in|\Cinf^\times|^m$, let $\cO(\Delta)$ be the affinoid algebra of power series in the variables $(f_i-c_i)/\rho_i$ whose coefficients tend to $0$. For an ideal $\fq$ of $\cO(\Delta)$ let $V(\fq)\subseteq\Delta$ be its zero set. An \emph{irreducible analytic subset of $\Delta$ of dimension $b$} is a set $V(\fq)$ with $\fq$ prime and $\cO(\Delta)/\fq$ of Krull dimension $b$. The \emph{Zariski closure} of a set $S\subseteq\Cinf^m$ is the common zero set of all polynomials that vanish on $S$. The \emph{height} of $y\in k^m$ is $H(y)=\max_iq^{\max(\deg a_i,\deg b_i)}$, where $y_i=a_i/b_i$ with coprime polynomials $a_i,b_i$ in $\theta$. With $t=1/\theta$, so that $k_\infty=\Fq((t))$, the number $\log_qH(y)$ is the height used by Binyamini and Kato \cite[Section~5.1]{binyamini-kato-2025-rigid-pila-wilkie}.

\begin{theorem}\label{thm:BK}
Let $F'\subseteq\Cinf$ be a finite extension of $k_\infty$, and let $X$ be the common zero set, in the closed unit polydisc of $\Cinf^N\times\Cinf^m$ with coordinates $(y,f)$, of finitely many power series in $(y,f)$ with coefficients in $F'$ tending to $0$. For every $\varepsilon>0$ there are $C>0$ and integers $c_0,N_l\geq0$ with the following property. Let $\alpha\in k_\infty^N$ with $|\alpha|\leq1$, let $X_\alpha=\{f:(\alpha,f)\in X\}$, and let $\mathrm{Ht}\geq1$. Then the points of $X_\alpha$ in $k^m$ of height at most $\mathrm{Ht}$ are covered by at most $C\mathrm{Ht}^\varepsilon$ sets $P$, called \emph{pieces}, each of which satisfies (a) or (b).
\begin{enumerate}
\item[(a)] $P$ has at most $c_0$ elements.
\item[(b)] There are an integer $b\geq1$ and Zariski closed sets $Z_1,\ldots,Z_{N_l}\subseteq\Cinf^m$ of dimension $b$ such that every $p\in P$ lies on an irreducible analytic subset $V(\fq)$ of dimension $b$ of the closed unit polydisc, with $V(\fq)\subseteq X_\alpha$, whose Zariski closure is one of the $Z_a$.
\end{enumerate}
\end{theorem}

In (b) the number of the sets $V(\fq)$ is not bounded. Only the number of their Zariski closures is.

\begin{proof}[Derivation from \cite{binyamini-kato-2025-rigid-pila-wilkie}]
Let $O$ be the ring of integers of $\mathbb Q(\zeta_{q-1})$ and $\fp$ a prime of $O$ above $p$. Its residue field is $\Fq$, so $k_\infty=\Fq((t))$ is the field $F_\beta$ of a point $\beta$ of $\Spec O((t))$, and $\sigma_\beta=1$ in the notation of \cite[Section~5.1]{binyamini-kato-2025-rigid-pila-wilkie}. The ring of integers of $F'$ is finite over $\Fq[[t]]$, so the algebra of power series in $y$ over $F'$ with coefficients tending to $0$ is an affinoid algebra over $O((t))$. We take it as the base, with the given series as the equations of the total space and with $f$ as the fibre coordinates. The point $\alpha$ is a classical point of the base with residue field $F'$ over $\beta$, and the points of $X_\alpha$ in $k^m$ of height at most $\mathrm{Ht}$ are among the points counted by \cite[Theorem~5.1.3]{binyamini-kato-2025-rigid-pila-wilkie}. The equations are restricted, not overconvergent. So we cover the unit polydisc in $f$ by the $q^m$ discs of radius $|t|$ with centres $c\in\Fq^m$, substitute $f=c+tz$ on each, and obtain families of the type of \cite[Section~5.1]{binyamini-kato-2025-rigid-pila-wilkie} whose root coordinates are still $f$ \cite[Section~5.2.2]{binyamini-kato-2025-rigid-pila-wilkie}. The new fibre coordinates $z$ of a point of $k^m$ lie in $k^m$ and have height at most $q\mathrm{Ht}$.

Fix $\varepsilon>0$ and apply \cite[Theorem~5.1.3]{binyamini-kato-2025-rigid-pila-wilkie} to each of these families. It gives a transformation diagram modelled on a finite rooted tree and a constant $C'$, which we take to be the largest of the constants for the $q^m$ families, such that, for every $\alpha$ and $\mathrm{Ht}$, the counted points of the root fibre over $\alpha$ lift to the fibres $(X_{w_j})_{\alpha_j}$ for at most $C'(q\mathrm{Ht})^\varepsilon$ pairs $(w_j,\alpha_j)$. Here $w_j$ is a leaf and $\alpha_j$ is a classical point over $\alpha$ of the base of that leaf, with residue field $K_j$, a finite extension of $F'(t^{1/N_*})$. The root coordinates $f$ restrict to every leaf. We let the piece $P_j$ be the set of counted points that lift to $(X_{w_j})_{\alpha_j}$, and put $C=q^{m+\varepsilon}C'$. Three properties of the leaves are used. First, every leaf fibre is equidimensional and algebraic in the sense of \cite[Definition~5.1.1]{binyamini-kato-2025-rigid-pila-wilkie}, by \cite[Theorem~5.1.3(b)]{binyamini-kato-2025-rigid-pila-wilkie}. Second, the leaves are leaves of stratified Noether normalizations, so for each leaf $w$ the fibre $(X_w)_{\alpha_j}$ of dimension $d_w$ is finite over a polydisc of dimension $d_w$ over $K_j$, with nilpotent kernel, and is generated as a module by a number $E_w$ of elements that depends only on $w$ \cite[Proposition~3.3.1(b) and Lemma~2.12.2]{binyamini-kato-2025-rigid-pila-wilkie}. The polydisc algebra is a domain, so this map is injective. Third, the edges of the diagram are formal blow-ups of the base, base extensions by $t^{1/d}$, closed immersions, coordinate changes by polynomial automorphisms over $\mathbb Z$ of the unit polydisc, and restrictions to smaller polydiscs \cite[Definitions~3.1.4 and~3.2.1, Proposition~3.2.4 and proof of Proposition~5.1.5]{binyamini-kato-2025-rigid-pila-wilkie}. So the map given by $f$ from the unit polydisc part of a leaf fibre to $X_\alpha\otimes_{F'}K_j$ is a closed immersion composed with a polynomial automorphism and the affine map $f=c+tz$. Put $c_0=N_l=\max_wE_w$ over the finitely many leaves.

If $d_w=0$, the fibre is a $K_j$-algebra of dimension at most $E_w$, so it has at most $E_w$ classical points. Distinct points of $P_j$ have distinct lifts, so $P_j$ satisfies (a).

Let $d_w=b\geq1$. Fix one embedding $\tau:K_j\to\Cinf$ over $F'$, which exists because $\Cinf$ is algebraically closed, and let $L$ be the completed base change of $(X_w)_{\alpha_j}$ along $\tau$. It is an affinoid space over $\Cinf$, finite over a polydisc algebra $T$ of dimension $b$ over $\Cinf$, injectively and with $E_w$ module generators, and it is equidimensional of dimension $b$, since ground field extension preserves these properties \cite[Section~3]{conrad-1999-irreducible-components}. Let $\mathfrak P$ be a minimal prime of $\cO(L)$. Then $T/(\mathfrak P\cap T)\to\cO(L)/\mathfrak P$ is finite and injective, so $T/(\mathfrak P\cap T)$ has dimension $b$ and $\mathfrak P\cap T=0$. Hence the minimal primes of $\cO(L)$ remain prime in $\cO(L)\otimes_T\operatorname{Frac}T$, a vector space of dimension at most $E_w$ over $\operatorname{Frac}T$, which has at most $E_w$ prime ideals. So $L$ has at most $E_w$ irreducible components.

Let $p\in P_j$. Its lift is a classical point of $(X_w)_{\alpha_j}$ whose residue field $K'_p$ is finite over $K_j$. Extending $\tau$ to $K'_p$ gives a point $\tilde p$ of $L$ with $f(\tilde p)=p$, because the coordinates $f$ of the lift lie in $k$. In particular the same $\tau$ serves for all points of $P_j$. Let $C_p$ be an irreducible component of $L$ through $\tilde p$, and let $Z_{C_p}$ be the Zariski closure of $f(C_p)$, which is irreducible. The component $C_p$ lies in the base change along $\tau$ of an irreducible component of $(X_w)_{\alpha_j}$, which is algebraic of dimension $b$ in the coordinates of the leaf. So $C_p$ lies in an algebraic variety of dimension $b$ in these coordinates. The coordinates $f$ differ from them by a polynomial automorphism and an affine map, so $\dim Z_{C_p}\leq b$. The local ring of $C_p$ at $\tilde p$ has dimension $b$, and $f$ is a closed immersion on the unit polydisc part up to automorphisms, so the germ of $f(C_p)$ at $p$ has dimension $b$. An analytic germ inside an algebraic variety has dimension at most that of the variety, so $\dim Z_{C_p}=b$. Let $W$ be the common zero set in the closed unit polydisc of the equations of $X_\alpha$ and of the polynomials vanishing on $Z_{C_p}$. It has dimension at most $b$, by the same fact. Since $\tau$ is the identity on $F'$, the set $f(C_p)$ satisfies the equations of $X_\alpha$, so the germ of $f(C_p)$ at $p$ lies in $W$. Hence $p$ lies on an irreducible component $V(\fq)$ of $W$ of dimension $b$, with $V(\fq)\subseteq X_\alpha$. Its Zariski closure lies in $Z_{C_p}$ and has dimension at least $b$, so it equals $Z_{C_p}$. Let $Z_1,\ldots,Z_{N_l}$ be the sets $Z_{C_p}$ for $p\in P_j$, at most $E_w\leq N_l$ of them, repeated if necessary. If $P_j$ is empty, it satisfies (a). Otherwise it satisfies (b).
\end{proof}

\subsection{Charts and parameters}

Let $x\in G'(\kb)$ with $\langle x\rangle=t+H$, $m=\codim H$, and let $(N,a)$ be a pair realizing $\cx(x)$, with $N_\lambda\in B_\lambda^{s_\lambda\times n_\lambda}$ and $\sum_\lambda s_\lambda=m$. A \emph{chart} is a choice of the $s_\lambda$ and of pivot columns in each block. Choose the pivots so that the first $s_\lambda$ columns of $\iota(N_\lambda)$ form a maximal minor $N_{\lambda,1}$ of largest absolute value, and put $M'_\lambda=\iota(N_{\lambda,1})^{-1}\iota(N_{\lambda,2})$, where $N_{\lambda,2}$ consists of the other columns.

\begin{lemma}\label{lem:parameters}
\begin{enumerate}
\item[(a)] $|M'_\lambda|\leq1$, $\Lie H=\ker[I\mid M']$ blockwise, and $M'_\lambda=\sum_j\varepsilon_{\lambda,j}M'_{\lambda,j}$ with $M'_{\lambda,j}\in k^{s_\lambda\times(n_\lambda-s_\lambda)}$ of absolute value at most $c$ and height at most $c\cx(x)^c$.
\item[(b)] Let $\sigma$ be a $K$-embedding of $K(x)$ into $\Cinf$ through $v$, and $z_\sigma$ a logarithm of $\sigma x$ with $|z_\sigma|\leq R$. There is a unique $u_\sigma\in k^{\sum_\lambda r_\lambda s_\lambda}$ with $[I\mid M']z_\sigma=\Omega_\Lambda u_\sigma$, where $\Omega_\Lambda$ is block diagonal with blocks $(\omega_{\lambda,i})_i$. Moreover $|u_\sigma|\leq cR$, and the denominators of $u_\sigma$ divide $\delta a$ with $\delta=\prod_\lambda N_{E_\lambda/k}(\det N_{\lambda,1})\in A$.
\item[(c)] The point $y_\sigma:=((M'_{\lambda,j})_{\lambda,j},u_\sigma)\in k^{N_1}$, where $N_1=\sum_\lambda e_\lambda s_\lambda(n_\lambda-s_\lambda)+\sum_\lambda r_\lambda s_\lambda$ is the number of parameter coordinates, has multiplicative height at most $c(1+R)^c\cx(x)^c$, where the height is that of Binyamini and Kato with $t=1/\theta$. All conjugates of $x$ share $H$, the chart and $M'_0:=M'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Cramer's rule gives $|M'_\lambda|\leq1$, and row operations over $E_\lambda$ do not change $\ker\iota(N_\lambda)=\Lie H_\lambda$ (Lemma~\ref{lem:normalized}(e)). Since $E_\lambda\otimes_kk_\infty=E_{\lambda,\infty}$, the coordinates in the basis $\varepsilon_{\lambda,j}$ are bounded. The entries of $M'_\lambda$ are ratios $\beta'/\det N_{\lambda,1}$ of minors with $|\beta'|\leq c|N|^n$, and multiplying numerator and denominator by $N(\det N_{\lambda,1})/\det N_{\lambda,1}\in B_\lambda$ writes them with a denominator in $A$ of size at most $c|N|^c$.

(b) We have $\sigma x\in\sigma t+H$ with $\Phi_a(\sigma t)=0$, so $z_\sigma\in w+\Lie H+\Lambda^n$ with $w\in a^{-1}\Lambda^n$ by Theorem~\ref{thm:W1}. Since $\delta M'$ has entries in the $B_\lambda$ and $B_\lambda\Lambda_\lambda\subseteq\Lambda_\lambda$, we get $[I\mid M']z_\sigma\in(\delta a)^{-1}\Lambda^{\sum s_\lambda}$. The $\omega_{\lambda,i}$ form an $A$-basis and are $k_\infty$-independent, which gives existence, uniqueness and the denominator, and norm equivalence on $\bigoplus_ik_\infty\omega_{\lambda,i}$ gives $|u_\sigma|\leq c|[I\mid M']z_\sigma|\leq cR$.

(c) This follows from (a) and (b). All conjugates have special closure $\sigma t+H$, since $H=(\ker f_N)^0$ is defined over $K$.
\end{proof}

\begin{lemma}\label{lem:smalllog}
If $z\in\Cinf$ is reduced for the lattice $\Lambda$ of $\psi_\lambda$, that is $|z|\leq|z-\omega|$ for all $\omega\in\Lambda$, then $|e_{\psi_\lambda}(z)|\geq|z|$. Every $w\in\Cinf$ is $e_{\psi_\lambda}(z)$ with $z$ reduced and $|z|\leq|w|$. Consequently, for every $h_0$ there is $R$ such that for every $x\in G'(\kb)$ with $\hh(x)\leq h_0$, at least half of the $D=[K(x):K]_\sep$ embeddings $\sigma$ of $K(x)$ over $K$ have a logarithm $z_\sigma$ of $\sigma x$ with $|z_\sigma|\leq R$.
\end{lemma}

\begin{proof}
We have $e(z)=z\prod_{\omega\neq0}(1-z/\omega)$. For reduced $z$ each factor has absolute value $1$ if $|\omega|\geq|z|$, and $|z|/|\omega|>1$ if $|\omega|<|z|$. A reduced representative of $z+\Lambda$ exists because $\Lambda$ is discrete. For the second claim, the $D$ embeddings over $K$ through $v$ carry equal weights in the local height at $v$, so $\sum_\sigma\log^+|\sigma x_j|_v\leq cD(1+h(x_j))$ for each coordinate. By Markov's inequality at most $D/(2n)$ embeddings have $|\sigma x_j|_v>R$ for suitable $R$. Take reduced logarithms coordinatewise.
\end{proof}

\subsection{The incidence set and its fibres}

For a chart, $R>0$ and a closed polydisc $\Pi$ over $k_\infty$, of radius $c$ in the coordinates $M'_{\lambda,j}$ and $cR$ in $u$, with radii in $|k^\times|$, put $M'(y)_\lambda=\sum_j\varepsilon_{\lambda,j}M'_{\lambda,j}$ and
\[
 \hat W=\{(y,z)\in\Pi\times B_R^n:\ e_{G'}(z)\in V,\ [I\mid M'(y)]z=\Omega_\Lambda u\}.
\]
It is a Zariski closed subset of a polydisc over $F_v$, because $e_{G'}$ is entire with coefficients in $K_v$. The fibre over $y$ is $Z_R\cap L_y$ with $Z_R=\{z\in B_R^n:e_{G'}(z)\in V\}$ and $L_y$ an affine space of dimension $n-m$. For $m=n$ there are no coordinates $M'$ and $L_y$ is a point.

\begin{lemma}\label{lem:posfibres}
Let $L$ be an affine subspace of $\Cinf^n$ of dimension $n-m$ with $m\geq d$, and $Y_1$ an irreducible positive-dimensional analytic subset of $Z_R\cap L$. Then $e_{G'}(Y_1)$ lies in an $m$-anomalous subvariety of $V$, hence in $V^{\an,s}$ for every $s\leq m$.
\end{lemma}

\begin{proof}
Let $a\in Y_1$, let $L_1$ be the smallest $E$-rational subspace with $Y_1\subseteq a+L_1$, and $H_1=H_{L_1}$. By Theorem~\ref{thm:W1}, $e_{G'}(Y_1)\subseteq V\cap(e_{G'}(a)+H_1)$. Let $V'$ be a component of $V\cap(e_{G'}(a)+H_1)$ containing the Zariski closure of $e_{G'}(Y_1)$, which is irreducible and positive-dimensional. With $L_0$ the direction of $L$, the set $W=(a+(L_0\cap L_1))\times V'$ is algebraic and contains $(u,e_{G'}(u))$ for $u\in Y_1$. For the component $Y$ of $\{u:(u,e_{G'}(u))\in W\}$ containing $Y_1$ we have $L_Y\supseteq L_1$, and Theorem~\ref{thm:W4} gives $\dim(L_0\cap L_1)+\dim V'\geq1+\dim H_1$. So
\[
 \dim V'\geq\max(1,1+\dim H_1-(n-m))=\max(1,m+\dim H_1-n+1),
\]
that is, $V'$ is $m$-anomalous. If $H_1=G'$ this would give $\dim V'\geq1+m>d$, so $H_1\neq G'$. The condition becomes weaker as $m$ decreases.
\end{proof}

\begin{lemma}\label{lem:truncation}
Let $s\geq d$ and let $\cA\subsetneq V$ be closed and defined over $K$ with $V^{\an,s}\subseteq\cA$, with ideal generated by $g_1,\ldots,g_l$, where we take $g_1=1$ if $\cA=\emptyset$. For $\delta_0\in|k^\times|$ let $\hat W_{\delta_0}=\bigcup_j\hat W\cap\{|g_j(e_{G'}(z))|\geq\delta_0\}$, a finite union of Laurent domains.
\begin{enumerate}
\item[(a)] For charts with $m\geq s$, all fibres of every piece over all points of $\Pi$ are finite.
\item[(b)] Given $h_0$, there is $\delta_0$ such that for every $x\notin\cA$ with $\hh(x)\leq h_0$, at least $3D/4$ of the $D=[K(x):K]_\sep$ embeddings satisfy $\max_j|g_j(\sigma x)|_v\geq\delta_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A positive-dimensional analytic subset of a fibre contains an irreducible positive-dimensional one inside a small polydisc in the Laurent domain, and Lemma~\ref{lem:posfibres} puts its image in $\cA$, where all $g_j\circ e_{G'}$ vanish, against $|g_j\circ e_{G'}|\geq\delta_0$.

(b) Choose $j$ with $g_j(x)\neq0$. The product formula on $K(x)$, the bounds $|g_j(Q)|_w\leq c_w\max(1,|Q|_w)^{\deg g_j}$ at all places, with $c_w=1$ for almost all $w$, and the equal weights of the embeddings above $v$ give $\sum_\sigma\log|g_j(\sigma x)|_v\geq-cD(1+h(x))$. Each term is at most $c+\deg g_j\log^+|\sigma x|_v$, and $\sum_\sigma\log^+|\sigma x|_v\leq cD(1+h(x))$. So at most $c'D(1+h_0)/\log(1/\delta_0)\leq D/4$ embeddings have $|g_j(\sigma x)|_v<\delta_0$ when $\delta_0$ is small.
\end{proof}

\subsection{Finite presentation over $k_\infty$-points}

\begin{theorem}\label{thm:finitepres}
Let $D_0$ be a closed polydisc over $k_\infty$ in coordinates $y\in\A^{N_1}$ with radii in $|k^\times|$, $B$ a closed polydisc over $F_v$ in coordinates $z$, normalized to radius $1$, $X\subseteq(D_0\otimes F_v)\times B$ Zariski closed with ideal $I$, and $p:X\to D_0\otimes F_v$ the projection. Suppose that $p^{-1}(y_0)$ is finite for every $y_0\in D_0(k_\infty)$. Then there are finitely many pairwise disjoint closed balls $U_1,\ldots,U_l$ covering $D_0(k_\infty)$, centred at points of $k^{N_1}$ with radii in $|k^\times|$, such that for each $i$ the following holds.
\begin{enumerate}
\item[(1)] $X_i=X\cap p^{-1}(U_i\otimes F_v)\to U_i\otimes F_v$ is finite, and $\cO(X_i)$ is generated over $\cO(U_i\otimes F_v)$ by at most $c_1$ elements.
\item[(2)] $p(X_i)$ is Zariski closed in $U_i\otimes F_v$, and its $k_\infty$-points are those of a closed $k_\infty$-analytic subset of $U_i$, cut out by the $k_\infty$-components, in a $k_\infty$-basis of $F_v$, of its equations.
\item[(3)] Every fibre of $p$ over a point of $U_i\otimes F_v$ has at most $c_1$ points.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $y_0\in D_0(k_\infty)$. The fibre algebra $B_0=\cO((D_0\otimes F_v)\times B)/(I+(y-y_0))$ is an affinoid algebra with finitely many maximal ideals, hence finite dimensional over $F_v$ by Noether normalization \cite{bgr-1984}. If $B_0=0$, then $1=g+\sum_l(y_l-y_{0,l})Q_l$ with $g\in I$. Otherwise let $h_k\in F_v[Z]$ be the minimal polynomial of the image of $z_k$. Its roots are coordinates of fibre points, of absolute value at most $1$, so $h_k\in\cO_{F_v}[Z]$, and $h_k(z_k)=g_k+\sum_l(y_l-y_{0,l})Q_{kl}$ with $g_k\in I$. Let $M$ bound the Gauss norms of the $Q$'s, choose $\eta\in|k^\times|$ with $\eta M<1$, and let $U$ be the ball of radius $\eta$ about $y_0$, recentred at a point of $k^{N_1}$ by density of $k$. On $U\times B$ the series $\epsilon_k=\sum_l(y_l-y_{0,l})Q_{kl}$ has Gauss norm at most $\tau_0=\eta M<1$, and $h_k(z_k)-\epsilon_k$ lies in the ideal $I_U$ of $X\cap p^{-1}(U)$. In the empty case $1-\epsilon\in I_U$ is a unit, so $X\cap p^{-1}(U)=\emptyset$.

Otherwise, dividing $P\in\cO(U\otimes F_v)\langle z\rangle$ successively by the monic integral polynomials $h_k(z_k)$ gives $P=\sum_kQ_kh_k(z_k)+R'$ with $R'$ reduced, that is of degree less than $\deg h_k$ in each $z_k$, and $\|Q_k\|,\|R'\|\leq\|P\|$. So $P\equiv R'+P_1$ modulo $I_U$ with $\|P_1\|\leq\tau_0\|P\|$. Iterating, $P-\sum_jR'_j$ is a limit of elements of $I_U$, hence lies in $I_U$, because ideals of affinoid algebras are closed \cite{bgr-1984}. So the reduced monomials generate, $X\cap p^{-1}(U)\to U$ is finite, its image is the zero set of the kernel of $\cO(U\otimes F_v)\to\cO(X\cap p^{-1}(U))$ by lying over, and fibres have at most $\prod_k\deg h_k$ points. Finitely many such balls cover the compact set $D_0(k_\infty)$, and ultrametric balls are nested or disjoint. For (2), write $g=\sum_le_lg_l$ in a $k_\infty$-basis $(e_l)$ of $F_v$. For $y\in U(k_\infty)$ we have $g(y)=0$ if and only if all $g_l(y)=0$.
\end{proof}

\subsection{Strata and branches}

A Laurent piece $\hat W\cap\{|g_j(e_{G'}(z))|\geq\delta_0\}$ is Zariski closed in a larger polydisc after adding a coordinate $w$ with $w\,g_j(e_{G'}(z))=1$ and $|w|\leq\delta_0^{-1}$, where $\delta_0\in|k^\times|$. This coordinate is part of the fibre coordinates. Apply Theorem~\ref{thm:finitepres} in this form to a Laurent piece $X$ with $D_0=\Pi$ and fix one ball $U$, so that $X_U\to U$ is finite. Put $\cS_0=p(X_U)$, with its reduced structure, $X^{(j)}=X_U\cap p^{-1}(\cS_j)$, reduced, and
\[
 \cS_{j+1}=\Sing(\cS_j)\cup\bigcup\{p(C):C\text{ a component of }X^{(j)}\text{ such that }p(C)\text{ is not a component of }\cS_j\}.
\]
Here $\cS_j$ is made geometrically reduced after a finite purely inseparable extension of the base field \cite[Lemma~3.3.1(2)]{conrad-1999-irreducible-components} and decomposed into geometrically irreducible components after a finite separable extension \cite[Lemma~3.4.1 and Theorem~3.4.2]{conrad-1999-irreducible-components}, and $\Sing$ is the non-smooth locus. Each piece of $\cS_{j+1}$ is closed and contains no component of $\cS_j$, so the sequence terminates by Noetherianity \cite{bgr-1984}. The strata depend only on $X_U$, and each is defined over a finite extension of $k_\infty$.

\begin{lemma}\label{lem:dominance}
Let $y\in\cS_j\setminus\cS_{j+1}$, let $x\in X_U$ lie over $y$, and let $\Gamma$ be an irreducible analytic germ at $y$ inside $\cS_j$. There is an irreducible analytic germ $\Gamma'$ at $x$ in $X^{(j)}$ with $p(\Gamma')=\Gamma$ and $\dim\Gamma'=\dim\Gamma$.
\end{lemma}

\begin{proof}
The point $y$ is a smooth point of $\cS_j$, so it lies on a unique component $\cT$, of dimension $s'$. Let $C$ be a component of $X^{(j)}$ through $x$. Since $y\notin\cS_{j+1}$, $p(C)$ is a component of $\cS_j$ through $y$, so $p(C)=\cT$ and $\dim C=s'$, because $C\to\cT$ is finite and onto. We work in the analytic local rings. The analytic local ring $\cO_{C,x}$ of the irreducible affinoid $C$ is equidimensional of dimension $s'$, because affinoid algebras and their analytic local rings are excellent \cite[Theorem~1.1.3]{conrad-1999-irreducible-components} and the local rings of an irreducible excellent space are equidimensional. The map $\cO_{\cT,y}\to\cO_{C,x}$ is finite, and $\cO_{\cT,y}$ is a regular domain of dimension $s'$, since $y$ is smooth. For a minimal prime $\fp$ of $\cO_{C,x}$, the map $\cO_{\cT,y}\to\cO_{C,x}/\fp$ is finite with kernel a prime of coheight $s'$, hence $0$. Lying over and incomparability give, over the prime of $\Gamma$, a prime of the same coheight, and this is $\Gamma'$.
\end{proof}

\begin{proposition}[Ax-Lindemann with an inequality]\label{prop:AL}
Let $\sigma x$ be an optimal point of $V$ with $\langle\sigma x\rangle=\sigma t+H$, let $\ell_0(z)=[I\mid M'_0]z$, so that $\Lie H=\ker\ell_0$, and let $X\subseteq Z_R$ be an irreducible analytic germ at a logarithm $z_\sigma$ of $\sigma x$. Then it is impossible that $\dim X\geq1$ and $\dim\overline{\ell_0(X)}^{\mathrm{Zar}}\leq\dim X$.
\end{proposition}

\begin{proof}
Suppose otherwise. Let $e=\dim X$ and $e_F=\dim\overline{\ell_0(X)}^{\mathrm{Zar}}\leq e$. Let $L_1$ be the smallest $E$-rational space with $X\subseteq z_\sigma+L_1$, $H_1=H_{L_1}$, $\hat Z$ the Zariski closure of $X$ and $\kappa_1=\dim(L_1\cap\Lie H)=\dim(H_1\cap H)^0$. Since $\hat Z\subseteq(z_\sigma+L_1)\cap\ell_0^{-1}(\overline{\ell_0(X)})$ and $\ell_0$ on $z_\sigma+L_1$ has kernel of dimension $\kappa_1$, we have $\dim\hat Z\leq e_F+\kappa_1$. Let $V'$ be a component of $V\cap(\sigma x+H_1)$ containing $e_{G'}(X)$, and $Y'$ a component of $\{u:(u,e_{G'}(u))\in\hat Z\times V'\}$ containing $X$. Then $L_{Y'}\supseteq L_1$, and Theorem~\ref{thm:W4} gives $e_F+\kappa_1+\dim V'\geq e+\dim H_1$, so $\dim V'\geq\dim H_1-\kappa_1$. If $H_1\subseteq H$, then $e_{G'}(X)$ is a positive-dimensional subset of $V\cap(\sigma t+H)$ through $\sigma x$, against Lemma~\ref{lem:isolation}. Otherwise $\dim V'\geq1$, and a component $X_3$ of $V\cap(\sigma t+H+H_1)$ containing $V'$ strictly contains $\sigma x$ and has
\[
 \delta(X_3)\leq\dim H+\dim H_1-\kappa_1-\dim V'\leq\dim H=\delta(\sigma x),
\]
against optimality.
\end{proof}

\begin{lemma}\label{lem:branch}
In Lemma~\ref{lem:dominance} let $x=x_\sigma=(y_\sigma,z_\sigma)$, and let $\Gamma\subseteq\{M'=M'_0\}$ have dimension $b\geq1$ and Zariski closure of dimension $b$, with $u\mapsto\Omega_\Lambda u$ nonconstant on $\Gamma$. Then a germ $X$ as in Proposition~\ref{prop:AL} with $\dim X\geq1$ and $\dim\overline{\ell_0(X)}^{\mathrm{Zar}}\leq\dim X$ exists.
\end{lemma}

\begin{proof}
Let $\Gamma'$ be the branch of Lemma~\ref{lem:dominance} and $\bar\Gamma$ the Zariski closure of $\Gamma$, of dimension $b$. Let $\varphi_0=\dim_{y_\sigma}(\bar\Gamma\cap(y_\sigma+\ker\Omega_\Lambda))\leq b-1$, with $\ker\Omega_\Lambda$ taken in the $u$-coordinates. Choose a linear subspace $N'$ of codimension $\varphi_0$ in the $u$-coordinates, generic among those for which $\bar\Gamma\cap(u_\sigma+N')\cap(u_\sigma+\ker\Omega_\Lambda)$ is isolated at $y_\sigma$ and every component of $\bar\Gamma\cap(u_\sigma+N')$ through $y_\sigma$ has dimension $b-\varphi_0$. Let $\Gamma''$ be a component of $\Gamma'\cap p_u^{-1}(u_\sigma+N')$ at $x_\sigma$ of dimension at least $b-\varphi_0\geq1$, and $B_{N'}$ the component of $\bar\Gamma\cap(u_\sigma+N')$ containing $p_u(\Gamma'')$. The projection to $z$ is finite on $\Gamma''$, because $z$ determines $\Omega_\Lambda u=\ell_0(z)$ and the fibre lies over the isolated point $y_\sigma$. So $X:=\mathrm{pr}_z(\Gamma'')\subseteq Z_R$ is a germ at $z_\sigma$ of dimension at least $b-\varphi_0$, and $\ell_0(X)=\Omega_\Lambda(p_u(\Gamma''))\subseteq\Omega_\Lambda(B_{N'})$ with $\Omega_\Lambda$ quasi-finite on $B_{N'}$ at $y_\sigma$, so $\dim\overline{\ell_0(X)}^{\mathrm{Zar}}\leq b-\varphi_0\leq\dim X$. Take a component of $X$ of maximal dimension.
\end{proof}

Let $X$ be a Laurent piece, $U$ one of the balls of Theorem~\ref{thm:finitepres} for $X$, and $\cS_0\supseteq\cS_1\supseteq\cdots$ the strata of $X_U$. Write the parameter coordinates as $y=(M',u)$, with $u\in\Cinf^{N_u}$, $N_u=\sum_\lambda r_\lambda s_\lambda$. Fix $j$ and a point $M'_0$ with coordinates in $k$, and let $(\cS_j)_{M'_0}=\{u:(M'_0,u)\in\cS_j\}$. Let $b\geq1$ and let $Z\subseteq\Cinf^{N_u}$ be Zariski closed of dimension $b$. We say that $u\in k^{N_u}$ is \emph{counted on $Z$} if, with $y=(M'_0,u)$, the following hold.
\begin{enumerate}
\item[(i)] There are an optimal point $\sigma x$ of $V$ with $\langle\sigma x\rangle=\sigma t+H$ and $\Lie H=\ker[I\mid M'_0]$, and a logarithm $z_\sigma$ of $\sigma x$, such that $(y,z_\sigma)\in X_U$ and $y\in\cS_j\setminus\cS_{j+1}$.
\item[(ii)] The point $u$ lies on an irreducible analytic subset $V(\fq)$ of dimension $b$ of a closed polydisc in $\Cinf^{N_u}$, with $V(\fq)\subseteq(\cS_j)_{M'_0}$, whose Zariski closure is $Z$.
\end{enumerate}

\begin{proposition}\label{prop:leaf}
At most one point of $k^{N_u}$ is counted on $Z$. Consequently, if $Z_1,\ldots,Z_{N_l}\subseteq\Cinf^{N_u}$ are Zariski closed of dimension $b$ and every point of a set $T\subseteq k^{N_u}$ is counted on one of them, then $T$ has at most $N_l$ elements.
\end{proposition}

\begin{proof}
Let $u_1$ and $u_2$ be counted on $Z$. Let $\sigma x$, $z_\sigma$ and $V(\fq)\subseteq\Delta$ be the data of (i) and (ii) for $u_1$, put $y_\sigma=(M'_0,u_1)$, $x_\sigma=(y_\sigma,z_\sigma)$ and $\ell_0(z)=[I\mid M'_0]z$, so that $\Lie H=\ker\ell_0$.

\emph{Step 1: a germ of dimension $b$.} The ring $\cO(\Delta)/\fq$ is an affinoid domain of dimension $b$, so its maximal ideals have height $b$ by Noether normalization \cite{bgr-1984}, and its analytic local ring at $u_1$ has dimension $b$. This local ring is equidimensional, because affinoid algebras and their analytic local rings are excellent \cite[Theorem~1.1.3]{conrad-1999-irreducible-components}, as in the proof of Lemma~\ref{lem:dominance}. Let $\Gamma_u$ be an irreducible component of the germ of $V(\fq)$ at $u_1$. It has dimension $b$. Let $\Gamma=\{M'_0\}\times\Gamma_u$, an irreducible analytic germ at $y_\sigma$ of dimension $b$. It lies in $\{M'=M'_0\}$, and it lies in $\cS_j$, because $V(\fq)\subseteq(\cS_j)_{M'_0}$.

\emph{Step 2: the Zariski closure of $\Gamma$ is $\{M'_0\}\times Z$.} Let $g$ and $h$ be polynomials with $gh$ vanishing on $V(\fq)$. By the Nullstellensatz for affinoid algebras over the algebraically closed field $\Cinf$ \cite{bgr-1984}, $gh\in\fq$, so $g\in\fq$ or $h\in\fq$, and $g$ or $h$ vanishes on $V(\fq)$. So the polynomials vanishing on $V(\fq)$ form a prime ideal, and its zero set $Z$ is irreducible, of dimension $b$ by assumption. The Zariski closure $\bar\Gamma_u$ of $\Gamma_u$ lies in $Z$. It has dimension at least $b$. Indeed, the analytic local ring of $\bar\Gamma_u$ at $u_1$ has the same completion as its algebraic local ring, and $\Gamma_u$ is a germ of dimension $b$ inside it, so the local ring of $\bar\Gamma_u$ at $u_1$ has dimension at least $b$. Since $Z$ is irreducible of dimension $b$, we get $\bar\Gamma_u=Z$. So the Zariski closure of $\Gamma$ is $\{M'_0\}\times Z$, of dimension $b$.

\emph{Step 3: $\Omega_\Lambda$ is constant on $\Gamma$.} By (i) the point $x_\sigma$ lies in $X_U$ over $y_\sigma\in\cS_j\setminus\cS_{j+1}$, and $\Gamma$ is an irreducible germ at $y_\sigma$ inside $\cS_j$. Suppose that $u\mapsto\Omega_\Lambda u$ is nonconstant on $\Gamma$. By Steps 1 and 2, $\Gamma\subseteq\{M'=M'_0\}$ has dimension $b\geq1$ and Zariski closure of dimension $b$. Lemmas~\ref{lem:dominance} and~\ref{lem:branch} then give an irreducible analytic germ $X'\subseteq Z_R$ at $z_\sigma$ with $\dim X'\geq1$ and $\dim\overline{\ell_0(X')}^{\mathrm{Zar}}\leq\dim X'$. This contradicts Proposition~\ref{prop:AL}, since $\sigma x$ is optimal. So every coordinate of $\Omega_\Lambda u-\Omega_\Lambda u_1$ vanishes on $\Gamma_u$.

\emph{Step 4: $u_2=u_1$.} The coordinates of $\Omega_\Lambda u-\Omega_\Lambda u_1$ are the polynomials $\sum_{i=1}^{r_\lambda}\omega_{\lambda,i}(u_{\lambda,l,i}-u_{1,\lambda,l,i})$ for each block $\lambda$ and $l=1,\ldots,s_\lambda$. By Step 3 they vanish on $\Gamma_u$, hence on its Zariski closure $Z$ by Step 2. By (ii) for $u_2$, the point $u_2$ lies on a set whose Zariski closure is $Z$, so $u_2\in Z$. Hence $\Omega_\Lambda(u_2-u_1)=0$. The vector $u_2-u_1$ has coordinates in $k\subseteq k_\infty$, and the periods $\omega_{\lambda,i}$ are linearly independent over $k_\infty$, so $u_2=u_1$.

For the second statement, choose for each $u\in T$ an index $a(u)$ such that $u$ is counted on $Z_{a(u)}$. By the first statement the map $u\mapsto a(u)$ is injective, so $T$ has at most $N_l$ elements.
\end{proof}

\subsection{The count}

\begin{theorem}[rigid count]\label{thm:rigid}
Let $s\geq d$, let $\cA\subsetneq V$ be closed with $V^{\an,s}\subseteq\cA$, and let $h_0,c,\kappa>0$. The set $\cP$ of optimal points $x\notin\cA$ of $V$ with $\codim\langle x\rangle\geq s$, $\hh(x)\leq h_0$ and $\cx(x)\leq c[K(x):K]_\sep^\kappa$ is finite.
\end{theorem}

\begin{proof}
Enlarge $K$ so that $\cA$ is defined over $K$, which changes $c$. Fix $\varepsilon>0$. For $x\in\cP$ let $D=[K(x):K]_\sep$. By Lemmas~\ref{lem:smalllog} and~\ref{lem:truncation}(b) at least $D/4$ embeddings $\sigma$ are \emph{counted}, meaning that $|z_\sigma|\leq R$ and $\max_j|g_j(\sigma x)|_v\geq\delta_0$. They use the chart of $H$, among finitely many charts, with $m=\codim H\geq s\geq d$, and their parameter points $y_\sigma$ are $k$-points of $\Pi$ of height at most $\mathrm{Ht}:=c'D^{c''}$ by Lemma~\ref{lem:parameters}. By Lemma~\ref{lem:truncation}(a), Theorem~\ref{thm:finitepres} applies to each Laurent piece, made Zariski closed with the auxiliary coordinate $w$. Fix a Laurent piece $X$ and one of its balls $U$, with centre in $k^{N_1}$ and radius $|e_U|$ for some $e_U\in k^\times$. The $k$-rational affine map that sends $y$ to $(y-y_U)/e_U$, where $y_U$ is the centre of $U$, carries $U$ to the closed unit polydisc and changes the height of points of $k^{N_1}$ by at most a factor depending on $U$. It carries each stratum $\cS_j$ to the common zero set of finitely many power series with coefficients in a finite extension of $k_\infty$ tending to $0$. We apply Theorem~\ref{thm:BK} to it, with base coordinates $M'$, fibre coordinates $u$ and base point the image of $M'_0$, which has coordinates in $k$. If $m=n$, there are no coordinates $M'$ and $N=0$. If the image of $M'_0$ is not in the unit polydisc, no counted point lies in $U$. Each counted $y_\sigma=(M'_0,u_\sigma)$ in $U$ lies in exactly one $\cS_j\setminus\cS_{j+1}$, and we use the pieces of that stratum. So the points $u_\sigma$ lie in at most $C_0\mathrm{Ht}^\varepsilon$ pieces, moved back by the affine map, where $C_0$ depends on $\varepsilon$ and on the finitely many pieces, balls and strata, and absorbs the change of heights. A piece of type (a) contains at most $c_0$ of them. Moving the sets $V(\fq)$ and $Z_a$ of a piece of type (b) back by the affine map gives irreducible analytic subsets of a closed polydisc and Zariski closed sets of the same dimension. So every $u_\sigma$ in such a piece with $y_\sigma\in\cS_j\setminus\cS_{j+1}$ is counted on one of the $N_l$ moved sets $Z_a$, because conjugates of optimal points are optimal, $V$ and the special structure being stable under Galois, and $(y_\sigma,z_\sigma)\in X_U$. By Proposition~\ref{prop:leaf} the piece contains at most $N_l$ of them. Each $y_\sigma$ comes from at most $c_1$ embeddings by Theorem~\ref{thm:finitepres}(3), because distinct embeddings give distinct points $(y_\sigma,z_\sigma)$. So $D/4\leq C_1\mathrm{Ht}^\varepsilon\leq C_2D^{c''\varepsilon}$, and $D$ is bounded once $\varepsilon<1/c''$. Then $\cx(x)$ is bounded, so only finitely many special closures $\langle x\rangle$ occur, and each $x$ is isolated in $V\cap\langle x\rangle$ by Lemma~\ref{lem:isolation}.
\end{proof}

\section{The counting theorem and Manin-Mumford}\label{sec:mm}

\begin{theorem}[counting theorem]\label{thm:counting}
Let $G'$ be a normalized product with maximal orders of dimension $n$, $Y\subsetneq G'$ irreducible over $\kb$ of dimension $d\geq1$, and $s\geq d$ an integer with $Y^{\an,s}\neq Y$, such that the optimal points $x\notin Y^{\an,s}$ of $Y$ with $\codim\langle x\rangle\geq s$ have bounded height. Then there are only finitely many such points. In particular the following hold.
\begin{enumerate}
\item[(i)] $Y$ has only finitely many optimal points $x$ with $\dim\langle x\rangle\leq1$.
\item[(ii)] If $Y=C$ is a curve, $s\geq2$ and $\dim J_C\geq n-s+1$, then $C$ has only finitely many optimal points with $\codim\langle x\rangle\geq s$.
\item[(iii)] $Y$ has only finitely many torsion points that lie on no positive-dimensional special subvariety contained in $Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose $K$ as in Section~\ref{sec:galois} with $Y$ defined over $K$. The set $\cA=Y^{\an,s}$ is closed by Lemma~\ref{lem:anclosed}, and proper. Theorem~\ref{thm:galois} gives $\cx(x)\leq c(1+h_0)^\kappa[K(x):K]_\sep^\kappa$ for the optimal points of height at most $h_0$, and Theorem~\ref{thm:rigid} counts them.

(i) Take $s=n-1$. An $(n-1)$-anomalous $Z\subseteq y+H$ has $\dim Z\geq\dim H$, so $Y^{\an,n-1}=Y^\ws$. Optimal points avoid it by Lemma~\ref{lem:wslocus}, there are none if $Y^\ws=Y$, and their heights are bounded by Theorem~\ref{thm:bh}(a). Here $s=n-1\geq d$ because $Y\neq G'$.

(ii) A positive-dimensional $s$-anomalous subvariety of $C$ is $C$ itself and requires $\dim J_C\leq n-s$, so $C^{\an,s}=\emptyset$, and heights are bounded by Theorem~\ref{thm:bh}(b).

(iii) Take $s=n$. Then $Y^{\an,n}=\emptyset$, since an $n$-anomalous $Z\subseteq y+H$ would need $\dim Z>\dim H$. A torsion point $x$ has $\langle x\rangle=\{x\}$, so it is optimal if and only if it lies on no positive-dimensional special subvariety of $Y$. Torsion points have height $0$.
\end{proof}

\begin{corollary}[Manin-Mumford]\label{cor:MM}
Let $G'$ be a normalized product with maximal orders and $V\subseteq G'$ irreducible over $\kb$ with Zariski dense torsion points. Then $V$ is special.
\end{corollary}

\begin{proof}
We argue by induction on $\dim G'$, and for fixed $G'$ on $\dim V$. If $\dim V=0$, then $V$ is a torsion point, and if $V=G'$ there is nothing to prove. Let $1\leq\dim V<\dim G'$. By Theorem~\ref{thm:counting}(iii) the torsion points on no positive-dimensional special subvariety of $V$ form a finite set $F_0$. A torsion point $y$ on a positive-dimensional special $y+J\subseteq V$ lies in $\{v:v+J'\subseteq V\}$ for some $J'\in\Sigma(V)$ with $J'\neq0$, by the proof of Lemma~\ref{lem:wslocus}. So
\[
 V_\tors\subseteq F_0\cup\bigcup_{J'\in\Sigma(V)\setminus\{0\}}\{v:v+J'\subseteq V\},
\]
a finite union of closed sets, and density gives $V+J=V$ for some special $J\neq0$. Let $f=f_N:G'\to G'_J$ be the quotient map of Proposition~\ref{prop:quotient} onto a sub-product of smaller dimension. It maps torsion points to torsion points, so $Y_1=\overline{f(V)}$ is irreducible with dense torsion and is special by induction, $Y_1=t'+H'$. The fibres of $f|_V$ are the sets $V\cap(v+\ker f)$, which contain $v+J$ and have dimension at most $\dim J$, so $\dim V=\dim Y_1+\dim J$. The components of $f^{-1}(t'+H')$ are special of dimension $\dim H'+\dim J$ by Lemma~\ref{lem:normalized}(d), and the irreducible $V$ lies in their union and has their dimension, so $V$ is one of them.
\end{proof}

\section{Mordell-Lang for curves}\label{sec:ML}

In this section $G'$ is a normalized product with maximal orders and $K$ is a finite extension of $k$ over which all $\psi_\lambda$ and their endomorphisms are defined. For a coordinate $j$ write $\psi_j=\psi_{\lambda(j)}$, $r_j=r_{\lambda(j)}$ and $\Phi_j=\psi_{j,T}=\theta+a_{j,1}\tau+\cdots+a_{j,r_j}\tau^{r_j}$. The Mordell-Lang theorem for finitely generated modules in products of Drinfeld modules is due to Coverdale \cite[Theorem~2]{coverdale-2026-mordell-lang-drinfeld}. We give a proof for curves in normalized products with maximal orders, following his argument, because we need the intermediate statements in this form.

\subsection{Representations at infinity}

\begin{lemma}\label{lem:uniformizer}
For each $\lambda$ there is $Z_\lambda=\sum_{m\leq0}z_m\tau^m$ with $z_m\in K^\sep$, $z_0\neq0$ and $\psi_{\lambda,T}Z_\lambda=Z_\lambda\tau^{r_\lambda}$. Its inverse $Z_\lambda^{-1}=\sum_{a\geq0}b_{-a}\tau^{-a}$ satisfies $b_{-a}^{q^a}\in K^\sep$.
\end{lemma}

\begin{proof}
The coefficient of $\tau^{r}$ gives $a_rz_0^{q^r}=z_0$, which has a nonzero separable solution. For $m<0$ the coefficient of $\tau^{r+m}$ gives $a_rz_m^{q^r}-z_m=c_m$, with $c_m$ a polynomial over $K$ in $z_{m+1},\ldots,z_0$. Each equation is separable, so $z_m\in K^\sep$. The coefficient of $\tau^{-a}$ in $Z_\lambda Z_\lambda^{-1}=1$ gives $z_0b_{-a}=-\sum_{i=1}^az_{-i}b_{-(a-i)}^{q^{-i}}$, and raising to the power $q^a$ gives $b_{-a}^{q^a}\in K^\sep$ by induction.
\end{proof}

So $Z_\lambda^{-1}\psi_{\lambda,a}Z_\lambda=a(\tau^{r_\lambda})\in\Fq((\tau^{-1}))$ for $a\in A$, and $Z_\lambda$ satisfies the condition imposed on the series $u$ in \cite[Section~1.2]{zywina-2016-sato-tate-drinfeld}. Let $\fD_\lambda$ be the centralizer of $\psi_\lambda(E_{\lambda,\infty})$ in $\bar K((\tau^{-1}))$. Let $W_K$ be the Weil group, the group of elements of $\Gal(K^\sep/K)$ that act on $\bar\F_q$ as an integer power $q^{\deg\sigma}$ of Frobenius. For $\sigma\in W_K$ put, following \cite[p.~9]{zywina-2016-sato-tate-drinfeld}, $\rho_\lambda(\sigma)=\sigma(Z_\lambda)\tau^{\deg\sigma}Z_\lambda^{-1}$. It lies in $\fD_\lambda$, and $\rho_\lambda$ is a homomorphism on $W_K$ \cite[Lemma~2.2(v)]{zywina-2016-sato-tate-drinfeld}. For $\sigma$ of Weil degree $0$ we have $\rho_\lambda(\sigma)=\sigma(Z_\lambda)Z_\lambda^{-1}$. Put $\rho_j=\rho_{\lambda(j)}$ and $D_\sigma=\operatorname{diag}(\rho_j(\sigma))$.

The constant field $\F_{q'}$ of $E_\lambda$ lies in $B_\lambda$. Each $\zeta\in\F_{q'}^\times$ gives an automorphism $\psi_{\lambda,\zeta}$, which is the scalar $\zeta$, since the units of $\kb[\tau]$ are constants. So every $\psi_{\lambda,b}$ is a polynomial in $\tau'=x^{q'}$, and $\psi'_\lambda$ is a Drinfeld $B_\lambda$-module of generic characteristic in the sense of Zywina with $\End_{K''}\psi'_\lambda=B_\lambda$ for every finite $K''\supseteq K$. Once $\F_{q'}\subseteq K$, the Weil groups and representations for $\tau$ and $\tau'$ agree, a series admissible for $\psi'_\lambda$ is admissible for $\psi_\lambda$, and $\rho_\lambda$ does not depend on the admissible series \cite[Lemma~2.2(iii)]{zywina-2016-sato-tate-drinfeld}. By \cite[Lemma~2.2(ii)]{zywina-2016-sato-tate-drinfeld}, $\fD_\lambda$ is a central division algebra over $E_{\lambda,\infty}$ of degree $d_\lambda$. By \cite[Theorem~1.1 and Lemma~2.2(iv)]{zywina-2016-sato-tate-drinfeld} applied to $\psi'_\lambda$ over any finite $K''\supseteq K$, the image under $\rho_\lambda$ of the geometric group $W''=\Gal(K^\sep/K''\bar\F_q)$, the elements of $W_{K''}$ of degree $0$, is open in $\cO_{\fD_\lambda}^\times$. So it contains $1+\Phi^{-m}b$ for all $b\in\cO_{\fD_\lambda}$ and large $m$, where $\Phi=\psi_{\lambda,T}$ is central, and $((1+\Phi^{-m}b)-1)((1+\Phi^{-m})-1)^{-1}=b$. Hence the division ring generated by $\rho_\lambda(W'')$ is $\fD_\lambda$, and $\rho_\lambda$ is nontrivial on $W''$. For a place $x$ of $K''$ of good reduction with Frobenius $F_x$, \cite[Lemma~2.3 and Example~2.4]{zywina-2016-sato-tate-drinfeld} give $\Nrd_{\fD_\lambda/E_{\lambda,\infty}}(\rho_\lambda(F_x))=(-1)^{d_\lambda}P_{\lambda,x}(0)$, where $P_{\lambda,x}$ is the characteristic polynomial of Frobenius of the reduction of $\psi'_\lambda$ at $x$.

\begin{lemma}\label{lem:frobnorm}
Let $\cO$ be a Dedekind Drinfeld ring with fraction field $E$, $\chi$ a Drinfeld $\cO$-module of rank $n'$ over a finite field $\kappa$, $\pi_\chi=\tau^h$ with $h=[\kappa:\Fq]$ its Frobenius, $\fp$ the kernel of $\cO\to\kappa$, and $P(X)=m(X)^{n'/\deg m}$ the characteristic polynomial of $\pi_\chi$, where $m$ is the minimal polynomial of $\pi_\chi$ over $E$. Then $(P(0))=\fp^{[\kappa:\kappa(\fp)]}$.
\end{lemma}

\begin{proof}
The algebra $E[\pi_\chi]$ is a field, and the minimal polynomial is irreducible. Through $\chi$, $\kappa[\tau]$ is a right $\cO$-module, finitely generated and torsion free of rank $hn'$. Left multiplication by the central element $\pi_\chi$ is $\cO$-linear, with characteristic polynomial $P^h$ on $\kappa[\tau]\otimes_\cO E$. So for every prime $\fq$ the $\cO_\fq$-length of $\kappa[\tau]/\kappa[\tau]\tau^h$ is $\ord_\fq P(0)^h$. Filter this cokernel by the images of $\kappa[\tau]\tau^i$ for $0\leq i<h$. The $i$-th quotient is $\kappa\tau^i$, on which $b\in\cO$ acts through $\bar b^{q^i}$, a $\kappa(\fp)$-space of dimension $[\kappa:\kappa(\fp)]$. Hence $h\ord_\fp P(0)=h[\kappa:\kappa(\fp)]$ and $\ord_\fq P(0)=0$ for $\fq\neq\fp$.
\end{proof}

So $\Nrd(\rho_\lambda(F_x))\in E_\lambda^\times$ has finite divisor $[\kappa(x):\kappa(\fp_x)]\,\fp_x$ on $B_\lambda$, where $\fp_x$ is the prime below $x$. Let $\mathbb L=F_0((\tau_0^{-1}))$ for a perfect field $F_0\supseteq\bar K$, to be fixed in Section~\ref{ssec:ultra}. It contains every $\fD_\lambda$, since exponents of $\tau$ are $w$ times exponents of $\tau_0$.

\begin{lemma}\label{lem:intertwiner}
Let $i,j$ be coordinates and $0\neq R\in\mathbb L$ with $R\rho_j(\sigma)=\rho_i(\sigma)R$ for all $\sigma\in W''$. Then $r_i=r_j$ and $R\Phi_j=\Phi_iR$.
\end{lemma}

\begin{proof}
Write $\lambda=\lambda(i)$ and $\mu=\lambda(j)$. Conjugation $c(y)=RyR^{-1}$ is an automorphism of $\mathbb L$ preserving $\ord_{\tau_0^{-1}}$. It maps $\rho_j(W'')$ onto $\rho_i(W'')$, hence $\fD_\mu$ onto $\fD_\lambda$, and restricts to an isomorphism of centres $\vartheta:E_{\mu,\infty}\to E_{\lambda,\infty}$. So $d_\lambda=d_\mu$, $\vartheta$ preserves valuations, principal units and roots of unity, it is the identity on $\F_p$, and $\Nrd_{\fD_\lambda}(c(y))=\vartheta(\Nrd_{\fD_\mu}(y))$.

\emph{A simultaneous principal divisor.} Enlarge $K''$ so that every $\psi_\lambda$ has good reduction with integral endomorphisms outside a finite set $S_0$ of places. Let $s\in\F_p(T)$ have a zero of order at least two at $\infty$ and a zero at every prime of $\F_p[T]$ below $S_0$. For $a\in\{1+s,1+Ts\}$, the element $a$ is a principal unit at $\infty$ and a unit at the primes below $S_0$. Let $M=E_\lambda E_\mu\subseteq K''$. For every place $v$ of $M$ in the support of the divisor of $a$ choose a place $x_v$ of $K''$ above $v$ outside $S_0$, let $e_v=[\kappa(x_v):\kappa(v)]$, let $N'$ be a common multiple of the $e_v$, and put $\gamma_a=\prod_vF_{x_v}^{(N'/e_v)\ord_v(a)}$. Its Weil degree is $N'\sum_v\ord_v(a)[\kappa(v):\Fq]=0$, by the product formula and since $a$ is a unit above $\infty$, so $\gamma_a\in W''$. For $l\in\{\lambda,\mu\}$ and a prime $\mathfrak w$ of $B_l$, Lemma~\ref{lem:frobnorm} gives
\[
 \ord_{\mathfrak w}\Nrd(\rho_l(\gamma_a))=N'\sum_{v\mid\mathfrak w}\ord_v(a)[\kappa(v):\kappa(\mathfrak w)]=N'[M:E_l]\ord_{\mathfrak w}(a).
\]
An element of $E_l^\times$ with trivial finite divisor is a constant, because $E_l$ has one place above $\infty$. So $\Nrd(\rho_l(\gamma_a))=\varepsilon_la(\Phi_l)^{N'[M:E_l]}$, with $\varepsilon_l$ a root of unity and $a(\Phi_l)$ the image of $a$ in the centre.

\emph{Comparison.} Applying $c$ to $\rho_j(\gamma_a)$ gives $\varepsilon_\lambda a(\Phi_\lambda)^{N'[M:E_\lambda]}=\vartheta(\varepsilon_\mu)a(\vartheta\Phi_\mu)^{N'[M:E_\mu]}$. Principal units of a local field of characteristic $p$ form a torsion free group, so the roots of unity cancel. Write $N'[M:E_l]=p^{b_l}u_l$ with $p\nmid u_l$. For $a=1+s$ the lowest term of $a^{p^bu}-1$ is $us^{p^b}$, $\ord_{\tau_0^{-1}}s(\Phi_l)=wr_l\ord_\infty(s)$, and $\vartheta$ preserves $\ord_{\tau_0^{-1}}$, so $p^{b_\lambda}r_\lambda=p^{b_\mu}r_\mu$. From $d_\lambda=d_\mu$ we get $r_\lambda/r_\mu=e_\lambda/e_\mu=[M:E_\mu]/[M:E_\lambda]$, hence $u_\lambda=u_\mu$. Since prime-to-$p$ powers are injective on principal units, $a(\Phi_\lambda)^{p^{b_\lambda}}=a(\vartheta\Phi_\mu)^{p^{b_\mu}}$ for both values of $a$. Dividing the two identities gives $\Phi_\lambda^{p^{b_\lambda}}=(\vartheta\Phi_\mu)^{p^{b_\mu}}$.

\emph{No twist.} If $c_0:=b_\lambda-b_\mu>0$, then $\vartheta(\Phi_\mu)=\Phi_\lambda^{p^{c_0}}$, so $\vartheta(\Fq((\Phi_\mu^{-1})))=\Fq((\Phi_\lambda^{-p^{c_0}}))=:F'$. Since $E_\mu/F$ is separable, $E_{\mu,\infty}/\Fq((\Phi_\mu^{-1}))$ is separable, so $E_{\lambda,\infty}/F'$ is separable. But it contains $\Fq((\Phi_\lambda^{-1}))$, which is purely inseparable of degree $p^{c_0}$ over $F'$. The case $c_0<0$ is symmetric. So $b_\lambda=b_\mu$ and $\vartheta(\Phi_\mu)=\Phi_\lambda$, that is $R\Phi_jR^{-1}=\Phi_i$, and $r_\lambda=r_\mu$.
\end{proof}

\subsection{Hasse derivatives}

Let $t_0\in K$ be a separating transcendental element and $D^{(\nu)}$, $\nu\geq0$, the Hasse derivatives with respect to $t_0$. Thus $D^{(\nu)}(x)$ is the coefficient of $U^\nu$ in the Taylor homomorphism $K\to K[[U]]$ with $t_0\mapsto t_0+U$. They extend uniquely to $K^\sep$ by Hensel's lemma, satisfy the Leibniz rule and $D^{(\mu)}D^{(\nu)}=\binom{\mu+\nu}{\mu}D^{(\mu+\nu)}$.

\begin{lemma}\label{lem:hasse}
\begin{enumerate}
\item[(a)] $D^{(\nu)}(x^{p^e})=(D^{(\nu/p^e)}x)^{p^e}$ if $p^e\mid\nu$, and $D^{(\nu)}(x^{p^e})=0$ otherwise.
\item[(b)] The joint constants $\kappa=\{x\in K^\sep:D^{(\nu)}x=0\text{ for all }\nu>0\}$ form the field $\bar\F_q$.
\item[(c)] If $w_1,\ldots,w_l\in K^\sep$ are linearly independent over $\kappa$, the columns $(D^{(\nu)}w_j)_{\nu\geq0}$ are linearly independent over $K^\sep$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The Taylor homomorphism commutes with $p^e$-th powers. (b) If all positive derivatives of $x$ vanish, then modulo $U^{p^m}$ the Taylor map on a finite separable $L'\ni x$, in the basis $1,t_0,\ldots,t_0^{p^m-1}$ of $L'$ over $L'^{p^m}$, is translation of polynomials of degree less than $p^m$. So $x\in L'^{p^m}$ for all $m$, and $\bigcap_mL'^{p^m}$ is the constant field. (c) Take a minimal dependent sublist and a relation $\sum c_jD^{(\nu)}w_j=0$ for all $\nu$, with $c_l=1$. Applying $D^{(\mu)}$ and the Leibniz and iteration rules gives, by induction on $\mu$, $\sum_jD^{(\mu)}(c_j)D^{(\nu)}w_j=0$ for all $\nu$, a shorter relation. So $D^{(\mu)}c_j=0$, $c_j\in\kappa$, and the row $\nu=0$ contradicts independence.
\end{proof}

The same holds in an ultrapower $(K^\sep)^*$ with componentwise $D^{(\nu)}$ for fixed $\nu$ and the field $C^*$ of joint constants, the elements killed by every fixed $D^{(\nu)}$ with $\nu>0$. So a finite list in $(K^\sep)^*$ is $C^*$-independent if and only if the matrix of its derivatives has independent columns, and this rank is attained on finitely many rows. A nonzero minor of a diagonal list stays nonzero. Hence $K^\sep$ and $C^*$ are linearly disjoint over $\kappa$, and every $\sigma\in\Gal(K^\sep/K)$ of Weil degree $0$ extends, as $\sigma\otimes1$, to an automorphism of the compositum $\cL=K^\sep C^*$ fixing $C^*$. We apply this extension only to elements of $\cL$ written as $C^*$-combinations of elements of $K^\sep$.

\begin{lemma}\label{lem:hasseheight}
Let $S$ be a finite set of places of $K$ and fix $\nu$.
\begin{enumerate}
\item[(a)] $h(D^{(\nu)}x)\leq h(x)+O_{\nu,S}(1)$ for $x\in K$ with poles only in $S$.
\item[(b)] $h(D^{(\nu)}x)\leq(1+c_\nu)h(x)+O_\nu(1)$ for all $x\in K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $S_0$ be the set of places that are poles of $t_0$ or at which $t_0-t_0(v)$ is not a uniformizer. At $v\notin S_0$, with uniformizer $\varpi=t_0-c$, $D^{(\nu)}$ acts on expansions by $\varpi^m\mapsto\binom m\nu\varpi^{m-\nu}$, so it preserves the local ring and raises a pole order by at most $\nu$. At $v\in S_0$ the pole order rises by at most a constant $c_{v,\nu}$, by the binomial expansion of $(D_U\varpi/\varpi)^m$ up to order $\nu$. Sum with weights $\deg v$.
\end{proof}

\subsection{The ultrapower and the completed space}\label{ssec:ultra}

Let $\cU$ be a nonprincipal ultrafilter on $\mathbb N$, $M_n\to\infty$ positive reals, $\mathcal K=(\bar K)^*$ and $\mathfrak h(a)=\lim_\cU h(a_n)/M_n\in[0,\infty]$. Put $F_b=\{\mathfrak h<\infty\}$ and $F_0=\{\mathfrak h=0\}$. These are subfields of the algebraically closed field $\mathcal K$ containing the diagonal $\bar K$, and they are relatively algebraically closed in $\mathcal K$ by the root bound $h(\text{root})\leq\sum h(\text{coefficients})+O(1)$. So $F_0$ is algebraically closed and perfect. We have $\mathfrak h(a+b)\leq\mathfrak h(a)+\mathfrak h(b)$, $\mathfrak h(ab)\leq\mathfrak h(a)+\mathfrak h(b)$, $\mathfrak h(ca)=\mathfrak h(a)$ for $c\in F_0^\times$ and $\mathfrak h(a^{p^j})=p^j\mathfrak h(a)$ for $j\in\mathbb Z$. So $\mathcal M=F_b/F_0$ is a metric group with $d([a],[b])=\mathfrak h(a-b)$, and $\widehat{\mathcal M}$ denotes its completion. A monomial $c\tau_0^j$ with $c\in F_0$ acts with Lipschitz constant $p^j$, so $\widehat{\mathcal M}$ is a left module over $\mathbb L=F_0((\tau_0^{-1}))$. In particular every $\psi_{\lambda,b}$ and every $\rho_\lambda(\sigma)$ acts, $\Phi_j$ is invertible, $E_\lambda$ acts through $\psi_{\lambda,b}^{-1}\psi_{\lambda,a}$, and $\tau_0$ is injective on $\widehat{\mathcal M}$.

\subsection{Algebraic independence}

\begin{lemma}\label{lem:truncML}
Let $\Lambda_j\subseteq K$ be finitely generated $A$-modules for the action of $\psi_j$, and let $x=(x_j)\in\mathcal K^g$ with $x_j\in\Lambda_j^*$ and $\mathfrak h(x_j)<\infty$. Let $z_{j,m}$ and $b_{j,-a}$ be the coefficients of $Z_{\lambda(j)}$ and $Z_{\lambda(j)}^{-1}$. There are $Y_j,c_{j,a}\in(K^\sep)^*$ with $\mathfrak h(Y_j)<\infty$ and $\mathfrak h(c_{j,a})=0$ such that
\[
 u_{j,N}=\sum_{a,i\geq0,\ a+i\leq N}z_{j,-i}\,c_{j,a}^{q^{-i}}\,Y_j^{q^{-a-i}},\qquad s_{j,N}=x_j-u_{j,N}
\]
satisfy the following.
\begin{enumerate}
\item[(i)] $u_{j,N},s_{j,N}\in K^*$, the $s_{j,N}$ have poles in a fixed finite set $S$ of places of $K$ containing the places above $\infty$, and $\mathfrak h(s_{j,N})\leq\mathfrak h(Y_j)q^{-N}/(q-1)$.
\item[(ii)] Every $c_{j,a}^{q^{-i}}$ and every $Y_j^{q^{-e}}$, for fixed $e\geq0$, lies in $C^*$, so $u_{j,N}$ lies in the $C^*$-span of $z_{j,0},\ldots,z_{j,-N}$ inside $\cL$.
\item[(iii)] For $\sigma$ of Weil degree $0$, extended to $\cL$, $\mathfrak h(\sigma u_{j,N})<\infty$ and $[\sigma u_{j,N}]\to\rho_j(\sigma)[x_j]$ in $\widehat{\mathcal M}$ as $N\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
The quotient $\Lambda_j/\Phi_j^k\Lambda_j$ is finite. Fix representatives, and for each $k$ a bound $B_k$, valid for all $j$, for their heights, for the sum of the heights of the coefficients of $\Phi_j^k$, for the error in $h(\Phi_j^ky)=q^{r_jk}h(y)+O_k(1)$, and for $q^{r_jk}h(b_{j,-a}^{q^a})$ with $a\leq k$. Let $k_n$ be maximal in $[1,n]$ with $kB_k\leq M_n$, or $1$ if there is none. Then $k_n\to\infty$ along $\cU$ and all these costs are $o(M_n)$. One sequence $k_n$ serves all coordinates. Write $x_{j,n}=\Phi_j^{k_n}(y_{j,n})+b_{j,n}$ with $b_{j,n}$ a representative, so that $q^{r_jk_n}h(y_{j,n})\leq h(x_{j,n})+o(M_n)$, and put $Y_j=(y_{j,n}^{q^{r_jk_n}})_n$ and $c_{j,a}=(b_{j,-a}^{q^{r_jk_n}})_n$. Since $\Phi_j^k=Z\tau^{r_jk}Z^{-1}$, the coefficient of $\tau^{r_jk-\ell}$ in $\Phi_j^k\in K[\tau]$ is $\sum_{a+i=\ell}z_{j,-i}b_{j,-a}^{q^{r_jk-i}}\in K$. For $r_jk_n\geq N$ the top $N+1$ terms of $\Phi_j^{k_n}(y_{j,n})$ form the $n$-th component of $u_{j,N}$, so $u_{j,N}\in K^*$, and $s_{j,N}$ is $b_{j,n}$ plus the remaining terms, each a coefficient of $\Phi_j^{k_n}$ times $y^{q^{r_jk_n-\ell}}$ with $\ell>N$. The local ultrametric bound gives $\mathfrak h(s_{j,N})\leq\sum_{\ell>N}q^{-\ell}\mathfrak h(Y_j)$. All these elements are integral outside the poles of the generators and of the coefficients of the $\Phi_j$, including the places above $\infty$. This proves (i).

(ii) The element $c_{j,a}^{q^{-i}}$ is componentwise a $q^{r_jk_n-i}$-th power with $r_jk_n-i\to\infty$, so every fixed positive derivative vanishes on a set in $\cU$ by Lemma~\ref{lem:hasse}(a), and likewise for $Y_j^{q^{-e}}$.

(iii) The element $\sigma(u_{j,N})=\sum\sigma(z_{j,-i})c_{j,a}^{q^{-i}}Y_j^{q^{-a-i}}$ has finite $\mathfrak h$ since $\mathfrak h(\sigma z_{j,-i})=0$. The series $W_j=\sum_ac_{j,a}\tau^{-a}[Y_j]$ converges absolutely in $\widehat{\mathcal M}$, the triangular partial sums of $\sigma(Z)W_j$ are the $[\sigma u_{j,N}]$, and for $\sigma=1$ the limit is $[x_j]$ by (i). So $ZW_j=[x_j]$ and $[\sigma u_{j,N}]\to\sigma(Z)Z^{-1}[x_j]$.
\end{proof}

Suppose now that $\sum_\alpha a_\alpha x^\alpha=0$ with a nonzero tuple $a=(a_\alpha)$ in $K^*\cap F_0$, of total degree at most $d_0$. Let $\cA=(A_\alpha)$ be indeterminates, $P_0=\sum_\alpha A_\alpha X^\alpha$, $\mathcal W$ the $\Fq$-space of polynomials of total degree at most $d'=d_0+1$ in $(X,\cA)$, $\mathcal W(\cL)$ its scalar extension, and $T_vP(X,\cA)=P(X+v,\cA)$. Put $I=\{P\in\mathcal W(\cL):P(x,a)=0\}$ and $I_N=\{P:P(s_N,a)=0\}=T_{u_N}I$, using $u_N\in\cL^g$. Subspaces get coordinates through reduced echelon matrices in a fixed monomial order. Note that $P_0\in I$.

\begin{lemma}\label{lem:smallheight}
There is $B'$, independent of $N$ and $\sigma$, such that every echelon coordinate $e$ of $\sigma I_N$ satisfies $\mathfrak h(e)\leq B'(N+1)^{3d'}q^{-N}$.
\end{lemma}

\begin{proof}
Choose an $\cL$-basis of $I$ and clear denominators. Since $\cL$ is the fraction field of $K^\sep\otimes_\kappa C^*$, its coefficients lie in the $C^*$-span of a finite list in $K^\sep$. Translating by $u_N$ (Lemma~\ref{lem:truncML}(ii)) gives a basis of $I_N$ with coefficients in the $C^*$-span of a list $\beta_1,\ldots,\beta_l\in K^\sep$ with $l=O((g(N+1))^{d'})$, consisting of the old list times products of at most $d'$ of the $z_{j,-i}$ with $i\leq N$, of which there are at most $g(N+1)$. For the monomials $\mathfrak m$ of $\mathcal W$ consider $w_{j\mathfrak m}=\beta_j\mathfrak m(s_N,a)$ and the matrix $(D^{(\nu)}w_{j\mathfrak m})$. Each entry has $\mathfrak h\leq Cq^{-N}$ with $C$ independent of $\nu$ and $N$. Indeed $\mathfrak h(D^{(\nu)}\beta_j)=0$, since $\beta_j$ is diagonal, $\mathfrak h(D^{(\nu)}a_\alpha)=0$ by Lemma~\ref{lem:hasseheight}(b), $\mathfrak h(D^{(\nu)}s_{j,N})\leq\mathfrak h(s_{j,N})$ by Lemma~\ref{lem:hasseheight}(a), as the pole set is fixed, and pole orders are maximized, not summed, over the Leibniz terms. The kernel of this matrix is spanned by $C^*$-vectors, so its reduced echelon basis has entries in $C^*$, given by Cramer's rule on finitely many rows, and a determinant of size at most $l$ has $\mathfrak h$ at most the sum of the $\mathfrak h$ of its entries. So the kernel coordinates $b_{j\mathfrak m}$ have $\mathfrak h=O(l^2q^{-N})$, and the polynomials $\sum b_{j\mathfrak m}\beta_j\mathfrak m$ span $I_N$. The automorphism $\sigma$ fixes the $b_{j\mathfrak m}\in C^*$, and $\mathfrak h(\sigma\beta_j)=0$, so $\sigma I_N$ is spanned by polynomials with coefficients of $\mathfrak h=O(l^3q^{-N})$, and passing to echelon form costs a bounded number of field operations.
\end{proof}

\begin{lemma}\label{lem:stabilizer}
Let $S_I=\{v\in\mathcal K^g:T_v(I\otimes\mathcal K)=I\otimes\mathcal K\}$. It is a proper Zariski closed subgroup defined over $F_0$. Let $Q=\sum_jQ_j(X_j)$ with $Q_j\in F_0[\tau_0]$ be a nonzero additive polynomial vanishing on $S_I$. For every $\sigma$ of Weil degree $0$ with $\sigma I=I$,
\[
 Q(D_\sigma-1)[x]=\sum_jQ_j(\rho_j(\sigma)-1)[x_j]=0\quad\text{in }\widehat{\mathcal M}.
\]
\end{lemma}

\begin{proof}
The set $S_I$ is a subgroup cut out by the entries of $I\xrightarrow{T_v}\mathcal W\to\mathcal W/I$, which are polynomials in $v$. If $S_I=\mathcal K^g$, then $P_0(x+v,a)=0$ for all $v$, so $a=0$. The span of the entry polynomials is the same for $I_N=T_{u_N}I$, because translations commute, and its echelon coefficients have $\mathfrak h\leq B''(N+1)^{3d'}q^{-N}$ for every $N$ by Lemma~\ref{lem:smallheight} with $\sigma=1$, hence $\mathfrak h=0$. A nonzero polynomial of least degree vanishing on $S_I(F_0)$, which is dense, is additive, because $Q(X+y)-Q(X)$ for $y\in S_I$ and $Q(X+Y)-Q(X)-Q(Y)$ have smaller degree and vanish on $S_I$. Additive polynomials in characteristic $p$ are $p$-polynomials, so $Q_j\in F_0[\tau_0]$.

Put $\delta_N=\sigma u_N-u_N$. Since $\sigma I=I$, we have $\sigma I_N=T_{\delta_N}I_N$, and $\{v:T_vI_N=\sigma I_N\}=\delta_N+S_I$. Restrict to a set of $N$, large for an ultrafilter $\cV$ on $\mathbb N$, on which the pivot patterns of $I_N$ and $\sigma I_N$ are constant. Then this set is cut out by a system of fixed shape with coefficients of $\mathfrak h\to0$, by Lemma~\ref{lem:smallheight}. In the second ultrapower $\mathcal K^*$ indexed by $N$, the subfield $F_{00}=\{(b_N):\lim_\cV\mathfrak h(b_N)=0\}$ is algebraically closed by the root bound, so the Nullstellensatz gives a solution $(v_N)\in F_{00}^g$, and by \L{}o\'s's theorem $\delta_N-v_N\in S_I$ for $\cV$-most $N$. So $Q(\delta_N)=Q(v_N)$ and $\mathfrak h(Q(v_N))\to0$ along $\cV$. By Lemma~\ref{lem:truncML}(iii), $[\delta_N]\to(D_\sigma-1)[x]$, and $Q$ acts continuously, so $Q(D_\sigma-1)[x]=0$.
\end{proof}

\begin{lemma}\label{lem:row}
Let $w\in\widehat{\mathcal M}^g$ and $0\neq Q\in F_0[\tau_0]^g$ with $Q\mathbf T^mw=0$ for all $m\geq0$, where $\mathbf T=\operatorname{diag}(\Phi_j)$. Then there are an index $h$ and a row $P$ with $P_j\in\Hom(\psi_j,\psi_h)$, $P_h=\psi_{h,b}$ for some $0\neq b\in A$, and $Pw=0$. In $G'$, $P_j=0$ for $\lambda(j)\neq\lambda(h)$, and $P_j\in B_{\lambda(h)}$ otherwise.
\end{lemma}

\begin{proof}
The rows $R\in F_0[\tau_0]^g$ with $R\mathbf T^mw=0$ for all $m$ form a left $F_0[\tau_0]$-module $\cR$ that is stable under right multiplication by $\mathbf T$. Take $R\in\cR\setminus\{0\}$ of least support, $h$ in the support, and $\deg R_h$ least. Right division, possible since $F_0$ is perfect, gives $R_h\Phi_h=C'R_h+J$ with $\deg J<\deg R_h$, and $R\mathbf T-C'R\in\cR$ has $h$-entry $J$. So $J=0$, and then $R\mathbf T-C'R$ has smaller support, so $R_j\Phi_j=C'R_j$ for all $j$. Lowest terms give $C'_0=\theta^{p^{v_j}}$ for every $j$ in the support, since all $\Phi_j$ have linear coefficient $\theta$, so all $v_j$ are equal. Minimality forces $v_j=0$, because otherwise $R=\tau_0^vR'$ with $R'\in\cR$, using that $F_0$ is perfect and $\tau_0$ is injective on $\widehat{\mathcal M}$, and $\deg R'_h<\deg R_h$. So $R_h$ is separable, its kernel is finite and stable under $\Phi_h$, hence killed by $b(\Phi_h)$ with $0\neq b\in\F_p[T]$, and $b(\Phi_h)=D'R_h$, because the remainder vanishes at the $\deg R_h$ distinct roots, with $D'C'=\Phi_hD'$. Then $P=D'R$ satisfies $Pw=0$, $P_h=b(\Phi_h)$ and $P_j\Phi_j=\Phi_hP_j$. If $r_j\neq r_h$, comparing top coefficients gives $P_j=0$. Otherwise each coefficient of $P_j$ satisfies a nonzero equation of degree $q^{r_h}$ over the field generated by $\theta$, the coefficients of $\Phi_j$ and $\Phi_h$, and the earlier coefficients, so by \L{}o\'s's theorem it is a diagonal element of $\bar K$, and $P_j\in\bar K[\tau_0]$. For $c\in\Fq^\times$, $P_j-c^{-1}P_jc$ intertwines $\Phi_j$ and $\Phi_h$ and has linear coefficient $0$, while a nonzero intertwiner has $\tau_0$-valuation $0$, as $\theta$ is transcendental. So $P_j$ is $\Fq$-linear and commutes with $\psi(A)$, that is $P_j\in\Hom(\psi_j,\psi_h)$. Non-isogenous blocks give $P_j=0$.
\end{proof}

\begin{proposition}\label{prop:algind}
Let $x\in\mathcal K^g$ with $x_j\in\Lambda_j^*$ as in Lemma~\ref{lem:truncML} and $\mathfrak h(x_j)<\infty$, and suppose that for every block $\lambda$ the classes $[x_j]$ with $\lambda(j)=\lambda$ are linearly independent over $E_\lambda$, acting through $\psi_\lambda$. Then $x_1,\ldots,x_g$ are algebraically independent over $K^*\cap F_0$.
\end{proposition}

\begin{proof}
Suppose that a nontrivial relation exists. Fix a finite extension $K''\subseteq K^\sep$ of $K$ containing the finite list of the proof of Lemma~\ref{lem:smallheight}, the coefficients of a basis of $I$. Every $\sigma\in W''$ fixes that basis and $C^*$, so $\sigma I=I$, and Lemma~\ref{lem:stabilizer} gives $Q(D_\sigma-1)[x]=0$ for all $\sigma\in W''$. Let $U\subseteq\mathbb L^g$ be the left $\mathbb L$-span of the rows $Q(D_\sigma-1)$. Every row of $U$ kills $[x]$, and $Q(D_\sigma-1)D_\eta=Q(D_{\sigma\eta}-1)-Q(D_\eta-1)$, so $U$ is stable under right multiplication by every $D_\eta$. Take the reduced echelon basis of $U$.

First, $Q\in U$. Indeed, reducing $Q$ against $U$ leaves a row $\beta$ supported on the non-pivot columns, and $\beta(D_\sigma-1)\in U$ is supported there too, hence $0$. Since each $\rho_j$ is nontrivial on $W''$, $\beta=0$. Next, the echelon rows intertwine. For an echelon row $R$ with pivot $i$, the row $RD_\sigma-\rho_i(\sigma)R\in U$ vanishes on all pivot columns, so it is $0$, that is $R_j\rho_j(\sigma)=\rho_i(\sigma)R_j$. By Lemma~\ref{lem:intertwiner}, $R_j\Phi_j=\Phi_iR_j$, so $R\mathbf T=\Phi_iR\in U$. Hence $U$ is stable under $\mathbf T$, $Q\mathbf T^m[x]=0$ for all $m\geq0$, and Lemma~\ref{lem:row} gives a nonzero $B_\lambda$-relation among the $[x_j]$ of one block, a contradiction.
\end{proof}

\subsection{Mordell-Lang for curves}

\begin{theorem}\label{thm:MLfg}
Let $\Gamma\subseteq G'(\kb)$ be a finitely generated $A$-module and $C\subseteq G'$ an irreducible curve over $\kb$ with $C\cap\Gamma$ infinite. Then $C$ is a translate of a one-dimensional special subgroup.
\end{theorem}

\begin{proof}
Enlarge $K$ so that $C$ and generators of $\Gamma$ are defined over $K$. Then $\Gamma\subseteq G'(K)$, and each coordinate of $\Gamma$ lies in a finitely generated $A$-module $\Lambda_j\subseteq K$. Take distinct points $x_n\in C\cap\Gamma$. By Northcott's theorem, $M_n=\max_jh(x_{j,n})\to\infty$. Let $x\in C(\mathcal K)$ be the class of $(x_n)$. Every proper closed subset of $C$ over $K$ is finite and contains only finitely many $x_n$, so by \L{}o\'s's theorem $x$ lies in no proper closed $K$-subvariety of $C$. Some $\mathfrak h(x_j)=1$, so some $[x_j]\neq0$.

For each block let $k_\lambda$ be the $E_\lambda$-dimension of the relations among the $[x_j]$ with $\lambda(j)=\lambda$, and choose $B^{(\lambda)}\in M_{n_\lambda}(B_\lambda)$, invertible over $E_\lambda$, whose first $k_\lambda$ rows span them, with $D^{(\lambda)}B^{(\lambda)}=B^{(\lambda)}D^{(\lambda)}=b_\lambda\neq0$, using that $B_\lambda$ is commutative. Then $\mathbf B=\operatorname{diag}(B^{(\lambda)})$ is a finite surjective endomorphism of $G'$ commuting with $\psi(A)$. Write $\mathbf Bx=(s,y)$ with $s$ the first $k_\lambda$ coordinates of each block. Then $\mathfrak h(s)=0$, so $s\in(K^*\cap F_0)^{k'}$ with $k'=\sum k_\lambda<n$, the classes $[y]$ are blockwise independent, and the entries of $y$ lie in $\Lambda'^*$ for a finitely generated $\Lambda'\subseteq K$. By Proposition~\ref{prop:algind}, $y$ is algebraically independent over $K^*\cap F_0$.

Let $Y_0$ be the closure of the projection of $\mathbf B(C)$ to the $s$-coordinates. If $\sum_\alpha f_\alpha(S)Y'^\alpha$ over $K$ vanishes on $\mathbf B(C)$, then $\sum_\alpha f_\alpha(s)y^\alpha=0$ with $f_\alpha(s)\in K^*\cap F_0$, so $f_\alpha(s)=0$, and by genericity of $x$, $f_\alpha|_{Y_0}=0$. Since the ideal of $\mathbf B(C)$ is generated over $K$, $\mathbf B(C)=Y_0\times\prod_\lambda\psi_\lambda^{n_\lambda-k_\lambda}$. As $\dim\mathbf B(C)=1$ and $k'<n$, $Y_0$ is a point and exactly one coordinate is free, so $\mathbf B(C)=\{s_0\}\times\psi_{\lambda_0}$ is a translate of a one-dimensional special subgroup $H'$. Then $\mathbf B^{-1}(s_0+H')$ is a translate of the closed subgroup $\mathbf B^{-1}(H')$, which is stable under $\psi(A)$ and of dimension one, and $C$ is one of its components. So $C$ is a translate of $(\mathbf B^{-1}(H'))^0$, which is special by Lemma~\ref{lem:normalized}(b).
\end{proof}

\begin{lemma}\label{lem:uniformtorsion}
Let $C\subseteq G'$ be an irreducible curve over $\kb$ that is not a translate of a one-dimensional special subgroup. There is $N_C$ such that $\#((C-x)\cap G'_\tors)\leq N_C$ for every $x\in G'(\kb)$.
\end{lemma}

\begin{proof}
Let $d_1$ bound the degrees of equations of $C$, so that every $C-x$ is cut out by polynomials of degree at most $d_1$. Let $\cV(w)$ be the vector of monomials of degree at most $d_1$ in $w\in\Ga^n$, of length $\nu_1$. If $(C-x)\cap G'_\tors\neq\emptyset$, choose $v_1,\ldots,v_l$ in it such that $\cV(v_1),\ldots,\cV(v_l)$ form a basis of the span of $\cV((C-x)\cap G'_\tors)$, with $1\leq l\leq\nu_1$. For every torsion $w\in C-x$, $(v_1,\ldots,v_l,w)$ is a torsion point of
\[
 R_l=\{(w_1,\ldots,w_l,w):\rk(\cV(w_1),\ldots,\cV(w_l),\cV(w))\leq l\}\subseteq G'^{\,l+1},
\]
which does not depend on $x$. The product $G'^{\,l+1}$ is a normalized product with maximal orders, so by Corollary~\ref{cor:MM} each component $Z_{l,i}$ of the Zariski closure of the torsion points of $R_l$ is $t_i+B_i$ with $B_i$ special. Put $B'_i=B_i\cap(\{0\}^l\times G')$, a closed subgroup of $G'$ stable under $\Phi_T$, whose identity component is special by Lemma~\ref{lem:normalized}(b). If $(v,w)\in Z_{l,i}$, the fibre of $t_i+B_i$ over $v$ is a coset $w_0+B'_i$, and each of its points $w'$ has $\cV(w')$ in the span of the $\cV(v_\iota)$. So every equation of $C-x$, which has degree at most $d_1$ and vanishes at the $v_\iota$, vanishes at $w'$, and $w_0+B'_i\subseteq C-x$. If $B'^0_i$ had positive dimension, the curve $C-x$ would be a translate of the one-dimensional special subgroup $B'^0_i$. So $B'_i$ is finite, and $w$ lies in a set of at most $|B'_i|$ elements determined by $v$ and $i$. Put $N_C=\sum_l\sum_i|B'_i|$.
\end{proof}

The next lemma is Ghioca's conjugate argument \cite[proof of Theorem~3.1]{ghioca-2010-full-ml-drinfeld}, with the uniformity coming from Lemma~\ref{lem:uniformtorsion}.

\begin{lemma}\label{lem:fg}
Let $C\subseteq G'$ be an irreducible curve over $K$ that is not a translate of a one-dimensional special subgroup, and $\Gamma'\subseteq G'(\kb)$ an $A$-module of finite rank. There is a finitely generated $A$-module $\Gamma_1$ with $C\cap\Gamma'\subseteq\Gamma_1$.
\end{lemma}

\begin{proof}
Enlarge $K$ so that $\Gamma'\otimes F$ is spanned by points of $G'(K)$, which generate an $A$-module $\Gamma_c\subseteq G'(K)$. Every $y\in\Gamma'$ has $\Phi_a(y)\in\Gamma_c$ for some $a\neq0$, so $y_j\in\Delta_j=\{z:\psi_{j,a}(z)\in M_j\text{ for some }a\neq0\}$, where $M_j\subseteq\psi_j(K)$ is the module of $j$-th coordinates of $\Gamma_c$, and $\Delta_j$ has finite rank. Let $y\in C\cap\Gamma'$. Since $\psi_{j,a}$ is separable, $y$ is separable over $K$. For $\sigma\in\Gal(K^\sep/K)$ we have $\sigma y-y\in G'[a]$ and $\sigma y\in C$, so $\sigma y-y\in(C-y)\cap G'_\tors$, which has at most $N_C$ elements by Lemma~\ref{lem:uniformtorsion}. As $\sigma y$ is determined by $\sigma y-y$, we get $[K(y):K]\leq N_C$. The coordinates of the points $\sigma y-y$ are torsion points of degree at most $N_C!$ over $K$, a finite set by Northcott's theorem, killed by some $e\neq0$ independent of $y$. Then $\Phi_e(\sigma y)=\Phi_e(y)$ for all $\sigma$, so $\Phi_e(y)$ has coordinates in $\psi_j(K)\cap\Delta_j$, a submodule of finite rank of $\psi_j(K)$, hence finitely generated by \cite[Lemma~4]{poonen-1995-local-heights}. Put $\Gamma_1=\{z:\Phi_e(z)\in\prod_j(\psi_j(K)\cap\Delta_j)\}$. It is finitely generated, since it contains the finite group $G'[e]$ with quotient isomorphic to a submodule of a finitely generated module.
\end{proof}

\begin{theorem}\label{thm:finiterank}
Let $C\subseteq G'$ be an irreducible curve over $\kb$ that is not a translate of a one-dimensional special subgroup, and $\Gamma'\subseteq G'(\kb)$ an $A$-module of finite rank. Then $C\cap\Gamma'$ is finite.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:fg}, $C\cap\Gamma'\subseteq C\cap\Gamma_1$ with $\Gamma_1$ finitely generated, and $C\cap\Gamma_1$ is finite by Theorem~\ref{thm:MLfg}.
\end{proof}

\begin{theorem}\label{thm:maurin}
Let $C\subseteq G'$ be an irreducible curve over $\kb$ with $\langle C\rangle=G'$ and $\dim J_C\geq2$. Only finitely many $x\in\Opt_0(C)$ have $H_x\cap J_C$ finite.
\end{theorem}

\begin{proof}
Choose $\gamma\in C(\kb)$, so that $C\subseteq\gamma+J_C$. Let $x$ be such a point and $y=x-\gamma\in J_C$. Since $G'=\langle C\rangle\subseteq\langle x\rangle+J_C$, which is special, $H_x+J_C=G'$. Blockwise (Lemma~\ref{lem:normalized}(a)), $J_C=\prod_\lambda J_\lambda$ and $H_x=\prod_\lambda H_\lambda$ with $H_\lambda+J_\lambda=G_\lambda$ and $H_\lambda\cap J_\lambda$ finite, so $\dim J_\lambda=\codim H_\lambda=:s_\lambda$. Let $N_\lambda$ be as in Proposition~\ref{prop:quotient} for $H_\lambda$, with rows over $B_\lambda$ and $(\ker f_{N_\lambda})^0=H_\lambda$. The restriction $f_{N_\lambda}|_{J_\lambda}:J_\lambda\to\psi_\lambda^{s_\lambda}$ has finite kernel, since $J_\lambda\cap\ker f_{N_\lambda}$ is a finite union of cosets of the finite group $J_\lambda\cap H_\lambda$, and it is \'etale, since its differential is injective, the $E$-rational spaces of $J_\lambda$ and $H_\lambda$ meeting in $0$ by Theorem~\ref{thm:W1}. So it is an isogeny with kernel killed by some $b\neq0$, and $\psi_{\lambda,b}$ on $J_\lambda$ factors as $g_\lambda\circ f_{N_\lambda}|_{J_\lambda}$ with an $A$-linear $g_\lambda:\psi_\lambda^{s_\lambda}\to J_\lambda$ given by a matrix over $B_\lambda$. Since $x\in t+H_x$ with $t$ torsion, $f_{N_\lambda}(x_\lambda)$ is torsion, so
\[
 \psi_{\lambda,b}(y_\lambda)=g_\lambda f_{N_\lambda}(x_\lambda)-g_\lambda f_{N_\lambda}(\gamma_\lambda)=(\text{torsion})-g_\lambda f_{N_\lambda}(\gamma_\lambda),
\]
and $g_\lambda f_{N_\lambda}$ is a matrix over $B_\lambda$. So a nonzero $A$-multiple of $y_\lambda$ has coordinates in the $B_\lambda$-span $M_\lambda$ of the coordinates of $\gamma_\lambda$. Hence $y$ lies in $\Gamma'=\prod_\lambda\Delta_\lambda^{n_\lambda}$, where $\Delta_\lambda$ is the division hull of $M_\lambda$ in $\psi_\lambda(\kb)$, an $A$-module of finite rank that does not depend on $x$. The curve $C-\gamma$ has $J_{C-\gamma}=J_C$ of dimension at least two, so it is not a translate of a one-dimensional special subgroup, and Theorem~\ref{thm:finiterank} shows that $(C-\gamma)\cap\Gamma'$ is finite. The map $x\mapsto y$ is injective.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

\begin{theorem}\label{thm:Z}
Let $G$ be a product of Drinfeld $A$-modules of generic characteristic with coefficients in $\kb$ and $V\subseteq G_\Omega$ irreducible with $\dim\langle V\rangle\leq4$. Then $\Opt(V)$ is finite.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:descent} with $t=4$ it suffices to treat $V=Y$ defined over $\kb$. We show by induction on $t\in\{0,\ldots,4\}$ that $\Opt(Y)$ is finite for every irreducible $Y$ over $\kb$ in every product with $\dim\langle Y\rangle=t$. For $t=0$, $Y$ is a torsion point. For $t\geq1$, Lemma~\ref{lem:points} and the induction hypothesis reduce the claim to the finiteness of $\Opt_0(Y)$.

Let $h:G\to G'$ be the admissible map of Lemma~\ref{lem:maximal}. By Theorem~\ref{thm:witness},
\[
 \Opt_0(Y)\subseteq\bigcup_{Y''\in\cY_h(Y)}Y''\cap h^{-1}\bigl(\Opt_0(h(Y''))\bigr),
\]
a finite union, $h$ has finite fibres, and $\dim\langle h(Y'')\rangle=\dim\langle Y''\rangle\leq t$ by Lemma~\ref{lem:invariants}. So it suffices to show that $\Opt_0(Y)$ is finite for every irreducible $Y$ over $\kb$ in a normalized product $G'$ with maximal orders and $\dim\langle Y\rangle\leq4$. By Lemma~\ref{lem:param} with $S=\langle Y\rangle$ we may replace $Y$ by $Y'$ and assume $\langle Y\rangle=G'$ and $n=\dim G'\leq4$. If $\dim Y=0$ or $Y=G'$, then $\Opt_0(Y)$ has at most one element. So let $1\leq d=\dim Y\leq n-1$.

Let $x\in\Opt_0(Y)$. Since $\{x\}\subsetneq Y$, we have $\dim\langle x\rangle=\delta(x)<\delta(Y)=n-d$. If $\dim\langle x\rangle\leq1$, Theorem~\ref{thm:counting}(i) leaves finitely many such $x$. Otherwise $2\leq\dim\langle x\rangle\leq n-d-1$, so $n-d\geq3$. Hence $n=4$, $d=1$ and $\dim H_x=2$, and $Y=C$ is a curve with $\langle C\rangle=G'$. Since $C\subseteq x+J_C\subseteq\langle x\rangle+J_C$, which is special, $H_x+J_C=G'$. We distinguish three cases.
\begin{itemize}
\item If $\dim J_C=1$, then $\dim(H_x+J_C)\leq3<4$, which is impossible. So there are no such $x$.
\item If $\dim J_C\geq3$, Theorem~\ref{thm:counting}(ii) applies with $s=2$, since $\codim\langle x\rangle=2$ and $\dim J_C\geq3=n-s+1$.
\item If $\dim J_C=2$, then $\dim(H_x\cap J_C)=\dim H_x+\dim J_C-\dim(H_x+J_C)=0$ by Theorem~\ref{thm:W1}, so $H_x\cap J_C$ is finite and Theorem~\ref{thm:maurin} applies.
\end{itemize}
So $\Opt_0(Y)$ is finite in every case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:main}]
By Theorem~\ref{thm:Z}, $\Opt(V)$ is finite, and Lemma~\ref{lem:atypical} gives Theorem~\ref{thm:main}. Corollary~\ref{cor:main} is the case $Q=G$, since $\dim\langle V\rangle\leq\dim G\leq4$.
\end{proof}

\section{Further directions}\label{sec:further}

\paragraph{The full conjecture.} Our next goal is the Zilber-Pink conjecture for all products of Drinfeld modules of generic characteristic. The bound $\dim\langle V\rangle\leq4$ enters only in Section~\ref{sec:proof}. Let $Y$ be a subvariety of a normalized product $G'$ of dimension $n$ with $\langle Y\rangle=G'$. Its optimal points satisfy $\dim\langle x\rangle<n-\dim Y$, and the counting theorem treats them once their heights are bounded and they lie outside the anomalous locus $Y^{\an,s}$ with $s=\codim\langle x\rangle$. Theorem~\ref{thm:bh} bounds the heights only for $s\geq n-1$ and for curves, because the positivity property $\mathrm{Pos}(X,s)$ on which Habegger's method rests is proved here only for curves (Proposition~\ref{prop:poscurves}) and for $s=n-1$ (Theorem~\ref{thm:posn1}). From dimension five on, there may be optimal points with $2\leq\dim\langle x\rangle\leq n-2$ on curves with $\dim J_C\leq n-\codim\langle x\rangle$ and on subvarieties of dimension at least two, and for them neither statement applies. Moreover, optimal points inside $Y^{\an,s}$ are not reached by the counting theorem at all. In dimension four the only such points lie on curves with $\dim J_C=2$, where Theorem~\ref{thm:maurin} places them in a module of finite rank. In higher dimension this reduction to Mordell-Lang needs $H_x\cap J_C$ to be finite, which need not hold. A proof of $\mathrm{Pos}(X,s)$ for all $X$ and $s$, together with a treatment of the optimal points in the anomalous locus, is what the present method lacks for the full conjecture.

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main} and Corollary~\ref{cor:main} have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/drinfeld-zilber-pink-low-dimension}{GitHub} \cite{drinfeldzilberpinklowdim}. It is written for Lean version 4.36.0, Mathlib commit \texttt{fc4f59e} and version 4.36.0 of the Tau Ceti library, and it consists of about 470 files. It contains no unproved statements, and both theorems depend only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. The formal proofs follow the arguments of Sections~\ref{sec:special} to~\ref{sec:proof}. The results of \cite{todorov-2026-weak-zilber-pink} and \cite{todorov-2026-unified-schanuel} that we use were formalized together with those papers, and the parts of those formalizations used here are included in the repository.

\subsection{External hypotheses}

Eight results used in the proofs are not available in Lean. They are stated as propositions and appear as hypotheses of both formal theorems. Seven are published theorems, and the eighth is Theorem~\ref{thm:BK}, which is derived from \cite{binyamini-kato-2025-rigid-pila-wilkie} in Section~\ref{sec:count}. Each is stated in the form in which it is used, and this form was compared with its source.
\begin{itemize}
\item Pink's open image theorem \cite[Theorem~0.2]{pink-1997-mumford-tate} and the Tate conjecture for Drinfeld modules \cite{taguchi-1995-tate,taguchi-1996-phi-modules,tamagawa-1994-tate}, which enter through the results of \cite{todorov-2026-weak-zilber-pink}, in the same form as in the formalizations of \cite{todorov-2026-weak-zilber-pink} and \cite{todorov-2026-unified-schanuel}.
\item The open image theorem of Pink and R\"utsche \cite[Theorem~0.2]{pink-rutsche-2009-adelic-openness}, used in Proposition~\ref{prop:galoisblock}. It is stated at finite level. There is a constant $c$ such that for every nonzero $a\in A$ the group of $B$-linear automorphisms of $\psi[a]$ has at most $c$ times as many elements as the image of the Galois group in it. This is equivalent to openness, since the image is compact.
\item The lower bound of Bosser and Galateau \cite[Theorem~1.8]{bosser-galateau-2019-lower-bounds}, used in Proposition~\ref{prop:galoisblock}.
\item Theorem~\ref{thm:BK}, in the form stated there, used in Theorem~\ref{thm:rigid}. Its derivation from \cite{binyamini-kato-2025-rigid-pila-wilkie} is not formalized.
\item The results of Zywina \cite[Theorems~1.1 and~1.2, Lemmas~2.2 and~2.3]{zywina-2016-sato-tate-drinfeld} on the image of $\rho_\lambda$ and on the reduced norms of Frobenius elements, used in Section~\ref{sec:ML}.
\item Poonen's lemma \cite[Lemma~4]{poonen-1995-local-heights} that submodules of finite rank are finitely generated, used in Lemma~\ref{lem:fg}.
\item The inequality $\vol(A-B)\geq A^d-dA^{d-1}B$ for nef divisors $A$ and $B$ \cite[Proposition~5.4]{cutkosky-2015-teissier}, which gives Lemma~\ref{lem:siu}, stated for the graph models of Section~\ref{sec:height}.
\end{itemize}

\subsection{The formal statements}

In the formalization, $\Fq$ is an arbitrary finite field, $k$ is the field of rational functions over it, and $\kb$ is any algebraically closed algebraic extension of $k$. The field $\Omega$ ranges over the algebraically closed fields containing $\kb$ in one universe. Varieties are represented by their sets of $\Omega$-points, cut out by ideals of polynomials. Special subgroups and special closures are those of the formalization of \cite{todorov-2026-weak-zilber-pink}, and special subvarieties are their torsion translates. Corollary~\ref{cor:main} is stated in the relative form of the conjecture, in which every subvariety has only finitely many maximal atypical subvarieties in every special subvariety containing it. The field $\Cinf$ in Theorem~\ref{thm:BK} is replaced by every complete, algebraically closed, ultrametric field over $k$ in which $|\theta|=q$ and every nonzero constant has absolute value one.

\subsection{Checking the statements}

A formal proof is only as reliable as the formal statement it proves. To make the statements easy to check, the repository contains a file \texttt{Challenge.lean} that states Theorem~\ref{thm:main} and Corollary~\ref{cor:main}, together with every definition they use and the eight hypotheses, while their proofs and the proofs of the auxiliary lemmas that the definitions need are omitted. It imports only Mathlib and the modules on function fields of the Tau Ceti library that the definition of the height uses. The tool \texttt{lake comparator} checks that the formal development proves exactly these statements, with the same definitions. The formal statements are \texttt{ZilberPinkLowDim.main} and \texttt{ZilberPinkLowDim.cor\_main}.

\section*{Declarations}
Generative AI tools were used throughout the development of this work. The mathematical arguments were developed by the author with the assistance of Claude Opus 5.5, and the formalization in Lean~4 was carried out by AI agents using Claude Opus 5.5.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed on multiple occasions using Claude Opus 5.5. The formal proofs were checked by the Lean kernel, and the formal statements were checked with the Comparator tool.

The manuscript was prepared by the author with the assistance of Claude Opus 5.5.

\bibliographystyle{plainnat}
\bibliography{refs}

\begin{thebibliography}{45}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Baker(2026)]{baker-2026-unlikely-intersections-drinfeld}
Dakota~Charles Baker.
\newblock Unlikely intersections for {Drinfeld} modules: {Andr{\'e}-Oort},
  uniform {Bogomolov}, and {Zilber-Pink} in special characteristic.
\newblock Zenodo preprint, version 3, 2026.
\newblock \doi{10.5281/zenodo.25553629}.

\bibitem[Binyamini and Kato(2025)]{binyamini-kato-2025-rigid-pila-wilkie}
Gal Binyamini and Fumiharu Kato.
\newblock Rational points of rigid-analytic sets: a {Pila-Wilkie}-type theorem.
\newblock \emph{Algebra \& Number Theory}, 19\penalty0 (8):\penalty0
  1581--1619, 2025.
\newblock \doi{10.2140/ant.2025.19.1581}.

\bibitem[Binyamini et~al.(2026)Binyamini, Novikov, and
  Saettone]{bns-2026-pila-zannier-drinfeld}
Gal Binyamini, Dmitry Novikov, and Francesco~Maria Saettone.
\newblock The {Pila-Zannier} strategy for {Drinfeld} modules and {Drinfeld}
  modular curves, 2026.
\newblock Preprint, version 2,
  \href{https://arxiv.org/abs/2607.19952}{arXiv:2607.19952}.

\bibitem[Bombieri and Gubler(2006)]{bombieri-gubler-2006-heights}
Enrico Bombieri and Walter Gubler.
\newblock \emph{Heights in Diophantine Geometry}, volume~4 of \emph{New
  Mathematical Monographs}.
\newblock Cambridge University Press, 2006.

\bibitem[Bombieri et~al.(2007)Bombieri, Masser, and
  Zannier]{bombieri-masser-zannier-2007-anomalous}
Enrico Bombieri, David Masser, and Umberto Zannier.
\newblock Anomalous subvarieties, structure theorems and applications.
\newblock \emph{International Mathematics Research Notices}, 2007:\penalty0
  rnm057, 2007.
\newblock \doi{10.1093/imrn/rnm057}.

\bibitem[Bosch et~al.(1984)Bosch, G{\"u}ntzer, and Remmert]{bgr-1984}
Siegfried Bosch, Ulrich G{\"u}ntzer, and Reinhold Remmert.
\newblock \emph{Non-{Archimedean} Analysis}, volume 261 of \emph{Grundlehren
  der mathematischen Wissenschaften}.
\newblock Springer, 1984.

\bibitem[Bosser and Galateau(2019)]{bosser-galateau-2019-lower-bounds}
Vincent Bosser and Aur{\'e}lien Galateau.
\newblock Lower bounds for the canonical height on {Drinfeld} modules.
\newblock \emph{International Mathematics Research Notices}, 2019:\penalty0
  165--200, 2019.
\newblock \doi{10.1093/imrn/rnx112}.

\bibitem[Brownawell and Masser(2017)]{brownawell-masser-2017-additive}
W.~Dale Brownawell and David Masser.
\newblock Unlikely intersections for curves in additive groups over positive
  characteristic.
\newblock \emph{Proceedings of the American Mathematical Society}, 145\penalty0
  (11):\penalty0 4617--4627, 2017.
\newblock \doi{10.1090/proc/13617}.

\bibitem[Brownawell and Masser(2022)]{brownawell-masser-2022-carlitz}
W.~Dale Brownawell and David Masser.
\newblock Unlikely intersections for curves in products of {Carlitz} modules.
\newblock \emph{Mathematische Zeitschrift}, 302\penalty0 (1):\penalty0 1--45,
  2022.
\newblock \doi{10.1007/s00209-022-03039-y}.

\bibitem[Conrad(1999)]{conrad-1999-irreducible-components}
Brian Conrad.
\newblock Irreducible components of rigid spaces.
\newblock \emph{Annales de l'Institut Fourier}, 49\penalty0 (2):\penalty0
  473--541, 1999.
\newblock \doi{10.5802/aif.1681}.

\bibitem[Coverdale(2026)]{coverdale-2026-mordell-lang-drinfeld}
Thomas Coverdale.
\newblock {Mordell-Lang} for products of {Drinfeld} modules in generic
  characteristic.
\newblock Hexagon preprint 2612.03831, version 1, 2026.
\newblock \url{https://hexagonmath.org/2612.03831}.

\bibitem[Cutkosky(2015)]{cutkosky-2015-teissier}
Steven~Dale Cutkosky.
\newblock Teissier's problem on inequalities of nef divisors.
\newblock \emph{J. Algebra Appl.}, 14\penalty0 (9):\penalty0 1540002, 2015.
\newblock \doi{10.1142/S0219498815400022}.

\bibitem[Daw and Ren(2018)]{daw-ren-2018-hyperbolic-ax-schanuel}
Christopher Daw and Jinbo Ren.
\newblock Applications of the hyperbolic {Ax-Schanuel} conjecture.
\newblock \emph{Compositio Mathematica}, 154\penalty0 (9):\penalty0 1843--1888,
  2018.
\newblock \doi{10.1112/S0010437X1800725X}.

\bibitem[{de Moura} and Ullrich(2021)]{demoura2021lean4}
Leonardo {de Moura} and Sebastian Ullrich.
\newblock The {Lean}~4 theorem prover and programming language.
\newblock In \emph{Automated Deduction - {CADE} 28}, volume 12699 of
  \emph{Lecture Notes in Computer Science}, pages 625--635, Cham, 2021.
  Springer.
\newblock \doi{10.1007/978-3-030-79876-5_37}.

\bibitem[Denis(1992{\natexlab{a}})]{denis-1992-geometrie-diophantienne}
Laurent Denis.
\newblock G{\'e}om{\'e}trie diophantienne sur les modules de {Drinfel'd}.
\newblock In \emph{The Arithmetic of Function Fields}, pages 285--302. de
  Gruyter, 1992{\natexlab{a}}.

\bibitem[Denis(1992{\natexlab{b}})]{denis-1992-hauteurs-canoniques}
Laurent Denis.
\newblock Hauteurs canoniques et modules de {Drinfel'd}.
\newblock \emph{Mathematische Annalen}, 294\penalty0 (2):\penalty0 213--223,
  1992{\natexlab{b}}.

\bibitem[Ghioca(2004)]{ghioca-2005-mordell-lang-drinfeld}
Dragos Ghioca.
\newblock The {Mordell-Lang} theorem for {Drinfeld} modules, 2004.
\newblock Preprint,
  \href{https://arxiv.org/abs/math/0410563}{arXiv:math/0410563}.

\bibitem[Ghioca(2010)]{ghioca-2010-full-ml-drinfeld}
Dragos Ghioca.
\newblock Towards the full {Mordell-Lang} conjecture for {Drinfeld} modules.
\newblock \emph{Canadian Mathematical Bulletin}, 53:\penalty0 95--101, 2010.

\bibitem[Goel(2026{\natexlab{a}})]{goel-2026-bounded-height-drinfeld}
Dave Goel.
\newblock The {Bombieri-Masser-Zannier} (1999) bounded height theorem extends
  to arbitrary products of {Drinfeld} modules of generic characteristic.
\newblock Zenodo preprint, version 3, 2026{\natexlab{a}}.
\newblock \doi{10.5281/zenodo.25572667}.

\bibitem[Goel(2026{\natexlab{b}})]{goel-2026-manin-mumford-drinfeld}
Dave Goel.
\newblock {Demangos's} (2016) {Manin-Mumford} conjecture proved for products of
  equal-rank {Drinfeld} modules.
\newblock Zenodo preprint, version 3, 2026{\natexlab{b}}.
\newblock \doi{10.5281/zenodo.25586357}.

\bibitem[Goss(1996)]{goss-1996-basic-structures}
David Goss.
\newblock \emph{Basic Structures of Function Field Arithmetic}, volume~35 of
  \emph{Ergebnisse der Mathematik und ihrer Grenzgebiete (3)}.
\newblock Springer, Berlin, 1996.
\newblock \doi{10.1007/978-3-642-61480-4}.

\bibitem[Grothendieck(1965)]{grothendieck-1965-ega-iv-2}
Alexander Grothendieck.
\newblock {\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique {IV}. {\'e}tude
  locale des sch{\'e}mas et des morphismes de sch{\'e}mas, seconde partie.
\newblock \emph{Publications Math{\'e}matiques de l'IH{\'E}S}, 24:\penalty0
  5--231, 1965.
\newblock \doi{10.1007/BF02684322}.

\bibitem[Grothendieck(1966)]{grothendieck-1966-ega-iv-3}
Alexander Grothendieck.
\newblock {\'E}l{\'e}ments de g{\'e}om{\'e}trie alg{\'e}brique {IV}. {\'e}tude
  locale des sch{\'e}mas et des morphismes de sch{\'e}mas, troisi{\`e}me
  partie.
\newblock \emph{Publications Math{\'e}matiques de l'IH{\'E}S}, 28:\penalty0
  5--255, 1966.
\newblock \doi{10.1007/BF02684343}.

\bibitem[Habegger(2009)]{habegger-2009-bounded-height}
Philipp Habegger.
\newblock On the bounded height conjecture.
\newblock \emph{International Mathematics Research Notices}, 2009\penalty0
  (5):\penalty0 860--886, 2009.

\bibitem[Habegger and Pila(2016)]{habegger-pila-2016-atypical}
Philipp Habegger and Jonathan Pila.
\newblock O-minimality and certain atypical intersections.
\newblock \emph{Annales Scientifiques de l'{\'E}cole Normale Sup{\'e}rieure
  (4)}, 49\penalty0 (4):\penalty0 813--858, 2016.
\newblock \doi{10.24033/asens.2296}.

\bibitem[Heintz(1983)]{heintz-1983-definability}
Joos Heintz.
\newblock Definability and fast quantifier elimination in algebraically closed
  fields.
\newblock \emph{Theoretical Computer Science}, 24\penalty0 (3):\penalty0
  239--277, 1983.

\bibitem[Lazarsfeld(2004)]{lazarsfeld-2004-positivity-i}
Robert Lazarsfeld.
\newblock \emph{Positivity in Algebraic Geometry {I}}, volume~48 of
  \emph{Ergebnisse der Mathematik und ihrer Grenzgebiete, 3. Folge}.
\newblock Springer, 2004.

\bibitem[Lazarsfeld and
  Musta{\c{t}}{\u{a}}(2009)]{lazarsfeld-mustata-2009-convex-bodies}
Robert Lazarsfeld and Mircea Musta{\c{t}}{\u{a}}.
\newblock Convex bodies associated to linear series.
\newblock \emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)}, 42\penalty0 (5):\penalty0
  783--835, 2009.
\newblock \doi{10.24033/asens.2109}.

\bibitem[Neumann(1949)]{neumann-1949-ordered-division-rings}
Bernhard~H. Neumann.
\newblock On ordered division rings.
\newblock \emph{Transactions of the American Mathematical Society},
  66:\penalty0 202--252, 1949.

\bibitem[Pila and Zannier(2008)]{pila-zannier-2008-manin-mumford}
Jonathan Pila and Umberto Zannier.
\newblock Rational points in periodic analytic sets and the {Manin-Mumford}
  conjecture.
\newblock \emph{Atti della Accademia Nazionale dei Lincei. Rendiconti Lincei.
  Matematica e Applicazioni}, 19\penalty0 (2):\penalty0 149--162, 2008.

\bibitem[Pink(1997)]{pink-1997-mumford-tate}
Richard Pink.
\newblock The {Mumford-Tate} conjecture for {Drinfeld}-modules.
\newblock \emph{Publications of the Research Institute for Mathematical
  Sciences}, 33\penalty0 (3):\penalty0 393--425, 1997.

\bibitem[Pink and R{\"u}tsche(2009)]{pink-rutsche-2009-adelic-openness}
Richard Pink and Egon R{\"u}tsche.
\newblock Adelic openness for {Drinfeld} modules in generic characteristic.
\newblock \emph{Journal of Number Theory}, 129\penalty0 (4):\penalty0 882--907,
  2009.

\bibitem[Poonen(1995)]{poonen-1995-local-heights}
Bjorn Poonen.
\newblock Local height functions and the {Mordell-Weil} theorem for {Drinfeld}
  modules.
\newblock \emph{Compositio Mathematica}, 97\penalty0 (3):\penalty0 349--368,
  1995.

\bibitem[Raynaud(1983{\natexlab{a}})]{raynaud-1983-courbes}
Michel Raynaud.
\newblock Courbes sur une vari{\'e}t{\'e} ab{\'e}lienne et points de torsion.
\newblock \emph{Inventiones Mathematicae}, 71\penalty0 (1):\penalty0 207--233,
  1983{\natexlab{a}}.

\bibitem[Raynaud(1983{\natexlab{b}})]{raynaud-1983-sous-varietes}
Michel Raynaud.
\newblock Sous-vari{\'e}t{\'e}s d'une vari{\'e}t{\'e} ab{\'e}lienne et points
  de torsion.
\newblock In \emph{Arithmetic and Geometry, Vol. I}, volume~35 of
  \emph{Progress in Mathematics}, pages 327--352. Birkh{\"a}user,
  1983{\natexlab{b}}.

\bibitem[Scanlon(2002)]{scanlon-2002-torsion-drinfeld}
Thomas Scanlon.
\newblock Diophantine geometry of the torsion of a {Drinfeld} module.
\newblock \emph{Journal of Number Theory}, 97\penalty0 (1):\penalty0 10--25,
  2002.
\newblock \doi{10.1006/jnth.2001.2751}.

\bibitem[Taguchi(1995)]{taguchi-1995-tate}
Yuichiro Taguchi.
\newblock The {Tate} conjecture for $t$-motives.
\newblock \emph{Proceedings of the American Mathematical Society}, 123\penalty0
  (11):\penalty0 3285--3287, 1995.

\bibitem[Taguchi(1996)]{taguchi-1996-phi-modules}
Yuichiro Taguchi.
\newblock On $\varphi$-modules.
\newblock \emph{Journal of Number Theory}, 60\penalty0 (1):\penalty0 124--141,
  1996.

\bibitem[Tamagawa(1994)]{tamagawa-1994-tate}
Akio Tamagawa.
\newblock The {Tate} conjecture for {$A$}-premotives.
\newblock Preprint, 1994.

\bibitem[{The mathlib Community}(2020)]{mathlib2020}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In \emph{Proceedings of the 9th {ACM} {SIGPLAN} International
  Conference on Certified Programs and Proofs ({CPP} 2020)}, pages 367--381,
  New York, 2020. ACM.
\newblock \doi{10.1145/3372885.3373824}.

\bibitem[Todorov(2026{\natexlab{a}})]{drinfeldzilberpinklowdim}
Aleksandar Todorov.
\newblock The {Zilber-Pink} conjecture for {Drinfeld} modules in low dimension.
\newblock GitHub repository, 2026{\natexlab{a}}.
\newblock Lean~4 formalization.
  \url{https://github.com/atodorov284/drinfeld-zilber-pink-low-dimension}.

\bibitem[Todorov(2026{\natexlab{b}})]{todorov-2026-unified-schanuel}
Aleksandar Todorov.
\newblock A unified {Schanuel} inequality for {Drinfeld} modules.
\newblock Hexagon preprint 2612.05993, 2026{\natexlab{b}}.
\newblock \url{https://hexagonmath.org/2612.05993}. Lean~4 formalization:
  \doi{10.5281/zenodo.25572795}.

\bibitem[Todorov(2026{\natexlab{c}})]{todorov-2026-weak-zilber-pink}
Aleksandar Todorov.
\newblock Uniform {Ax-Schanuel} and weak {Zilber-Pink} for {Drinfeld} modules.
\newblock Hexagon preprint 2612.07175, version 2, 2026{\natexlab{c}}.
\newblock \url{https://hexagonmath.org/2612.07175}. Lean~4 formalization:
  \doi{10.5281/zenodo.25611998}.

\bibitem[Zilber(2002)]{zilber-2002-exponential-sums}
Boris Zilber.
\newblock Exponential sums equations and the {Schanuel} conjecture.
\newblock \emph{Journal of the London Mathematical Society}, 65\penalty0
  (1):\penalty0 27--44, 2002.
\newblock \doi{10.1112/S0024610701002861}.

\bibitem[Zywina(2016)]{zywina-2016-sato-tate-drinfeld}
David Zywina.
\newblock The {Sato-Tate} law for {Drinfeld} modules.
\newblock \emph{Transactions of the American Mathematical Society},
  368\penalty0 (3):\penalty0 2185--2222, 2016.
\newblock Numbering of
  \href{https://arxiv.org/abs/1110.4098}{arXiv:1110.4098v1}.

\end{thebibliography}

\end{document}